\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}
\usepackage{textcomp}
\usepackage[english,english]{babel}
\usepackage[leqno]{amsmath}\usepackage{amssymb,mathtools,bm,mathrsfs}
\usepackage{array,booktabs,tabularx,longtable,graphicx,needspace,enumitem}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{glyphsource}
\GlyphSourceBegin{JP}{0}{KDRQJO+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<04F1> <25CB>
<057B> <3000>
<057C> <3001>
<057D> <3002>
<0580> <3005>
<0587> <300C>
<0588> <300D>
<0589> <300E>
<058A> <300F>
<058F> <3014>
<0590> <3015>
<05BC> <3042>
<05BE> <3044>
<05C0> <3046>
<05C2> <3048>
<05C4> <304A>
<05C5> <304B>
<05C6> <304C>
<05C7> <304D>
<05C9> <304F>
<05CB> <3051>
<05CD> <3053>
<05CE> <3054>
<05CF> <3055>
<05D1> <3057>
<05D2> <3058>
<05D3> <3059>
<05D4> <305A>
<05D5> <305B>
<05D9> <305F>
<05DB> <3061>
<05DD> <3063>
<05DE> <3064>
<05E0> <3066>
<05E1> <3067>
<05E2> <3068>
<05E3> <3069>
<05E4> <306A>
<05E5> <306B>
<05E8> <306E>
<05E9> <306F>
<05EA> <3070>
<05F2> <3078>
<05F3> <3079>
<05F8> <307E>
<05F9> <307F>
<05FA> <3080>
<05FB> <3081>
<05FC> <3082>
<0602> <3088>
<0603> <3089>
<0604> <308A>
<0605> <308B>
<0606> <308C>
<0607> <308D>
<0609> <308F>
<060C> <3092>
<061B> <30A3>
<061E> <30A6>
<0620> <30A8>
<0622> <30AA>
<0626> <30AE>
<062E> <30B6>
<0631> <30B9>
<0637> <30BF>
<063F> <30C7>
<0646> <30CE>
<0651> <30D9>
<0656> <30DE>
<065A> <30E2>
<0663> <30EB>
<066A> <30F2>
<066C> <30F4>
<0673> <30FB>
<0674> <30FC>
<2527> <4E00>
<2528> <4E01>
<252B> <4E03>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2540> <4E11>
<2545> <4E14>
<2549> <4E16>
<254D> <4E19>
<255D> <4E26>
<2565> <4E2D>
<2574> <4E38>
<2582> <4E43>
<2585> <4E45>
<258D> <4E4B>
<259E> <4E57>
<259F> <4E58>
<25A1> <4E59>
<25A6> <4E5D>
<25A8> <4E5F>
<25E1> <4E88>
<25E4> <4E8B>
<25E5> <4E8C>
endbfchar
100 beginbfchar
<25E7> <4E8E>
<25EB> <4E91>
<25ED> <4E92>
<25F0> <4E94>
<25F1> <4E95>
<260C> <4EA5>
<260E> <4EA6>
<2633> <4EBA>
<263A> <4EC1>
<2645> <4ECA>
<264B> <4ECD>
<265A> <4ED8>
<2668> <4EE3>
<266C> <4EE5>
<2678> <4EEE>
<2687> <4EF6>
<26F8> <4F4D>
<2702> <4F53>
<2704> <4F55>
<270E> <4F5C>
<2731> <4F75>
<2743> <4F7F>
<274F> <4F86>
<2755> <4F8B>
<2770> <4F9D>
<27AC> <4FC2>
<27DA> <4FDF>
<27E2> <4FE3>
<2821> <500D>
<2843> <501F>
<2848> <5023>
<2951> <50B3>
<2990> <50D5>
<2A5D> <5143>
<2A5F> <5145>
<2A65> <5148>
<2A92> <5165>
<2A96> <5167>
<2A98> <5168>
<2A99> <5169>
<2A9E> <516B>
<2AA4> <516D>
<2AAB> <5171>
<2AB0> <5175>
<2AB1> <5176>
<2AC5> <5185>
<2ACE> <518D>
<2AE1> <5199>
<2B56> <51E1>
<2B5C> <51E6>
<2B77> <51FA>
<2B8B> <5206>
<2B92> <520A>
<2B93> <520B>
<2BA2> <5217>
<2BA9> <521D>
<2BB5> <5225>
<2BBC> <5229>
<2BD5> <523B>
<2BE6> <5247>
<2BED> <524D>
<2C2C> <5272>
<2C7D> <52A0>
<2CCF> <52D9>
<2D10> <5301>
<2D31> <5316>
<2D46> <5320>
<2D8D> <5341>
<2D8F> <5343>
<2D94> <5348>
<2DAB> <535A>
<2DC6> <536F>
<2DCB> <5371>
<2DCD> <5373>
<2E0B> <539F>
<2E49> <53C3>
<2E52> <53C8>
<2E54> <53CA>
<2E64> <53D6>
<2E68> <53D9>
<2E7B> <53E4>
<2E7C> <53E5>
<2E81> <53EA>
<2E89> <53EF>
<2E8E> <53F3>
<2EA3> <5404>
<2EA7> <5408>
<2EAB> <540C>
<2EAC> <540D>
<2EBF> <541B>
<2EF4> <5439>
<2F38> <5468>
<2F57> <547D>
<2F6A> <548C>
<2FAB> <54B8>
<2FC1> <54C9>
<307E> <5546>
<308C> <554F>
<30D8> <5584>
<31CC> <5609>
endbfchar
100 beginbfchar
<3341> <56DB>
<3349> <56E0>
<3367> <56F3>
<3376> <56FD>
<339F> <5713>
<33A3> <5716>
<33BC> <5728>
<33C5> <5730>
<3415> <576A>
<343B> <5782>
<35FC> <589E>
<3636> <58C1>
<3686> <58EB>
<36CE> <5916>
<36D3> <591A>
<36E6> <5927>
<36E9> <5929>
<36ED> <592B>
<3712> <5947>
<371B> <594E>
<374D> <5967>
<378B> <5982>
<37C2> <5999>
<395C> <5A41>
<3BEC> <5B50>
<3BF4> <5B57>
<3BF6> <5B58>
<3BFD> <5B5D>
<3C0C> <5B66>
<3C2B> <5B78>
<3C74> <5B9B>
<3C78> <5B9D>
<3C83> <5BA4>
<3CB1> <5BB9>
<3CC4> <5BC4>
<3CC6> <5BC5>
<3D0D> <5BE6>
<3D1A> <5BEB>
<3D34> <5BF6>
<3D37> <5BF8>
<3D3F> <5BFE>
<3D53> <5C0A>
<3D5D> <5C0F>
<3D61> <5C11>
<3D7C> <5C24>
<3D93> <5C31>
<3DA4> <5C3A>
<3DBD> <5C4B>
<3F17> <5CF6>
<410D> <5DDD>
<411C> <5DE6>
<4127> <5DEE>
<412C> <5DF1>
<412D> <5DF2>
<412E> <5DF3>
<41EE> <5E73>
<41EF> <5E74>
<41F3> <5E76>
<41FF> <5E7D>
<4201> <5E7E>
<4221> <5E8F>
<4229> <5E95>
<4267> <5EB6>
<42CB> <5EE3>
<42F4> <5EF6>
<42FE> <5EFA>
<4324> <5F0F>
<432E> <5F15>
<4334> <5F18>
<4352> <5F26>
<43CD> <5F62>
<43F9> <5F7C>
<4411> <5F8C>
<441A> <5F91>
<441B> <5F92>
<4422> <5F97>
<442D> <5F9E>
<4440> <5FAA>
<444B> <5FAE>
<445A> <5FB7>
<4488> <5FD7>
<4505> <6025>
<4541> <6050>
<461A> <60D1>
<4632> <60DF>
<467F> <610F>
<47E3> <61C9>
<4860> <620A>
<4862> <620C>
<4869> <6210>
<486A> <6211>
<4870> <6216>
<48A2> <6236>
<48B3> <6240>
<48D0> <624B>
<499A> <62D9>
<49B3> <62EC>
<4A81> <6377>
<4AD5> <63A8>
<4B11> <63CF>
endbfchar
100 beginbfchar
<4CF5> <64DA>
<4D0F> <64E7>
<4DBF> <6539>
<4DD0> <6545>
<4DF7> <6562>
<4E0B> <6570>
<4E11> <6574>
<4E19> <6578>
<4E34> <6587>
<4E53> <6599>
<4E58> <659C>
<4E72> <65AF>
<4E73> <65B0>
<4E87> <65B9>
<4E8B> <65BC>
<4EDB> <65E2>
<4EE3> <65E5>
<4F3A> <661F>
<4F45> <6625>
<4F52> <662F>
<4F58> <6634>
<4F6B> <6642>
<4FBC> <667A>
<5001> <66A6>
<5040> <66C9>
<5084> <66F0>
<5091> <66F8>
<509F> <6700>
<50B1> <6708>
<50B2> <6709>
<50D1> <671B>
<50F0> <672A>
<50F2> <672C>
<5135> <675F>
<5137> <6761>
<5163> <677F>
<518F> <679A>
<5211> <67F3>
<5254> <6821>
<530A> <6893>
<549C> <6975>
<54B3> <6982>
<55DD> <6A21>
<55EB> <6A29>
<55ED> <6A2A>
<5603> <6A39>
<5776> <6B04>
<57AF> <6B21>
<57CA> <6B32>
<582D> <6B63>
<582E> <6B64>
<5836> <6B69>
<5848> <6B73>
<5850> <6B78>
<586A> <6B8B>
<58AA> <6BB5>
<58DF> <6BCD>
<58EF> <6BD4>
<5953> <6C0F>
<599E> <6C42>
<5A76> <6CD5>
<5A97> <6CE8>
<5B10> <6D41>
<5B6E> <6D88>
<5C22> <6DF1>
<5C2F> <6DF7>
<5C61> <6E1B>
<5C96> <6E38>
<5D82> <6EC5>
<5E16> <6F14>
<5E30> <6F22>
<6008> <7027>
<6090> <7070>
<6124> <70B9>
<6125> <70BA>
<61B2> <7109>
<61E4> <7121>
<620E> <7136>
<6276> <7167>
<62EA> <719F>
<642C> <7232>
<643E> <723E>
<6451> <7248>
<65CC> <7336>
<6664> <7387>
<666A> <738B>
<6705> <73FE>
<6712> <7406>
<692A> <751A>
<6932> <751E>
<6933> <751F>
<693F> <7528>
<694D> <7530>
<694E> <7531>
<694F> <7532>
<6950> <7533>
<6997> <7562>
<699D> <7565>
<69B6> <7576>
<69DB> <7591>
endbfchar
50 beginbfchar
<6BB0> <767A>
<6BB2> <767C>
<6BB4> <767D>
<6BB5> <767E>
<6C4A> <76E1>
<6C62> <76EE>
<6C6B> <76F4>
<6C72> <76F8>
<6C82> <7701>
<6CAA> <771F>
<6DEC> <77E3>
<6DF1> <77E5>
<6DFD> <77ED>
<6E3C> <7814>
<700E> <793A>
<7053> <795E>
<70F1> <79AE>
<7126> <79CB>
<71EE> <7A3F>
<720A> <7A4D>
<7254> <7A76>
<725E> <7A7A>
<72DC> <7AAE>
<7330> <7ACB>
<736D> <7AEA>
<7379> <7AEF>
<73ED> <7B2C>
<7423> <7B49>
<745A> <7B65>
<746B> <7B6D>
<749E> <7B87>
<74C5> <7B97>
<76EF> <7C97>
<773D> <7CBE>
<77DA> <7D04>
<7858> <7D42>
<785C> <7D44>
<78B3> <7D71>
<7994> <7DDA>
<7A33> <7E26>
<7A70> <7E41>
<7C46> <7F6E>
<7C6D> <7F83>
<7CA5> <7FA3>
<7D6C> <7FFB>
<7D81> <8005>
<7D8C> <800C>
<7DDA> <8033>
<7E1E> <8056>
<7EB9> <80A1>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{25CB}{04F1}{1000}\GC{3000}{057B}{1000}\GC{3001}{057C}{1000}\GC{3002}{057D}{1000}\GC{3005}{0580}{1000}%
\GC{300C}{0587}{1000}\GC{300D}{0588}{1000}\GC{300E}{0589}{1000}\GC{300F}{058A}{1000}\GC{3014}{058F}{1000}%
\GC{3015}{0590}{1000}\GC{3042}{05BC}{1000}\GC{3044}{05BE}{1000}\GC{3046}{05C0}{1000}\GC{3048}{05C2}{1000}%
\GC{304A}{05C4}{1000}\GC{304B}{05C5}{1000}\GC{304C}{05C6}{1000}\GC{304D}{05C7}{1000}\GC{304F}{05C9}{1000}%
\GC{3051}{05CB}{1000}\GC{3053}{05CD}{1000}\GC{3054}{05CE}{1000}\GC{3055}{05CF}{1000}\GC{3057}{05D1}{1000}%
\GC{3058}{05D2}{1000}\GC{3059}{05D3}{1000}\GC{305A}{05D4}{1000}\GC{305B}{05D5}{1000}\GC{305F}{05D9}{1000}%
\GC{3061}{05DB}{1000}\GC{3063}{05DD}{1000}\GC{3064}{05DE}{1000}\GC{3066}{05E0}{1000}\GC{3067}{05E1}{1000}%
\GC{3068}{05E2}{1000}\GC{3069}{05E3}{1000}\GC{306A}{05E4}{1000}\GC{306B}{05E5}{1000}\GC{306E}{05E8}{1000}%
\GC{306F}{05E9}{1000}\GC{3070}{05EA}{1000}\GC{3078}{05F2}{1000}\GC{3079}{05F3}{1000}\GC{307E}{05F8}{1000}%
\GC{307F}{05F9}{1000}\GC{3080}{05FA}{1000}\GC{3081}{05FB}{1000}\GC{3082}{05FC}{1000}\GC{3088}{0602}{1000}%
\GC{3089}{0603}{1000}\GC{308A}{0604}{1000}\GC{308B}{0605}{1000}\GC{308C}{0606}{1000}\GC{308D}{0607}{1000}%
\GC{308F}{0609}{1000}\GC{3092}{060C}{1000}\GC{30A3}{061B}{1000}\GC{30A6}{061E}{1000}\GC{30A8}{0620}{1000}%
\GC{30AA}{0622}{1000}\GC{30AE}{0626}{1000}\GC{30B6}{062E}{1000}\GC{30B9}{0631}{1000}\GC{30BF}{0637}{1000}%
\GC{30C7}{063F}{1000}\GC{30CE}{0646}{1000}\GC{30D9}{0651}{1000}\GC{30DE}{0656}{1000}\GC{30E2}{065A}{1000}%
\GC{30EB}{0663}{1000}\GC{30F2}{066A}{1000}\GC{30F4}{066C}{1000}\GC{30FB}{0673}{1000}\GC{30FC}{0674}{1000}%
\GC{4E00}{2527}{1000}\GC{4E01}{2528}{1000}\GC{4E03}{252B}{1000}\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}%
\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}\GC{4E11}{2540}{1000}\GC{4E14}{2545}{1000}\GC{4E16}{2549}{1000}%
\GC{4E19}{254D}{1000}\GC{4E26}{255D}{1000}\GC{4E2D}{2565}{1000}\GC{4E38}{2574}{1000}\GC{4E43}{2582}{1000}%
\GC{4E45}{2585}{1000}\GC{4E4B}{258D}{1000}\GC{4E57}{259E}{1000}\GC{4E58}{259F}{1000}\GC{4E59}{25A1}{1000}%
\GC{4E5D}{25A6}{1000}\GC{4E5F}{25A8}{1000}\GC{4E88}{25E1}{1000}\GC{4E8B}{25E4}{1000}\GC{4E8C}{25E5}{1000}%
\GC{4E8E}{25E7}{1000}\GC{4E91}{25EB}{1000}\GC{4E92}{25ED}{1000}\GC{4E94}{25F0}{1000}\GC{4E95}{25F1}{1000}%
\GC{4EA5}{260C}{1000}\GC{4EA6}{260E}{1000}\GC{4EBA}{2633}{1000}\GC{4EC1}{263A}{1000}\GC{4ECA}{2645}{1000}%
\GC{4ECD}{264B}{1000}\GC{4ED8}{265A}{1000}\GC{4EE3}{2668}{1000}\GC{4EE5}{266C}{1000}\GC{4EEE}{2678}{1000}%
\GC{4EF6}{2687}{1000}\GC{4F4D}{26F8}{1000}\GC{4F53}{2702}{1000}\GC{4F55}{2704}{1000}\GC{4F5C}{270E}{1000}%
\GC{4F75}{2731}{1000}\GC{4F7F}{2743}{1000}\GC{4F86}{274F}{1000}\GC{4F8B}{2755}{1000}\GC{4F9D}{2770}{1000}%
\GC{4FC2}{27AC}{1000}\GC{4FDF}{27DA}{1000}\GC{4FE3}{27E2}{1000}\GC{500D}{2821}{1000}\GC{501F}{2843}{1000}%
\GC{5023}{2848}{1000}\GC{50B3}{2951}{1000}\GC{50D5}{2990}{1000}\GC{5143}{2A5D}{1000}\GC{5145}{2A5F}{1000}%
\GC{5148}{2A65}{1000}\GC{5165}{2A92}{1000}\GC{5167}{2A96}{1000}\GC{5168}{2A98}{1000}\GC{5169}{2A99}{1000}%
\GC{516B}{2A9E}{1000}\GC{516D}{2AA4}{1000}\GC{5171}{2AAB}{1000}\GC{5175}{2AB0}{1000}\GC{5176}{2AB1}{1000}%
\GC{5185}{2AC5}{1000}\GC{518D}{2ACE}{1000}\GC{5199}{2AE1}{1000}\GC{51E1}{2B56}{1000}\GC{51E6}{2B5C}{1000}%
\GC{51FA}{2B77}{1000}\GC{5206}{2B8B}{1000}\GC{520A}{2B92}{1000}\GC{520B}{2B93}{1000}\GC{5217}{2BA2}{1000}%
\GC{521D}{2BA9}{1000}\GC{5225}{2BB5}{1000}\GC{5229}{2BBC}{1000}\GC{523B}{2BD5}{1000}\GC{5247}{2BE6}{1000}%
\GC{524D}{2BED}{1000}\GC{5272}{2C2C}{1000}\GC{52A0}{2C7D}{1000}\GC{52D9}{2CCF}{1000}\GC{5301}{2D10}{1000}%
\GC{5316}{2D31}{1000}\GC{5320}{2D46}{1000}\GC{5341}{2D8D}{1000}\GC{5343}{2D8F}{1000}\GC{5348}{2D94}{1000}%
\GC{535A}{2DAB}{1000}\GC{536F}{2DC6}{1000}\GC{5371}{2DCB}{1000}\GC{5373}{2DCD}{1000}\GC{539F}{2E0B}{1000}%
\GC{53C3}{2E49}{1000}\GC{53C8}{2E52}{1000}\GC{53CA}{2E54}{1000}\GC{53D6}{2E64}{1000}\GC{53D9}{2E68}{1000}%
\GC{53E4}{2E7B}{1000}\GC{53E5}{2E7C}{1000}\GC{53EA}{2E81}{1000}\GC{53EF}{2E89}{1000}\GC{53F3}{2E8E}{1000}%
\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}\GC{540C}{2EAB}{1000}\GC{540D}{2EAC}{1000}\GC{541B}{2EBF}{1000}%
\GC{5439}{2EF4}{1000}\GC{5468}{2F38}{1000}\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}\GC{54B8}{2FAB}{1000}%
\GC{54C9}{2FC1}{1000}\GC{5546}{307E}{1000}\GC{554F}{308C}{1000}\GC{5584}{30D8}{1000}\GC{5609}{31CC}{1000}%
\GC{56DB}{3341}{1000}\GC{56E0}{3349}{1000}\GC{56F3}{3367}{1000}\GC{56FD}{3376}{1000}\GC{5713}{339F}{1000}%
\GC{5716}{33A3}{1000}\GC{5728}{33BC}{1000}\GC{5730}{33C5}{1000}\GC{576A}{3415}{1000}\GC{5782}{343B}{1000}%
\GC{589E}{35FC}{1000}\GC{58C1}{3636}{1000}\GC{58EB}{3686}{1000}\GC{5916}{36CE}{1000}\GC{591A}{36D3}{1000}%
\GC{5927}{36E6}{1000}\GC{5929}{36E9}{1000}\GC{592B}{36ED}{1000}\GC{5947}{3712}{1000}\GC{594E}{371B}{1000}%
\GC{5967}{374D}{1000}\GC{5982}{378B}{1000}\GC{5999}{37C2}{1000}\GC{5A41}{395C}{1000}\GC{5B50}{3BEC}{1000}%
\GC{5B57}{3BF4}{1000}\GC{5B58}{3BF6}{1000}\GC{5B5D}{3BFD}{1000}\GC{5B66}{3C0C}{1000}\GC{5B78}{3C2B}{1000}%
\GC{5B9B}{3C74}{1000}\GC{5B9D}{3C78}{1000}\GC{5BA4}{3C83}{1000}\GC{5BB9}{3CB1}{1000}\GC{5BC4}{3CC4}{1000}%
\GC{5BC5}{3CC6}{1000}\GC{5BE6}{3D0D}{1000}\GC{5BEB}{3D1A}{1000}\GC{5BF6}{3D34}{1000}\GC{5BF8}{3D37}{1000}%
\GC{5BFE}{3D3F}{1000}\GC{5C0A}{3D53}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C11}{3D61}{1000}\GC{5C24}{3D7C}{1000}%
\GC{5C31}{3D93}{1000}\GC{5C3A}{3DA4}{1000}\GC{5C4B}{3DBD}{1000}\GC{5CF6}{3F17}{1000}\GC{5DDD}{410D}{1000}%
\GC{5DE6}{411C}{1000}\GC{5DEE}{4127}{1000}\GC{5DF1}{412C}{1000}\GC{5DF2}{412D}{1000}\GC{5DF3}{412E}{1000}%
\GC{5E73}{41EE}{1000}\GC{5E74}{41EF}{1000}\GC{5E76}{41F3}{1000}\GC{5E7D}{41FF}{1000}\GC{5E7E}{4201}{1000}%
\GC{5E8F}{4221}{1000}\GC{5E95}{4229}{1000}\GC{5EB6}{4267}{1000}\GC{5EE3}{42CB}{1000}\GC{5EF6}{42F4}{1000}%
\GC{5EFA}{42FE}{1000}\GC{5F0F}{4324}{1000}\GC{5F15}{432E}{1000}\GC{5F18}{4334}{1000}\GC{5F26}{4352}{1000}%
\GC{5F62}{43CD}{1000}\GC{5F7C}{43F9}{1000}\GC{5F8C}{4411}{1000}\GC{5F91}{441A}{1000}\GC{5F92}{441B}{1000}%
\GC{5F97}{4422}{1000}\GC{5F9E}{442D}{1000}\GC{5FAA}{4440}{1000}\GC{5FAE}{444B}{1000}\GC{5FB7}{445A}{1000}%
\GC{5FD7}{4488}{1000}\GC{6025}{4505}{1000}\GC{6050}{4541}{1000}\GC{60D1}{461A}{1000}\GC{60DF}{4632}{1000}%
\GC{610F}{467F}{1000}\GC{61C9}{47E3}{1000}\GC{620A}{4860}{1000}\GC{620C}{4862}{1000}\GC{6210}{4869}{1000}%
\GC{6211}{486A}{1000}\GC{6216}{4870}{1000}\GC{6236}{48A2}{1000}\GC{6240}{48B3}{1000}\GC{624B}{48D0}{1000}%
\GC{62D9}{499A}{1000}\GC{62EC}{49B3}{1000}\GC{6377}{4A81}{1000}\GC{63A8}{4AD5}{1000}\GC{63CF}{4B11}{1000}%
\GC{64DA}{4CF5}{1000}\GC{64E7}{4D0F}{1000}\GC{6539}{4DBF}{1000}\GC{6545}{4DD0}{1000}\GC{6562}{4DF7}{1000}%
\GC{6570}{4E0B}{1000}\GC{6574}{4E11}{1000}\GC{6578}{4E19}{1000}\GC{6587}{4E34}{1000}\GC{6599}{4E53}{1000}%
\GC{659C}{4E58}{1000}\GC{65AF}{4E72}{1000}\GC{65B0}{4E73}{1000}\GC{65B9}{4E87}{1000}\GC{65BC}{4E8B}{1000}%
\GC{65E2}{4EDB}{1000}\GC{65E5}{4EE3}{1000}\GC{661F}{4F3A}{1000}\GC{6625}{4F45}{1000}\GC{662F}{4F52}{1000}%
\GC{6634}{4F58}{1000}\GC{6642}{4F6B}{1000}\GC{667A}{4FBC}{1000}\GC{66A6}{5001}{1000}\GC{66C9}{5040}{1000}%
\GC{66F0}{5084}{1000}\GC{66F8}{5091}{1000}\GC{6700}{509F}{1000}\GC{6708}{50B1}{1000}\GC{6709}{50B2}{1000}%
\GC{671B}{50D1}{1000}\GC{672A}{50F0}{1000}\GC{672C}{50F2}{1000}\GC{675F}{5135}{1000}\GC{6761}{5137}{1000}%
\GC{677F}{5163}{1000}\GC{679A}{518F}{1000}\GC{67F3}{5211}{1000}\GC{6821}{5254}{1000}\GC{6893}{530A}{1000}%
\GC{6975}{549C}{1000}\GC{6982}{54B3}{1000}\GC{6A21}{55DD}{1000}\GC{6A29}{55EB}{1000}\GC{6A2A}{55ED}{1000}%
\GC{6A39}{5603}{1000}\GC{6B04}{5776}{1000}\GC{6B21}{57AF}{1000}\GC{6B32}{57CA}{1000}\GC{6B63}{582D}{1000}%
\GC{6B64}{582E}{1000}\GC{6B69}{5836}{1000}\GC{6B73}{5848}{1000}\GC{6B78}{5850}{1000}\GC{6B8B}{586A}{1000}%
\GC{6BB5}{58AA}{1000}\GC{6BCD}{58DF}{1000}\GC{6BD4}{58EF}{1000}\GC{6C0F}{5953}{1000}\GC{6C42}{599E}{1000}%
\GC{6CD5}{5A76}{1000}\GC{6CE8}{5A97}{1000}\GC{6D41}{5B10}{1000}\GC{6D88}{5B6E}{1000}\GC{6DF1}{5C22}{1000}%
\GC{6DF7}{5C2F}{1000}\GC{6E1B}{5C61}{1000}\GC{6E38}{5C96}{1000}\GC{6EC5}{5D82}{1000}\GC{6F14}{5E16}{1000}%
\GC{6F22}{5E30}{1000}\GC{7027}{6008}{1000}\GC{7070}{6090}{1000}\GC{70B9}{6124}{1000}\GC{70BA}{6125}{1000}%
\GC{7109}{61B2}{1000}\GC{7121}{61E4}{1000}\GC{7136}{620E}{1000}\GC{7167}{6276}{1000}\GC{719F}{62EA}{1000}%
\GC{7232}{642C}{1000}\GC{723E}{643E}{1000}\GC{7248}{6451}{1000}\GC{7336}{65CC}{1000}\GC{7387}{6664}{1000}%
\GC{738B}{666A}{1000}\GC{73FE}{6705}{1000}\GC{7406}{6712}{1000}\GC{751A}{692A}{1000}\GC{751E}{6932}{1000}%
\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}\GC{7530}{694D}{1000}\GC{7531}{694E}{1000}\GC{7532}{694F}{1000}%
\GC{7533}{6950}{1000}\GC{7562}{6997}{1000}\GC{7565}{699D}{1000}\GC{7576}{69B6}{1000}\GC{7591}{69DB}{1000}%
\GC{767A}{6BB0}{1000}\GC{767C}{6BB2}{1000}\GC{767D}{6BB4}{1000}\GC{767E}{6BB5}{1000}\GC{76E1}{6C4A}{1000}%
\GC{76EE}{6C62}{1000}\GC{76F4}{6C6B}{1000}\GC{76F8}{6C72}{1000}\GC{7701}{6C82}{1000}\GC{771F}{6CAA}{1000}%
\GC{77E3}{6DEC}{1000}\GC{77E5}{6DF1}{1000}\GC{77ED}{6DFD}{1000}\GC{7814}{6E3C}{1000}\GC{793A}{700E}{1000}%
\GC{795E}{7053}{1000}\GC{79AE}{70F1}{1000}\GC{79CB}{7126}{1000}\GC{7A3F}{71EE}{1000}\GC{7A4D}{720A}{1000}%
\GC{7A76}{7254}{1000}\GC{7A7A}{725E}{1000}\GC{7AAE}{72DC}{1000}\GC{7ACB}{7330}{1000}\GC{7AEA}{736D}{1000}%
\GC{7AEF}{7379}{1000}\GC{7B2C}{73ED}{1000}\GC{7B49}{7423}{1000}\GC{7B65}{745A}{1000}\GC{7B6D}{746B}{1000}%
\GC{7B87}{749E}{1000}\GC{7B97}{74C5}{1000}\GC{7C97}{76EF}{1000}\GC{7CBE}{773D}{1000}\GC{7D04}{77DA}{1000}%
\GC{7D42}{7858}{1000}\GC{7D44}{785C}{1000}\GC{7D71}{78B3}{1000}\GC{7DDA}{7994}{1000}\GC{7E26}{7A33}{1000}%
\GC{7E41}{7A70}{1000}\GC{7F6E}{7C46}{1000}\GC{7F83}{7C6D}{1000}\GC{7FA3}{7CA5}{1000}\GC{7FFB}{7D6C}{1000}%
\GC{8005}{7D81}{1000}\GC{800C}{7D8C}{1000}\GC{8033}{7DDA}{1000}\GC{8056}{7E1E}{1000}\GC{80A1}{7EB9}{1000}%
\GlyphSourceBegin{JP}{1}{GXBEOP+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<7EFD> <80C3>
<7F79> <80FD>
<7FD7> <812B>
<817F> <81EA>
<818E> <81F3>
<8190> <81F4>
<81B3> <8207>
<83A2> <82E6>
<83BB> <82F1>
<8446> <8332>
<8475> <8345>
<8541> <83AB>
<864D> <842C>
<867A> <843D>
<8694> <8449>
<86B4> <8457>
<874E> <8499>
<87CF> <84CB>
<88DB> <8535>
<8A51> <85CF>
<8A72> <85DD>
<8AE5> <860A>
<8BA4> <865B>
<8F04> <884C>
<8F0D> <8853>
<8F19> <885B>
<8F2D> <8868>
<8FF6> <88CF>
<9018> <88DC>
<919A> <897F>
<919D> <8981>
<91B2> <898B>
<91E1> <89A9>
<921B> <89D2>
<9232> <89DC>
<9242> <89E3>
<924A> <89E7>
<927F> <8A00>
<9283> <8A02>
<928E> <8A08>
<92B0> <8A18>
<92DD> <8A2D>
<92E4> <8A31>
<92E7> <8A33>
<92F9> <8A3B>
<9371> <8A73>
<93BC> <8A98>
<93C9> <8A9E>
<93D5> <8AA4>
<93EA> <8AAC>
<93EC> <8AAD>
<93F3> <8AB0>
<9499> <8AFA>
<94AF> <8B02>
<95F9> <8B8A>
<96E6> <8C48>
<978C> <8CAB>
<97B4> <8CC7>
<97DF> <8CE2>
<98AF> <8D77>
<991D> <8DB3>
<9941> <8DCB>
<9A85> <8E8D>
<9B57> <8F09>
<9C66> <8FB0>
<9C80> <8FBA>
<9CBB> <8FD1>
<9CC5> <8FD4>
<9D07> <8FF0>
<9D38> <9001>
<9D7B> <901A>
<9E09> <904E>
<9E19> <9053>
<9E1C> <9054>
<9E3D> <9060>
<9E56> <9069>
<9F22> <90CE>
<9F3F> <90E1>
<9F48> <90E8>
<9F6B> <90FD>
<9F9B> <9119>
<A001> <9149>
<A130> <91CD>
<A131> <91CE>
<A185> <920E>
<A22D> <9280>
<A2C4> <92DF>
<A318> <9310>
<A353> <9332>
<A6BB> <9577>
<A6C8> <9580>
<A6D4> <958B>
<A6F8> <95A2>
<A753> <95D5>
<A75C> <95DC>
<A806> <9662>
<A809> <9664>
<A85F> <9694>
<A895> <96B1>
<A8BC> <96C4>
endbfchar
24 beginbfchar
<A8E2> <96D6>
<A8F1> <96DC>
<A902> <96E3>
<A927> <96F6>
<A93F> <9700>
<AA33> <9762>
<AB50> <9801>
<AB52> <9803>
<AB93> <982D>
<ABC5> <984C>
<ABF2> <9867>
<ACA8> <98DC>
<AD3D> <9918>
<AD67> <9928>
<B088> <9AD8>
<B162> <9B3C>
<B761> <9ED2>
<B867> <9F4A>
<E65F> <FF01>
<E666> <FF08>
<E667> <FF09>
<E66A> <FF0C>
<E678> <FF1A>
<E67D> <FF1F>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{80C3}{7EFD}{1000}\GC{80FD}{7F79}{1000}\GC{812B}{7FD7}{1000}\GC{81EA}{817F}{1000}\GC{81F3}{818E}{1000}%
\GC{81F4}{8190}{1000}\GC{8207}{81B3}{1000}\GC{82E6}{83A2}{1000}\GC{82F1}{83BB}{1000}\GC{8332}{8446}{1000}%
\GC{8345}{8475}{1000}\GC{83AB}{8541}{1000}\GC{842C}{864D}{1000}\GC{843D}{867A}{1000}\GC{8449}{8694}{1000}%
\GC{8457}{86B4}{1000}\GC{8499}{874E}{1000}\GC{84CB}{87CF}{1000}\GC{8535}{88DB}{1000}\GC{85CF}{8A51}{1000}%
\GC{85DD}{8A72}{1000}\GC{860A}{8AE5}{1000}\GC{865B}{8BA4}{1000}\GC{884C}{8F04}{1000}\GC{8853}{8F0D}{1000}%
\GC{885B}{8F19}{1000}\GC{8868}{8F2D}{1000}\GC{88CF}{8FF6}{1000}\GC{88DC}{9018}{1000}\GC{897F}{919A}{1000}%
\GC{8981}{919D}{1000}\GC{898B}{91B2}{1000}\GC{89A9}{91E1}{1000}\GC{89D2}{921B}{1000}\GC{89DC}{9232}{1000}%
\GC{89E3}{9242}{1000}\GC{89E7}{924A}{1000}\GC{8A00}{927F}{1000}\GC{8A02}{9283}{1000}\GC{8A08}{928E}{1000}%
\GC{8A18}{92B0}{1000}\GC{8A2D}{92DD}{1000}\GC{8A31}{92E4}{1000}\GC{8A33}{92E7}{1000}\GC{8A3B}{92F9}{1000}%
\GC{8A73}{9371}{1000}\GC{8A98}{93BC}{1000}\GC{8A9E}{93C9}{1000}\GC{8AA4}{93D5}{1000}\GC{8AAC}{93EA}{1000}%
\GC{8AAD}{93EC}{1000}\GC{8AB0}{93F3}{1000}\GC{8AFA}{9499}{1000}\GC{8B02}{94AF}{1000}\GC{8B8A}{95F9}{1000}%
\GC{8C48}{96E6}{1000}\GC{8CAB}{978C}{1000}\GC{8CC7}{97B4}{1000}\GC{8CE2}{97DF}{1000}\GC{8D77}{98AF}{1000}%
\GC{8DB3}{991D}{1000}\GC{8DCB}{9941}{1000}\GC{8E8D}{9A85}{1000}\GC{8F09}{9B57}{1000}\GC{8FB0}{9C66}{1000}%
\GC{8FBA}{9C80}{1000}\GC{8FD1}{9CBB}{1000}\GC{8FD4}{9CC5}{1000}\GC{8FF0}{9D07}{1000}\GC{9001}{9D38}{1000}%
\GC{901A}{9D7B}{1000}\GC{904E}{9E09}{1000}\GC{9053}{9E19}{1000}\GC{9054}{9E1C}{1000}\GC{9060}{9E3D}{1000}%
\GC{9069}{9E56}{1000}\GC{90CE}{9F22}{1000}\GC{90E1}{9F3F}{1000}\GC{90E8}{9F48}{1000}\GC{90FD}{9F6B}{1000}%
\GC{9119}{9F9B}{1000}\GC{9149}{A001}{1000}\GC{91CD}{A130}{1000}\GC{91CE}{A131}{1000}\GC{920E}{A185}{1000}%
\GC{9280}{A22D}{1000}\GC{92DF}{A2C4}{1000}\GC{9310}{A318}{1000}\GC{9332}{A353}{1000}\GC{9577}{A6BB}{1000}%
\GC{9580}{A6C8}{1000}\GC{958B}{A6D4}{1000}\GC{95A2}{A6F8}{1000}\GC{95D5}{A753}{1000}\GC{95DC}{A75C}{1000}%
\GC{9662}{A806}{1000}\GC{9664}{A809}{1000}\GC{9694}{A85F}{1000}\GC{96B1}{A895}{1000}\GC{96C4}{A8BC}{1000}%
\GC{96D6}{A8E2}{1000}\GC{96DC}{A8F1}{1000}\GC{96E3}{A902}{1000}\GC{96F6}{A927}{1000}\GC{9700}{A93F}{1000}%
\GC{9762}{AA33}{1000}\GC{9801}{AB50}{1000}\GC{9803}{AB52}{1000}\GC{982D}{AB93}{1000}\GC{984C}{ABC5}{1000}%
\GC{9867}{ABF2}{1000}\GC{98DC}{ACA8}{1000}\GC{9918}{AD3D}{1000}\GC{9928}{AD67}{1000}\GC{9AD8}{B088}{1000}%
\GC{9B3C}{B162}{1000}\GC{9ED2}{B761}{1000}\GC{9F4A}{B867}{1000}\GC{FF01}{E65F}{1000}\GC{FF08}{E666}{1000}%
\GC{FF09}{E667}{1000}\GC{FF0C}{E66A}{1000}\GC{FF1A}{E678}{1000}\GC{FF1F}{E67D}{1000}%

\GlyphFace{JP}
\usepackage[unicode,colorlinks=true,bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\newcommand{\BookTag}{SE}
\newcommand{\BookShort}{Hatsubi sanpō}
\newcommand{\CodeO}{KANBUN}
\newcommand{\NameO}{Kanbun}
\newcommand{\HeadO}{{目次}{用語}{誤刻}\def\BookShort{發微算法}\def\CodeO{漢文}\def\FootNo{\KanjiNo{\value{page}}}}
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookTag-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1\strut}\par\nobreak\vskip 1pt}
\newmarks\UnitMarks
\newcommand{\Here}{o}\newcommand{\Other}{e}
\newcommand{\HeadWords}[3]{\def\HW@c{#1}\def\HW@g{#2}\def\HW@m{#3}}
\HeadWords{Contents}{Glossary}{Misprints}
\newcommand{\EnterLanguage}[3]{\ifnum\pdfstrcmp{#1}{o}=0 \expandafter\HeadWords\HeadO\fi\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\selectlanguage{#3}\setcounter{footnote}{0}\setcounter{equation}{0}}
\newcommand{\UnitName}[4]{\@namedef{U@#1@#2}{#3}\@namedef{B@#1@#2}{#4}}
\newcommand{\Lang@one}[2]{\ifnum\pdfstrcmp{#1}{\Here}=0 {\bfseries #2}\else\Go{#1-\Current}{#2}\fi}
\newcommand{\HeadLinks}{\Go{list-1}{\HW@c}\quad\Go{glossary}{\HW@g}\quad\Go{misprints}{\HW@m}}
\newcommand{\ReadHeader}{\begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\firstmarks\UnitMarks}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries\BookShort}\quad\ifx\Current\@empty\else\@nameuse{U@\Here @\Current}\fi
 \hfil\HeadLinks\ifx\Current\@empty\else\qquad\Lang@one{o}{\CodeO}\hskip.6em\Lang@one{e}{ENGLISH}\fi}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries\BookShort}\quad Editorial appendix\hfil\HeadLinks\quad\Go{edition}{Text and credits}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newif\ifJoined 
\newenvironment{headc}{\@endparpenalty\@M\center}{\endcenter}
\newcommand{\Vanish}[1]{\par\begingroup\setbox\z@\vbox{\vskip 9pt\hbox to\hsize{\hfil#1\hfil}\vskip 9pt}\dimen@\dimexpr\ht\z@+\dp\z@+.1pt\relax\cleaders\box\z@\vskip\dimen@\endgroup}

\newcommand{\Unit}[1]{\par\addvspace{20pt plus 5pt minus 4pt}\if@nobreak\else\ifJoined\else\Needspace{11\baselineskip}\fi\fi\global\Joinedfalse\marks\UnitMarks{#1}\Drop{\Here-#1}{1}{\@nameuse{B@\Here @#1}}\nobreak}
\newcommand{\Sect}[1]{\par\addvspace{12pt plus 4pt minus 3pt}\if@nobreak\else\Needspace{8\baselineskip}\fi\Drop{\Here-#1}{2}{\@nameuse{B@\Here @#1}}\nobreak}
\newcommand{\PlacePrint}[4]{\csgappto{PrintSide@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){\makebox[15mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2}{\FolioName{#2}}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\FolioHere}[1]{\AtKey{\Here-f-#1}\pdfsavepos\begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\newcommand{\Folio}[1]{\ifvmode\AddToHookNext{para/begin}{\FolioHere{#1}}\else\FolioHere{#1}\fi}

\def\@makefnmark{\hbox{\kern.06em\@textsuperscript{\normalfont\sffamily\color{Sea}(\@thefnmark)}}}
\long\def\@makefntext#1{\parindent1em\noindent\hspace*{1em}\@makefnmark\enspace#1}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Slp}[1]{\hyperlink{slip-#1}{\textcolor{Ochre}{\raisebox{.62ex}{\scalebox{.62}{$\bullet$}}}}}
\newcommand{\Related}[2]{\par\nobreak\noindent\hfil{\small\sffamily\Go{#2}{#1}}\hfil\par\nobreak}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\NameO}\makebox[\PageCol][r]{English}}\par\vskip 6pt\Rule}
\newcommand{\CPages}[1]{\hfil\makebox[\PageCol][r]{\sffamily\small\Go{o-#1}{\PageFor{o-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{e-#1}{\PageFor{e-#1}}}}
\newcommand{\CRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 1.2pt\noindent\hbox to\linewidth{\makebox[13mm][l]{\sffamily\footnotesize\color{Ink}\strut#2}%
\parbox[t]{61mm}{\raggedright\small\Go{o-#1}{\strut#3\strut}}\hspace{4mm}\parbox[t]{61mm}{\raggedright\small\itshape\Go{e-#1}{\strut#4\strut}}\CPages{#1}}\vskip 1.2pt\Rule\end{minipage}\par}
\newcommand{\PHead}[1]{\par\addvspace{13pt}\Needspace{8\baselineskip}\noindent\Series{#1}\par\nobreak\vskip 4pt\Rule\nobreak}
\newcommand{\ContentsFoot}{\par\nobreak\nointerlineskip\vbox to\z@{\vskip 12pt\noindent\hbox to\linewidth{\sffamily\small\strut\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Text and credits}}\vss}\par}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.045\linewidth][l]{No.}\makebox[.375\linewidth][l]{Term of the original}English\hfill\makebox[.082\linewidth][r]{\NameO}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vspace*{4pt}\noindent\AtKey{g-#1}\makebox[.045\linewidth][l]{\strut\sffamily\footnotesize\color{Ochre}#1}\parbox[t]{.36\linewidth}{\raggedright\Go{o-#4}{\bfseries\boldmath\strut#2\strut}}\hspace{.015\linewidth}\parbox[t]{.39\linewidth}{\raggedright\Go{e-#4}{\itshape\strut#3\strut}}\hfill\makebox[.082\linewidth][r]{\sffamily\Go{o-#4}{\PageFor{o-#4}}}\makebox[.091\linewidth][r]{\sffamily\Go{e-#4}{\PageFor{e-#4}}}\par
\ifnum\pdfstrcmp{\detokenize{#5}}{}=0 \else\vskip 1pt\begingroup\raggedright\leftskip=.045\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup\fi\vskip 4pt\Rule\end{minipage}\par\penalty0}
\newcommand{\MisHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.11\linewidth][l]{Page}\makebox[.30\linewidth][l]{Print}\makebox[.29\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\Mis}[6]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 2.8pt\small\AtKey{sic-#1}\parbox[t]{.10\linewidth}{\raggedright\sffamily\footnotesize\strut\Go{o-#2}{#3}\strut}\hspace{.01\linewidth}\parbox[t]{.29\linewidth}{\raggedright\strut #4\strut}\hspace{.01\linewidth}\parbox[t]{.28\linewidth}{\raggedright\strut #5\strut}\hfill\parbox[t]{.28\linewidth}{\raggedright\footnotesize\strut #6\strut}\vskip 2.8pt\Rule\end{minipage}\par\penalty0}
\newcommand{\Rem}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 2.8pt\small\AtKey{slip-#1}\parbox[t]{.10\linewidth}{\raggedright\sffamily\footnotesize\strut\Go{e-#2}{#3}\strut}\hspace{.01\linewidth}\ifnum\pdfstrcmp{\detokenize{#4}}{}=0 \parbox[t]{.88\linewidth}{\raggedright\strut #5\strut}\hfil\else\parbox[t]{.31\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.56\linewidth}{\raggedright\strut #5\strut}\fi\vskip 2.8pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[2]{\par\addvspace{5pt}\noindent\AtKey{ref-#1}\hangindent=9mm\hangafter=1\makebox[9mm][l]{\sffamily\small\bfseries\color{Ochre}[#1]}{\small\raggedright #2\par}}

\newcommand{\KSym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~\FolioName{#1}\quad\Go{o-f-#1}{\NameO}\quad\Go{e-f-#1}{English}}\par\smallskip\leavevmode\strut #3\strut\par\vskip 3.6pt\Rule\end{minipage}\par}
\newcommand{\ReadingChoice}[3]{\par\vskip 6pt\noindent\Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{18}{22}\selectfont #2}\kern 4pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 6pt\Rule}
\newcommand{\Place}[2]{\Go{#1}{#2}\par\smallskip}
\newcommand{\Coord}[1]{\vskip 3mm\Rule\vskip 3mm\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par\vskip 1.2mm\noindent{\sffamily\scriptsize\color{Ink}\raggedright #1\par}}
\makeatother
\AtBeginDocument{\allowdisplaybreaks[1]\lineskiplimit=.6pt\lineskip=2.5pt\abovedisplayskip=7pt plus 3pt minus 4pt\belowdisplayskip=7pt plus 3pt minus 4pt\abovedisplayshortskip=3pt plus 3pt\belowdisplayshortskip=5pt plus 3pt minus 2pt}
\hypersetup{pdftitle={Seki Takakazu, Hatsubi sanpō (發微算法, 1674). Kanbun text with an AI translation into English},pdfsubject={The whole book: Seki's procedures for the fifteen problems of the Kokon sanpōki, in the original kanbun and in English. Generated under the coordination of Floris Alderliefste.},pdfauthor={Seki Takakazu}}
\input{macros}
\UnitName{o}{title}{序}{序}
\UnitName{o}{contents}{目録}{目録}
\UnitName{o}{n1}{第一問}{第一問}
\UnitName{o}{n2}{第二問}{第二問}
\UnitName{o}{n3}{第三問}{第三問}
\UnitName{o}{n4}{第四問}{第四問}
\UnitName{o}{n5}{第五問}{第五問}
\UnitName{o}{n6}{第六問}{第六問}
\UnitName{o}{n7}{第七問}{第七問}
\UnitName{o}{n8}{第八問}{第八問}
\UnitName{o}{n9}{第九問}{第九問}
\UnitName{o}{n10}{第十問}{第十問}
\UnitName{o}{n11}{第十一問}{第十一問}
\UnitName{o}{n12}{第十二問}{第十二問}
\UnitName{o}{n13}{第十三問}{第十三問}
\UnitName{o}{n14}{第十四問}{第十四問}
\UnitName{o}{n15}{第十五問}{第十五問}
\UnitName{o}{end}{跋・刊記}{跋・刊記}
\UnitName{e}{title}{Preface}{Preface}
\UnitName{e}{contents}{Seki's contents}{Seki's contents}
\UnitName{e}{n1}{Problem 1}{1. Three circles in a circle}
\UnitName{e}{n2}{Problem 2}{2. A cube and a square}
\UnitName{e}{n3}{Problem 3}{3. Four squares and their cube roots}
\UnitName{e}{n4}{Problem 4}{4. Three cubes and three different roots}
\UnitName{e}{n5}{Problem 5}{5. Five cubes in equal steps}
\UnitName{e}{n6}{Problem 6}{6. Right triangle: sums of cubes}
\UnitName{e}{n7}{Problem 7}{7. Right triangle: four roots}
\UnitName{e}{n8}{Problem 8}{8. Right triangle: its sides and its area}
\UnitName{e}{n9}{Problem 9}{9. Right triangle with a circle}
\UnitName{e}{n10}{Problem 10}{10. Right triangle with a square}
\UnitName{e}{n11}{Problem 11}{11. Right triangle with a circle and a square}
\UnitName{e}{n12}{Problem 12}{12. Triangle with a point inside}
\UnitName{e}{n13}{Problem 13}{13. Triangle in a square}
\UnitName{e}{n14}{Problem 14}{14. Six lengths in a quadrilateral}
\UnitName{e}{n15}{Problem 15}{15. Two loans at compound interest}
\UnitName{e}{end}{Postscript and imprint}{Postscript and imprint}
\newcommand{\FolioName}[1]{\ifcsname FN@#1\endcsname\else#1\fi}
\expandafter\def\csname Lf@e@1r\endcsname{一オ}
\expandafter\def\csname Lf@e@1v\endcsname{一ウ}
\expandafter\def\csname Lf@e@2r\endcsname{二オ}
\expandafter\def\csname Lf@e@2v\endcsname{二ウ}
\expandafter\def\csname Lf@e@3r\endcsname{三オ}
\expandafter\def\csname Lf@e@3v\endcsname{三ウ}
\expandafter\def\csname Lf@e@4r\endcsname{四オ}
\expandafter\def\csname Lf@e@4v\endcsname{四ウ}
\expandafter\def\csname Lf@e@5r\endcsname{五オ}
\expandafter\def\csname Lf@e@5v\endcsname{五ウ}
\expandafter\def\csname Lf@e@6r\endcsname{六オ}
\expandafter\def\csname Lf@e@6v\endcsname{六ウ}
\expandafter\def\csname Lf@e@7r\endcsname{七オ}
\expandafter\def\csname Lf@e@7v\endcsname{七ウ}
\expandafter\def\csname Lf@e@8r\endcsname{八オ}
\expandafter\def\csname Lf@e@8v\endcsname{八ウ}
\expandafter\def\csname Lf@e@9r\endcsname{九オ}
\expandafter\def\csname Lf@e@9v\endcsname{九ウ}
\expandafter\def\csname Lf@e@10r\endcsname{十オ}
\expandafter\def\csname Lf@e@10v\endcsname{十ウ}
\expandafter\def\csname Lf@e@11r\endcsname{十一オ}
\expandafter\def\csname Lf@e@11v\endcsname{十一ウ}
\expandafter\def\csname Lf@e@12r\endcsname{十二オ}
\expandafter\def\csname Lf@e@12v\endcsname{十二ウ}
\expandafter\def\csname Lf@e@13r\endcsname{十三オ}
\expandafter\def\csname Lf@e@13v\endcsname{十三ウ}
\expandafter\def\csname Lf@e@14r\endcsname{十四オ}
\expandafter\def\csname Lf@e@14v\endcsname{十四ウ}
\expandafter\def\csname Lf@e@15r\endcsname{十五オ}
\expandafter\def\csname Lf@e@15v\endcsname{十五ウ}
\expandafter\def\csname Lf@e@16r\endcsname{十六オ}
\expandafter\def\csname Lf@e@16v\endcsname{十六ウ}
\expandafter\def\csname Lf@e@17r\endcsname{十七オ}
\expandafter\def\csname Lf@e@17v\endcsname{十七ウ}
\expandafter\def\csname Lf@e@18r\endcsname{十八オ}
\expandafter\def\csname Lf@e@18v\endcsname{十八ウ}
\expandafter\def\csname Lf@e@19r\endcsname{十九オ}
\expandafter\def\csname Lf@e@19v\endcsname{十九ウ}
\expandafter\def\csname Lf@e@20r\endcsname{二十オ}
\expandafter\def\csname Lf@e@20v\endcsname{二十ウ}
\expandafter\def\csname Lf@e@21r\endcsname{二十一オ}
\expandafter\def\csname Lf@e@21v\endcsname{二十一ウ}
\expandafter\def\csname Lf@e@Kr\endcsname{後オ}
\expandafter\def\csname FN@Kr\endcsname{last~r}
\expandafter\def\csname Lf@e@Kv\endcsname{後ウ}
\expandafter\def\csname FN@Kv\endcsname{last~v}
\expandafter\def\csname Lf@o@Kr\endcsname{last~r}
\expandafter\def\csname FN@Kr\endcsname{last~r}
\expandafter\def\csname Lf@o@Kv\endcsname{last~v}
\expandafter\def\csname FN@Kv\endcsname{last~v}
\UnitName{o}{hanrei}{凡例と注記}{凡例と注記}

\begin{document}

\Drop{cover}{0}{Seki, Hatsubi sanpō}
\noindent\Series{READING EDITION, KANBUN WITH ENGLISH}\hfill{\sffamily\small\color{Sea}1674}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Seki Takakazu\hskip.7em{\Large 關孝和}}\par
\vskip 7mm
\noindent{\fontsize{40}{46}\selectfont\color{Ink}發微算法\par}
\vskip 3mm
\noindent{\fontsize{21}{26}\selectfont\color{Ink}Hatsubi sanpō\par}
\vskip 2mm
\noindent{\Large\itshape\color{Ink}Mathematical Methods for Revealing the Subtle\par}
\vskip 5mm\Rule\vskip 5mm
\noindent{\large\raggedright In 1671 Sawaguchi Kazuyuki ended a book on mathematics with fifteen problems that he left to others. Seki answered all of them here, in the only book he published in his lifetime. He puts one unknown at the head of each problem, forms new quantities from it step by step, and arrives at a single equation. The largest has the degree 1458. How he got there he does not tell: there would be too much to write. The book has no formulas. Each expression has a sign for its name, and the reader has to keep count.\par}
\vskip 5mm
\noindent\Series{READ THE TEXT}\par\vskip 5pt\Rule
\ReadingChoice{o-title}{漢文\enspace Kanbun text, AI-transcribed}{After the first printing, copy of the Japan Academy}
\ReadingChoice{e-title}{English translation}{AI translation of the whole book}
\vskip 5mm
\noindent\begin{minipage}[t]{.50\linewidth}
\Series{IN ENGLISH}\par\vskip 6pt
\large\raggedright
\Place{list-1}{Contents}
\Place{e-title}{Seki's preface}
\Place{e-n1}{Three circles in a circle (1)}
\Place{e-n4}{Three cubes, degree 108 (4)}
\Place{e-n13}{Triangle in a square (13)}
\Place{e-n14}{Six lengths, degree 1458 (14)}
\Place{e-n15}{Two loans at compound interest (15)}
\Place{e-end}{The pupils' postscript}
\end{minipage}\hfill
\begin{minipage}[t]{.47\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 6pt
\large\raggedright
\Place{glossary}{Glossary}
\Place{symbols}{How a procedure is written}
\Place{today}{The problems today, with answers}
\Place{misprints}{Misprints and remarks}
\Place{words}{Words from older books}
\Place{older}{An older translation beside ours}
\Place{edition}{Text, sources and credits}
\end{minipage}\par
\vfill
\noindent{\raggedright\small The words at the top of a page lead to the same problem in the other language, and so does the circle ○ before each step. The numbers in the margin count the leaves of the print.\par}
\Coord{AI transcription: ChatGPT, June 2026, as far as problem 13, model not recorded; corrected and completed by OpenAI GPT-6.2 Sol at reasoning effort max. AI translation and figures: OpenAI GPT-6.2 Sol at reasoning effort max. First assembly: OpenAI GPT-6.3 Astra at reasoning effort max. Readings beside the print and the original: Claude Opus 5.5 at effort high, Claude Opus 5.6 at efforts high and max. Corrections: Claude Opus 5.5 and Claude Opus 5.6 at effort max. Calculations, appendix and layout: Claude Opus 5.6 at effort max.}
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The parts of the book}
\THead
\CRow{title}{}{發微算法序}{Title and preface}
\CRow{contents}{}{目録}{Seki's own contents}
\PHead{{\normalfont\normalsize\color{Ink}平圓解空門}\hskip.8em VOIDS IN A CIRCLE}
\CRow{n1}{1}{今有平圓內如圖平圓空三箇}{Three circles in a circle}
\PHead{{\normalfont\normalsize\color{Ink}平立重積門}\hskip.8em SQUARES AND CUBES}
\CRow{n2}{2}{今有大立方小平方各一}{A cube and a square}
\CRow{n3}{3}{今有甲乙丙丁平方各一}{Four squares and their cube roots}
\CRow{n4}{4}{今有甲乙丙立方各一}{Three cubes and three different roots}
\CRow{n5}{5}{今有甲乙丙丁戊立方各一}{Five cubes in equal steps}
\PHead{{\normalfont\normalsize\color{Ink}鈎股積分門}\hskip.8em THE RIGHT TRIANGLE}
\CRow{n6}{6}{今有鈎股弦只云鈎再自乘得數}{Right triangle: sums of cubes}
\CRow{n7}{7}{今有鈎股弦只云弦爲實開平方}{Right triangle: four roots}
\CRow{n8}{8}{今有鈎股弦只云列鈎股弦三和}{Right triangle: its sides and its area}
\CRow{n9}{9}{今有鈎股弦內如圖平圓空}{Right triangle with a circle}
\CRow{n10}{10}{今有鈎股弦內如圖平方空}{Right triangle with a square}
\CRow{n11}{11}{今有鈎股弦內如圖隔中鈎}{Right triangle with a circle and a square}
\PHead{{\normalfont\normalsize\color{Ink}平形斜積門}\hskip.8em OBLIQUE SIDES IN PLANE FIGURES}
\CRow{n12}{12}{今有三斜內如圖甲乙丙斜}{Triangle with a point inside}
\CRow{n13}{13}{今有平方內如圖三斜}{Triangle in a square}
\CRow{n14}{14}{今有兩平錐}{Six lengths in a quadrilateral}
\PHead{{\normalfont\normalsize\color{Ink}分子齊同門}\hskip.8em MAKING THE NUMERATORS AGREE}
\CRow{n15}{15}{今有銀七貫目}{Two loans at compound interest}
\PHead{THE END OF THE BOOK}
\CRow{end}{}{右所述一十有五術}{Looking back, postscript, imprint}
\par\vskip 9pt\noindent{\small\color{Ink}Seki gives the problems no titles, only numbers. On the left are the first words of each question, on the right our own short titles.\par}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{o}{e}{english}
\bookmark[dest=SE-o-title,level=0]{AI-transcribed original}
\KanbunBody

\Unit{title}
\CoverHead{發微筭法　全}
\Folio{1r}%
\BookHead{發微算法序}
\Speak{頃歳算學行于世甚矣或立其門或著其書者不可枚擧也}
\Speak{茲有古今算法記設難題一十五問引而不發矣}
\Speak{爾來四方之算者雖手之其理高遠而苦難曉且未覩其荅書}
\Speak{予甞有志斯道故發其微意註術式而深藏筥底以恐外見矣}
\Speak{我門之學徒咸曰庶幾鋟梓廣其傳然則爲未學之徒不無小補}
\Speak{仍不顧文理之拙應其需名曰發微算法}
\Speak{至其演段精微之極依文繁多而事混雜省略之猶俟後賢之學者欲正焉而已}
\Signed{于時延寶二歳在甲寅十二月幾望　關氏孝和叙}

\Unit{contents}
\Folio{1v}%
\BookHead{○目録}
\Gate{n1}{○平圓解空門一問}
\Gate{n2}{○平立重積門四問}
\Gate{n6}{○鈎股積分門六問}
\Gate{n12}{○平形斜積門三問}
\Gate{n15}{○分子齊同門一問}
\Plain{共計一十五問}

\clearpage
\Unit{n1}
\Folio{2r}%
\BookHead{發微算法}
\BookHead{○古今筭法記一十五問之荅術}
\GateHead{○平圓解空門一問}
\NumBox{一}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.56pt] (0,0) circle[radius=3.07cm];
  \draw[line width=0.48pt] (0,1.25975) circle[radius=1.81025cm];
  \draw[line width=0.48pt] (-1.17581,-1.48507) circle[radius=1.17581cm];
  \draw[line width=0.48pt] (1.17581,-1.48507) circle[radius=1.17581cm];
  \node[inner sep=0pt,align=center] at (3.15,2.47) {大\\圓\\徑};
  \node[inner sep=0pt,align=center] at (0.02,1.33) {中\\圓};
  \node[inner sep=0pt,align=center] at (-1.18,-1.49) {小\\圓};
  \node[inner sep=0pt,align=center] at (1.18,-1.49) {小\\圓};
\end{tikzpicture}}
\Quest{今有平圓內如圖平圓空三箇外餘寸平積百二十歩只云從中圓徑寸而小圓徑寸者短五寸問大中小圓徑幾何}
\StepLine{a0024}{荅曰依左術得小圓徑}
\Plain{術曰立天元一爲小圓徑加入云數爲中圓徑自之得數寄甲位}
\StepLine{a0026}{列小圓徑自之得數倍之加入甲位以圓周率乘之得數寄乙位}
\StepLine{a0027}{列外餘積四之以圓\Folio{2v}%
徑率乘之得數加入乙位爲因圓周率大圓徑羃寄丙位}
\StepLine{a0028}{列小圓徑以甲位相乘亦以圓周率相乘得數寄丁位}
\StepLine{a0029}{列中圓徑四之得內減小圓徑餘以丙位乘之得內減丁位餘自乘之爲因中圓徑四箇與小圓徑二箇和羃因中圓徑羃因圓周率羃大圓徑羃寄左}
\StepLine{a0030}{列併中圓徑四箇與小圓徑二箇得數自之以甲位相乘亦以丙位相乘亦以圓周率相乘得數與寄左相消得開方式五乘方飜法開之得小圓徑仍推前術得大中圓徑各合問}

\Unit{n2}
\GateHead{○平立重積門四問}
\NumBox{二}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.54pt] (-0.89,2.52) rectangle (0.89,4.30);
  \coordinate (T) at (0,1.76);
  \coordinate (L) at (-1.84,0.52);
  \coordinate (R) at (1.91,0.50);
  \coordinate (M) at (-0.06,-0.77);
  \coordinate (B) at (-0.09,-3.04);
  \draw[line width=0.58pt] (T) -- (R) -- (1.89,-1.78) -- (B) -- (-1.88,-1.76) -- (L) -- cycle;
  \draw[line width=0.46pt] (L) -- (M) -- (R) (M) -- (B);
  \node[inner sep=0pt] at (0,3.83) {小};
  \node[inner sep=0pt] at (0.43,3.00) {平};
  \node[inner sep=0pt] at (-0.43,3.00) {方};
  \node[inner sep=0pt] at (-0.04,0.43) {大};
  \node[inner sep=0pt] at (0.91,-1.02) {立};
  \node[inner sep=0pt] at (-0.99,-1.02) {方};
\end{tikzpicture}}
\Quest{今有大立方小平方各一只云平方積爲實開立方之\Folio{3r}%
見商寸與立方積爲實開平方之見商寸二數共相併一尺別平方面寸與立方面寸和而七寸問平方面立方面幾何}
\StepLine{a0035}{荅曰依左術得立方面}
\Plain{術曰立天元一爲立方面再自乘之爲立方積寄甲位}
\StepLine{a0037}{列別云數內減立方面餘爲平方面自之爲平方積寄乙位}
\StepLine{a0038}{列只云數自之得內減甲位餘寄丙位}
\StepLine{a0039}{列只云數八之以乙位乘之得數寄丁位}
\StepLine{a0040}{列只云數以丙位乘之得內減乙位餘自乘之得數寄\Folio{3v}%
左}
\StepLine{a0041}{列丙位自之得數加入丁位以甲位相乘得數與寄左相消得開方式八乘方飜法開之得立方面以之減別云數餘即平方面也各合問}

\Unit{n3}
\NumBox{三}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (3.49,3.36) rectangle (7.03,6.90);
  \node[inner sep=0pt] at (5.26,6.12) {甲};
  \node[inner sep=0pt] at (5.26,5.13) {平};
  \node[inner sep=0pt] at (5.26,4.14) {方};
  \draw[line width=0.48pt] (3.79,0.00) rectangle (6.73,2.94);
  \node[inner sep=0pt] at (5.26,2.29) {乙};
  \node[inner sep=0pt] at (5.26,1.47) {平};
  \node[inner sep=0pt] at (5.26,0.65) {方};
  \draw[line width=0.48pt] (0.32,3.96) rectangle (2.68,6.32);
  \node[inner sep=0pt] at (1.50,5.64) {丙};
  \node[inner sep=0pt] at (1.95,4.69) {平};
  \node[inner sep=0pt] at (1.05,4.69) {方};
  \draw[line width=0.48pt] (0.32,0.51) rectangle (2.16,2.35);
  \node[inner sep=0pt] at (1.24,1.82) {丁};
  \node[inner sep=0pt] at (1.59,1.08) {平};
  \node[inner sep=0pt] at (0.89,1.08) {方};
\end{tikzpicture}}
\Quest{今有甲乙丙丁平方各一只云從甲方面寸而乙方面寸者短三寸從乙方面寸而丙方面寸者短七寸從丙方面寸而丁方面寸者短二尺三寸別列甲乙丙丁方面寸別々爲實開立方之見商寸各四和五尺五寸問甲乙丙丁方面幾何}
\StepLine{b0004}{荅曰依左術得丁方面爲實開立方之見商數}
\Folio{4r}%
\Plain{術曰立天元一爲丁方面爲實開立方之見商數以減別云數餘寄子位}
\StepLine{b0006}{列丁方面爲實開立方之見商數再自乘之爲丁方面加入丙丁方面差爲丙方面寄丑位}
\StepLine{b0007}{列乙丙方面差加入丑位爲乙方面寄寅位}
\StepLine{b0008}{列甲乙方面差加入寅位爲甲方面寄卯位}
\begin{Products}
\Pair{b0009}{子位六自乘}{三十六段}{子位。丑位羃相乘}{九段}
\Pair{}{子位。丑位。寅位相乘}{一十八段}{子位。丑位。卯位相乘}{一十八段}
\Pair{}{子位。寅位羃相乘}{九段}{子位。卯位羃相乘}{九段}
\end{Products}
\Plain{右六位相併得數寄辰位}
\begin{Products}
\Pair{b0016}{子位三乘羃。丑位相乘}{一百二十六段}{子位三乘羃。寅位相乘}{四十五段}
\Pair{}{子位三乘羃。卯位相乘}{四十五段}{子位。寅位。卯位相乘}{六十三段}
\end{Products}
\Plain{右四位相併得數寄巳位}
\begin{Products}
\Pair{b0021}{子位\Folio{4v}%
四乘羃。丑位相乘}{一百二十六段}{子位四乘羃。寅位相乘}{一十八段}
\Pair{}{子位四乘羃。卯位相乘}{一十八段}{子位羃。寅位。卯位相乘}{六十三段}
\end{Products}
\Plain{右四位相併得數寄午位}
\begin{Products}
\Pair{b0026}{子位七自乘}{九段}{子位羃。丑位羃相乘}{三十六段}
\Pair{}{子位羃。丑位。寅位相乘}{四十五段}{子位羃。丑位。卯位相乘}{四十五段}
\Pair{}{子位羃。寅位羃相乘}{九段}{子位羃。卯位羃相乘}{九段}
\end{Products}
\Plain{右六位相併得數寄未位}
\begin{Products}
\Pair{b0033}{子位八自乘}{一段}{子位再乘羃。丑位羃相乘}{八十四段}
\Pair{}{子位再乘羃。丑位。寅位相乘}{六十段}{子位再乘羃。丑位。卯位相乘}{六十段}
\Pair{}{子位再乘羃。寅位羃相乘}{三段}{子位再乘羃。卯位羃相乘}{三段}
\Single{}{丑位。寅位。卯位相乘}{二十一段}
\end{Products}
\Plain{右七位相併得數寄申位}
\begin{Products}
\Pair{b0041}{子位五乘羃。丑位相乘}{八十四段}{子\Folio{5r}%
位五乘羃。寅位相乘}{三段}
\Pair{}{子位五乘羃。卯位相乘}{三段}{子位再乘羃。寅位。卯位相乘}{二十一段}
\Pair{}{丑位再自乘}{一段}{丑位羃。寅位相乘}{三段}
\Pair{}{丑位羃。卯位相乘}{三段}{丑位。寅位羃相乘}{三段}
\Pair{}{丑位。卯位羃相乘}{三段}{寅位再自乘}{一段}
\Pair{}{寅位羃。卯位相乘}{三段}{寅位。卯位羃相乘}{三段}
\Single{}{卯位再自乘}{一段}
\end{Products}
\Plain{右一十三位相併得數寄酉位}
\begin{Products}
\Pair{b0055}{丑位羃。辰位再乘羃相乘}{一段}{丑位羃。辰位。巳位羃相乘}{三段}
\Pair{}{丑位。辰位。午位。酉位相乘}{三段}{丑位。辰位。未位。申位相乘}{三段}
\Pair{}{丑位。巳位。午位。申位相乘}{三段}{丑位。巳位。未位。酉位相乘}{三段}
\Pair{}{丑位。午位再乘羃相乘}{一段}{丑位。午位。未位羃相乘}{三段}
\Pair{}{申位再自乘}{一段}{申位。酉位羃相乘}{三段}
\end{Products}
\Plain{右一十位相併得數寄\Folio{5v}%
左}
\begin{Products}
\Pair{b0066}{丑位羃。辰位羃。巳位相乘}{三段}{丑位羃。巳位再乘羃相乘}{一段}
\Pair{}{丑位。辰位。午位。申位相乘}{三段}{丑位。辰位。未位。酉位相乘}{三段}
\Pair{}{丑位。巳位。午位。酉位相乘}{三段}{丑位。巳位。未位。申位相乘}{三段}
\Pair{}{丑位。午位羃。未位相乘}{三段}{丑位。未位再乘羃相乘}{一段}
\Pair{}{申位羃。酉位相乘}{三段}{酉位再自乘}{一段}
\end{Products}
\Plain{右一十位相併得數與寄左相消得開方式二十六乘方飜法開之得丁方面爲實開立方之見商數仍推前術得甲乙丙丁方面各合問}

\Unit{n4}
\NumBox{四}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.46pt] (0.00,7.61) -- (1.33,6.86) -- (1.33,5.38) -- (0.00,4.63) -- (-1.33,5.38) -- (-1.33,6.86) -- cycle;
  \draw[line width=0.46pt] (-1.33,6.86) -- (0.00,6.11) -- (1.33,6.86);
  \draw[line width=0.46pt] (0.00,6.11) -- (0.00,4.63);
  \node[inner sep=0pt] at (0.00,6.86) {甲};
  \node[inner sep=0pt] at (0.67,5.75) {立};
  \node[inner sep=0pt] at (-0.66,5.75) {方};
  \draw[line width=0.46pt] (-0.09,4.43) -- (0.99,3.82) -- (0.99,2.58) -- (-0.09,1.97) -- (-1.17,2.58) -- (-1.17,3.82) -- cycle;
  \draw[line width=0.46pt] (-1.17,3.82) -- (-0.09,3.21) -- (0.99,3.82);
  \draw[line width=0.46pt] (-0.09,3.21) -- (-0.09,1.97);
  \node[inner sep=0pt] at (-0.09,3.82) {乙};
  \node[inner sep=0pt] at (0.45,2.89) {立};
  \node[inner sep=0pt] at (-0.63,2.89) {方};
  \draw[line width=0.46pt] (-0.13,1.80) -- (0.64,1.35) -- (0.64,0.45) -- (-0.13,0.00) -- (-0.90,0.45) -- (-0.90,1.35) -- cycle;
  \draw[line width=0.46pt] (-0.90,1.35) -- (-0.13,0.90) -- (0.64,1.35);
  \draw[line width=0.46pt] (-0.13,0.90) -- (-0.13,0.00);
  \node[inner sep=0pt] at (-0.13,1.35) {丙};
  \node[inner sep=0pt] at (0.26,0.68) {立};
  \node[inner sep=0pt] at (-0.51,0.68) {方};
\end{tikzpicture}}
\Quest{今有甲乙丙立方各一只云甲積與乙積相併共寸立積十三萬七千三百四十坪又乙積與丙積相併共寸立積十二萬千七百五十坪別甲方面寸爲實開平方\Folio{6r}%
之見商寸與乙方面寸爲實開立方之見商寸及丙方面寸爲實開三乘方之見商寸各三和一尺二寸問甲乙丙方面各幾何}
\StepLine{b0080}{荅曰依左術得丙方面爲實開三乘方之見商數}
\Plain{術曰立天元一爲丙方面爲實開三乘方之見商數以減別云數餘寄子位}
\StepLine{b0082}{列丙方面爲實開三乘方之見商數三自乘之爲丙方面再自乘之爲丙積以\Folio{6v}%
減又云數餘爲乙積寄丑位}
\StepLine{b0083}{列先云數內減丑位餘爲甲積寄寅位}
\begin{Products}
\Pair{b0084}{子位一十三自乘}{三十六段}{子位羃。寅位羃相乘}{九段}
\end{Products}
\Plain{右二位相併得數寄卯位}
\begin{Products}
\Pair{b0087}{子位四乘羃。丑位相乘}{二百五十二段}{子位七乘羃。寅位相乘}{一百二十六段}
\end{Products}
\Plain{右二位相併得數寄辰位}
\begin{Products}
\Single{b0090}{子位九乘羃。寅位相乘}{一百二十六段}
\end{Products}
\Plain{得數寄巳位}
\begin{Products}
\Pair{b0092}{子位一十五自乘}{九段}{子位六乘羃。丑位相乘}{七十二段}
\Pair{}{子位。丑位。寅位相乘}{一十八段}{子位三乘羃。寅位羃相乘}{三十六段}
\end{Products}
\Plain{右四位相併得數寄午位}
\begin{Products}
\Pair{b0097}{子位一十七自乘}{一段}{子位五乘羃。寅位羃相乘}{八十四段}
\Single{}{丑位自乘}{一段}
\end{Products}
\Plain{右三位相併得數寄未位}
\begin{Products}
\Single{b0101}{子位八乘羃。丑位相乘}{二段}
\Single{}{子位再乘羃。丑位。寅位相乘}{一百\Folio{7r}%
六十八段}
\Pair{}{子位一十一乘羃。寅位相乘}{八十四段}{寅位再自乘}{一段}
\end{Products}
\Plain{右四位相併得數寄申位}
\begin{Products}
\Pair{b0106}{寅位羃。卯位再乘羃相乘}{一段}{寅位羃。卯位。辰位羃相乘}{三段}
\Pair{}{寅位。卯位。巳位。申位相乘}{三段}{寅位。卯位。午位。未位相乘}{三段}
\Pair{}{寅位。辰位。巳位。未位相乘}{三段}{寅位。辰位。午位。申位相乘}{三段}
\Pair{}{寅位。巳位再乘羃相乘}{一段}{寅位。巳位。午位羃相乘}{三段}
\Pair{}{未位再自乘}{一段}{未位。申位羃相乘}{三段}
\end{Products}
\Plain{右一十位相併得數寄左}
\begin{Products}
\Pair{b0117}{寅位羃。卯位羃。辰位相乘}{三段}{寅位羃。辰位再乘羃相乘}{一段}
\Pair{}{寅位。卯位。巳位。未位相乘}{三段}{寅位。卯位。午位。申位相乘}{三段}
\Pair{}{寅位。辰位。巳位。申位相乘}{三段}{寅位。辰位。午位。未位相乘}{三段}
\Pair{}{寅位。巳位羃。午位相乘}{三段}{寅\Folio{7v}%
位。午位再乘羃相乘}{一段}
\Pair{}{未位羃。申位相乘}{三段}{申位再自乘}{一段}
\end{Products}
\Plain{右一十位相併得數與寄左相消得開方式一百七乘方\Slp{s71a}飜法開之得丙方面爲實開三乘方之見商數仍推前術得甲乙丙方面各合問}

\Unit{n5}
\NumBox{五}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.46pt] (0.000,7.532) -- (0.972,7.060) -- (0.984,5.944) -- (0.000,5.504) -- (-0.992,5.920) -- (-0.992,7.032) -- cycle;
  \draw[line width=0.46pt] (-0.992,7.032) -- (0.012,6.616) -- (0.972,7.060);
  \draw[line width=0.46pt] (0.012,6.616) -- (0.000,5.504);
  \node[inner sep=0pt,font=\normalsize] at (0.004,7.076) {甲};
  \node[inner sep=0pt,font=\normalsize] at (0.468,6.348) {立};
  \node[inner sep=0pt,font=\normalsize] at (-0.484,6.328) {方};
  \draw[line width=0.46pt] (0.012,5.388) -- (0.828,5.008) -- (0.820,4.076) -- (-0.016,3.744) -- (-0.832,4.016) -- (-0.848,4.960) -- cycle;
  \draw[line width=0.46pt] (-0.848,4.960) -- (-0.024,4.708) -- (0.828,5.008);
  \draw[line width=0.46pt] (-0.024,4.708) -- (-0.016,3.744);
  \node[inner sep=0pt,font=\normalsize] at (-0.004,5.052) {乙};
  \node[inner sep=0pt,font=\normalsize] at (0.372,4.420) {立};
  \node[inner sep=0pt,font=\normalsize] at (-0.420,4.432) {方};
  \draw[line width=0.46pt] (0.004,3.664) -- (0.700,3.332) -- (0.720,2.564) -- (0.008,2.212) -- (-0.728,2.520) -- (-0.724,3.308) -- cycle;
  \draw[line width=0.46pt] (-0.724,3.308) -- (0.000,3.012) -- (0.700,3.332);
  \draw[line width=0.46pt] (0.000,3.012) -- (0.008,2.212);
  \node[inner sep=0pt,font=\small] at (0.008,3.348) {丙};
  \node[inner sep=0pt,font=\small] at (0.360,2.820) {立};
  \node[inner sep=0pt,font=\small] at (-0.360,2.836) {方};
  \draw[line width=0.46pt] (0.020,2.092) -- (0.548,1.832) -- (0.548,1.228) -- (0.036,1.008) -- (-0.520,1.228) -- (-0.528,1.840) -- cycle;
  \draw[line width=0.46pt] (-0.528,1.840) -- (0.024,1.640) -- (0.548,1.832);
  \draw[line width=0.46pt] (0.024,1.640) -- (0.036,1.008);
  \node[inner sep=0pt,font=\footnotesize] at (0.004,1.860) {丁};
  \node[inner sep=0pt,font=\footnotesize] at (0.268,1.440) {立};
  \node[inner sep=0pt,font=\footnotesize] at (-0.240,1.468) {方};
  \draw[line width=0.46pt] (0.032,0.896) -- (0.444,0.668) -- (0.444,0.224) -- (0.036,0.000) -- (-0.376,0.216) -- (-0.380,0.672) -- cycle;
  \draw[line width=0.46pt] (-0.380,0.672) -- (0.032,0.460) -- (0.444,0.668);
  \draw[line width=0.46pt] (0.032,0.460) -- (0.036,0.000);
  \node[inner sep=0pt,font=\scriptsize] at (0.036,0.680) {戊};
  \node[inner sep=0pt,font=\scriptsize] at (0.244,0.340) {立};
  \node[inner sep=0pt,font=\scriptsize] at (-0.188,0.352) {方};
\end{tikzpicture}}
\Quest{今有甲乙丙丁戊立方各一只云甲積與乙積相併共寸立積七百坪又丙丁戊積各三和共寸立積五百坪問甲乙丙丁戊方面各幾何〔乃甲乙丙丁戊方面之差各同寸也〕}
\Folio{8r}%
\StepLine{c0004}{荅曰依左術得戊方面}
\Plain{術曰立天元一爲戊方面再自乘之爲戊積寄子位}
\StepLine{c0006}{列併先云數三段與子位一十五段得內減又云數七段餘寄丑位}
\StepLine{c0007}{列併先云數九段\Sic{s80a}與又云數九十一段得內減子位二百五十五段餘寄寅位}
\begin{Products}
\Single{c0008}{子位羃。丑位相乘}{二千一百八十二萬九千五百段}
\Single{}{子位。丑位羃相乘}{三十六萬五千零一十段}
\Single{}{子位。丑位。寅位相乘}{一十七萬七千三百三十段}
\end{Products}
\Plain{右三位相併得數寄左}
\begin{Products}
\Pair{c0012}{子位。寅位羃相乘}{六千六百段}{寅位再自乘}{四十九段}
\end{Products}
\Plain{右二位相併得數與寄左相消得開方式八乘方開之得戊方面仍推前術得甲乙丙丁方面各合問}

\Unit{n6}
\GateHead{○鈎股積分門六問}
\Folio{8v}%
\NumBox{六}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (0.00,6.41) -- (0.02,0.00) -- (9.84,0.10);
  \draw[line width=0.48pt] (0.13,6.33) -- (9.80,0.14);
  \node[align=center,inner sep=0pt] at (-0.29,3.54) {問\\鈎};
  \node[align=center,inner sep=0pt,rotate=90] at (3.96,-0.25) {問\\股};
  \node[align=center,inner sep=0pt,rotate=-123] at (4.22,4.01) {問\\弦};
\end{tikzpicture}}
\Quest{今有鈎股弦只云鈎再自乘得數與弦再自乘得數二數相併共寸立積七百坪別股再自乘得數與亦弦再自乘得數二數相併共寸立積九百坪問鈎股弦各幾何}
\StepLine{c0019}{荅曰依左術得鈎}
\Plain{術曰立天元一爲鈎再自乘之得數以減只云數餘爲弦再自乘數自之得數寄甲位}
\StepLine{c0021}{列別云數內減弦再自乘數餘爲股再自乘數自之得數寄乙位}
\StepLine{c0022}{列鈎五自乘之得數寄丙位}
\StepLine{c0023}{列甲位內併減乙丙位餘再自乘之爲因鈎五乘羃因股五乘羃二十七段弦五乘羃寄左}
\StepLine{c0024}{列甲位以乙位相乘亦以丙位\Folio{9r}%
相乘得數就分以二十七乘之與寄左相消得開方式}
\Plain{一十七乘方翻法開之得鈎仍推前術得股弦各合問}

\Unit{n7}
\NumBox{七}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (0.03,6.51) -- (0.00,0.00) -- (9.84,-0.01) -- cycle;
  \draw[line width=0.46pt] (0.00,0.00) -- (3.17,4.36);
  \node[align=center,inner sep=0pt] at (-0.29,3.54) {問\\鈎};
  \node[align=center,inner sep=0pt,rotate=90] at (3.96,-0.25) {問\\股};
  \node[align=center,inner sep=0pt,rotate=-124] at (4.58,3.92) {問\\弦};
  \node[align=center,inner sep=0pt,rotate=144] at (1.14,2.18) {問\\中\\鈎};
\end{tikzpicture}}
\Quest{今有鈎股弦只云弦爲實開平方之見商寸與股爲實開立方之見商寸共和二尺別鈎爲實開立方之見商寸與中鈎爲實開三乘方之見商寸共和五寸問鈎股弦幾何}
\StepLine{c0029}{荅曰依左術得鈎爲實開立方之見商數}
\Plain{術曰立天元一爲鈎爲實開立方之見商數再自乘之爲鈎寄甲位}
\StepLine{c0031}{列別云數內減鈎爲實開立方之\Folio{9v}%
見商數餘爲中鈎爲實開三乘方之見商數三自乘之爲中鈎寄乙位}
\StepLine{c0032}{列甲位自乘之得內減乙位羃餘寄丙位}
\begin{Products}
\Pair{c0033}{只云數。甲位四乘羃。乙位相乘}{六段}{只云數三乘羃。甲位羃。丙位相乘}{三段}
\Single{}{甲位五自乘}{一段}
\end{Products}
\Plain{右三位相併得數寄丁位}
\begin{Products}
\Pair{c0037}{只云數羃。甲位三乘羃。丙位相乘}{三段}{只云數五乘羃。丙位羃相乘}{一段}
\Single{}{甲位五乘羃。乙位羃相乘}{一段}
\end{Products}
\Plain{右三位相併得數寄戊位}
\StepLine{c0041}{只云數再乘羃。甲位再乘羃。乙位。丙位相乘二段得數寄己位}
\begin{Products}
\Pair{c0042}{丙位。丁位羃相乘}{一段}{戊位。己位相乘}{二段}
\end{Products}
\Plain{右二位相併得數寄左}
\StepLine{c0045}{戊位羃與己位羃相併之得數與寄左相消得開方式}
\Plain{五十一乘方\Slp{s91a}飜法開之得鈎爲實\Folio{10r}%
開立方之見商數仍推前術得鈎股弦中鈎各合問}

\Unit{n8}
\NumBox{八}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (0,0) -- (0,6.14) -- (9.24,0) -- cycle;
  \node[align=center,inner sep=0pt] at (-0.385,3.30946) {問\\鈎};
  \node[align=center,inner sep=0pt,rotate=90] at (4.1118,-0.38) {問\\股};
  \node[align=center,inner sep=0pt,rotate=56.39588] at (4.69976,3.69964) {問\\弦};
\end{tikzpicture}}
\Quest{今有鈎股弦只云列鈎股弦三和爲實開立方之見商寸加入積共寸平積五百歩別股再自乘得數與鈎再自乘得數二數相併共寸立積九萬坪問鈎股弦幾何}
\StepLine{d0004}{荅曰依左術得鈎股弦三和爲實開立方之見商數}
\Plain{術曰立天元一爲鈎股弦三和爲實開立方之見商數以減只云數餘四之爲四段鈎股積寄甲位}
\StepLine{d0006}{列鈎股弦三和爲實開立方之見商數再自乘之爲鈎股弦三和自之加入甲位爲因鈎股弦三和二箇鈎\Folio{10v}%
股和寄乙位}
\StepLine{d0007}{列鈎股弦三和再自乘之以別云數相乘得數八之得數寄丙位}
\StepLine{d0008}{列乙位再自乘之得內減丙位餘爲因鈎股弦三和再乘羃因鈎股和四十八段鈎股積寄左}
\StepLine{d0009}{列鈎股弦三和自之以甲位相乘亦以乙位相乘得數就分六之與寄左相消得開方式一十七乘方翻法開之得鈎股弦三和爲實開立方之見商數仍推前術得鈎股弦各合問}

\Unit{n9}
\NumBox{九}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (0,0) -- (0,6.18) -- (9.56,0) -- cycle;
  \draw[line width=0.46pt] (2.17821,2.17821) circle[radius=2.17821cm];
  \node[align=center,inner sep=0pt] at (-0.385,3.33102) {問\\鈎};
  \node[align=center,inner sep=0pt,rotate=90] at (4.2542,-0.38) {問\\股};
  \node[align=center,inner sep=0pt,rotate=57.11961] at (4.85144,3.72068) {問\\弦};
  \node[align=center,inner sep=0pt] at (2.17821,2.17821) {問\\圓\\徑};
\end{tikzpicture}}
\Quest{今有鈎股弦內如圖平圓空外餘寸平積百五十歩只云鈎再自乘得數與股再自乘得數二數相併共寸立積九萬坪問圓徑鈎股弦幾何}
\StepLine{d0012}{荅曰依左術得圓徑}
\Folio{11r}%
\Plain{術曰立天元一爲圓徑自之以圓周率乘之得數寄甲位}
\StepLine{d0015}{列外餘積四之以圓徑率乘之得數加入甲位爲因圓徑率四段鈎股積寄乙位}
\StepLine{d0016}{列圓徑自之以圓徑率乘之得數加入乙位爲因圓徑率因圓徑二箇鈎股和寄丙位}
\StepLine{d0017}{列圓徑以圓徑率乘之得數再自乘之以云數相乘八之得數寄丁位}
\StepLine{d0018}{列丙位再自乘得內減丁位餘爲因圓徑率再乘羃因圓徑再乘羃因鈎股和四十八段鈎股積寄左}
\StepLine{d0019}{列圓徑自之以乙位相乘亦以丙位相乘亦以圓徑率相乘得數就分六之與寄左相消得開方式五乘方飜法\Folio{11v}%
開之得圓徑仍推前術得鈎股弦各合問}

\Unit{n10}
\NumBox{十}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (0,0) -- (0,6.3) -- (9.85,0) -- cycle;
  \draw[line width=0.46pt] (0,0) rectangle (3.84241,3.84241);
  \draw[line width=0.46pt] (0,0) -- (2.85963,4.471);
  \node[align=center,inner sep=0pt] at (-0.385,3.3957) {問\\鈎};
  \node[align=center,inner sep=0pt,rotate=90] at (4.38325,-0.38) {問\\股};
  \node[align=center,inner sep=0pt,rotate=57.39727] at (4.9889,3.7838) {問\\弦};
  \node[align=center,inner sep=0pt] at (3.29,1.88) {問\\方\\面};
  \node[align=center,inner sep=0pt,rotate=147.39727] at (1.142,2.54) {問\\中\\鈎};
\end{tikzpicture}}
\Quest{今有鈎股弦內如圖平方空外餘寸平積三百五十歩只云股取七分之五得數與亦中鈎取三分之二得數二數相併共四尺五寸問鈎股弦中鈎方面各幾何}
\StepLine{d0023}{荅曰依左術得股}
\Plain{術曰立天元一爲股以前分子五乘之得數寄甲位}
\StepLine{d0025}{列云數以前分母七乘之得內減甲位餘以後分母三乘之爲一十四箇中鈎自之爲一百九十六段中鈎羃寄乙位}
\StepLine{d0026}{列股自之得數就分以一百九十六乘之得內減乙位餘爲一百九十六段長弦羃寄\Folio{12r}%
丙位}
\StepLine{d0027}{列外餘積四之以丙位乘之得數寄丁位}
\StepLine{d0028}{列股三自乘之得數就分以一百九十六乘之得內減丁位餘自之得數以乙位相乘爲因股三乘羃因長弦羃三千零一十一萬八千一百四十四段外餘積羃寄左}
\StepLine{d0029}{列股三自乘之以外餘積羃相乘亦以丙位相乘得數就分以一十五萬三千六百六十四乘之與寄左相消得開方式九乘方翻法開之得股仍推前術得鈎弦中鈎方面各合問}

\Unit{n11}
\NumBox{十一}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (0,0) -- (0,6.32) -- (9.6,0) -- cycle;
  \draw[line width=0.46pt] (0,0) -- (2.90265,4.40909);
  \draw[line width=0.46pt] (2.90265,4.40909) -- (1.75034,2.65875) -- (0,3.81106) -- (1.15231,5.5614);
  \draw[line width=0.46pt] (3.43019,1.84858) circle[radius=1.84858cm];
  \node[align=center,inner sep=0pt] at (-0.385,3.40648) {問\\鈎};
  \node[align=center,inner sep=0pt,rotate=90] at (4.272,-0.38) {問\\股};
  \node[align=center,inner sep=0pt,rotate=56.64176] at (4.8704,3.79432) {問\\弦};
  \node[align=center,inner sep=0pt,rotate=146.64176] at (1.45133,4.11008) {問\\方};
  \node[align=center,inner sep=0pt,rotate=146.64176] at (3.43019,1.84858) {問\\圓\\徑};
\end{tikzpicture}}
\Quest{今有鈎股弦內如圖隔中鈎大平圓小平方空只云從方面寸而圓徑寸者長一尺六寸五分又從弦寸而股寸者短五寸五分問鈎股弦方面圓徑幾何}
\Folio{12v}%
\StepLine{d0033}{荅曰依左術得股}
\Plain{術曰立天元一爲股加入又云數爲弦以先云數乘之得數寄甲位}
\StepLine{d0035}{列又云數以股乘之得數加入甲位得數自之爲因弦羃方面與中鈎差羃寄乙位}
\StepLine{d0036}{列弦自之得內減股羃餘爲鈎羃以乙位乘之爲因股羃因弦羃方羃寄丙位}
\StepLine{d0037}{列股自之以乙位乘之爲因股羃因弦羃方面與中鈎差羃寄丁位}
\StepLine{d0038}{列股三自乘之以鈎羃乘之爲因股羃因弦羃中鈎羃內併減丙丁位餘自之爲因股三乘羃因弦三乘羃因方面與中鈎差羃四段方羃寄左}
\StepLine{d0039}{列丙位以丁位相乘得數\Folio{13r}%
就分四之與寄左相消得開方式九乘方飜法開之得股仍推前術得鈎弦方面圓徑各合問}

\Unit{n12}
\GateHead{○平形斜積門三問}
\NumBox{十二}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \coordinate (L) at (0,0);
  \coordinate (T) at (3.13,4.96);
  \coordinate (R) at (9.40,-0.10);
  \coordinate (P) at (4.00,2.77);
  \draw[line width=0.58pt] (L) -- (T) -- (R) -- cycle;
  \draw[line width=0.46pt] (L) -- (P) -- (T) (P) -- (R);
  \node[align=center,inner sep=0pt,rotate=89.4] at (4.52,-0.40) {大\\斜};
  \node[align=center,inner sep=0pt,rotate=51.1] at (6.70,2.57) {中\\斜};
  \node[align=center,inner sep=0pt,rotate=-32.3] at (1.33,2.72) {小\\斜};
  \node[align=center,inner sep=0pt,rotate=62.0] at (5.96,1.35) {甲\\斜};
  \node[align=center,inner sep=0pt,rotate=-55.3] at (2.49,1.26) {乙\\斜};
  \node[align=center,inner sep=0pt,rotate=-158.3] at (3.32,3.54) {丙\\斜};
\end{tikzpicture}}
\Quest{今有三斜內如圖甲乙丙斜甲斜六寸乙斜四寸丙斜一寸四分四七只云大斜再自乘得數與小斜再自乘得數二數相併共寸立積六百三十七坪別中斜再自乘得數與又大斜再自乘得數二數相併共寸立積八百五十五坪問大中小斜各幾何}
\StepLine{e0005}{荅曰依左術得大斜}
\Folio{13v}%
\Plain{術曰立天元一爲大斜再自乘得數以減只云數餘爲小斜再自乘數自之得數寄子位}
\StepLine{e0007}{列別云數內減大斜再自乘數餘爲中斜再自乘數自之得數寄丑位}
\StepLine{e0008}{列併甲斜羃與乙斜羃得數寄寅位}
\StepLine{e0009}{列併大斜羃與乙斜羃得內減甲斜羃餘以甲斜羃相乘得數列併大斜羃與甲斜羃得內減乙斜羃餘以丙斜羃相乘得數右二位相併得數寄卯位}
\StepLine{e0010}{列併大斜羃甲斜羃及丙斜羃得內減乙斜羃餘以乙斜羃相乘得數列大斜羃內減甲斜羃餘以丙斜羃相乘得數右二位相併得數寄辰位}
\StepLine{e0011}{列併大斜羃與丙斜羃得內減乙斜羃餘以丙斜羃相乘得數列乙斜羃內減丙斜\Folio{14r}%
羃餘以甲斜羃相乘得數右二位相併之以大斜羃乘之得數寄巳位}
\begin{Products}
\Pair{e0012}{大斜羃。甲斜羃。子位。辰位相乘}{三段}{大斜羃。子位。寅位。卯位相乘}{六段}
\Pair{}{甲斜羃。乙斜羃。子位。卯位相乘}{三段}{乙斜羃。巳位羃相乘}{三段}
\Single{}{辰位羃。巳位相乘}{三段}
\end{Products}
\Plain{右五位相併得數寄午位}
\begin{Products}
\Pair{e0018}{大斜三乘羃。子位。卯位相乘}{三段}{甲斜羃。子位。寅位。辰位相乘}{三段}
\Pair{}{乙斜三乘羃。丑位。辰位相乘}{三段}{子位。寅位羃。卯位相乘}{三段}
\end{Products}
\Plain{右四位相併得數寄未位}
\begin{Products}
\Pair{e0023}{大斜羃。子位。卯位羃相乘}{三段}{甲斜羃。子位。寅位。巳位相乘}{三段}
\Pair{}{乙斜三乘羃。丑位。巳位相乘}{三段}{乙斜羃。丑位。辰位羃相乘}{三段}
\end{Products}
\Plain{右四位相併得數寄申位}
\begin{Products}
\Pair{e0028}{大斜羃。甲斜羃。子位。巳位相乘}{三段}{\Folio{14v}%
甲斜羃。子位。卯位。辰位相乘}{三段}
\Pair{}{子位。寅位。卯位羃相乘}{三段}{辰位。巳位羃相乘}{三段}
\end{Products}
\Plain{右四位相併得數寄酉位}
\begin{Products}
\Pair{e0033}{大斜五乘羃。子位。丑位相乘}{一段}{大斜羃。子位。丑位。寅位羃相乘}{三段}
\Single{}{甲斜五乘羃。子位羃相乘}{一段}
\Single{}{甲斜羃。乙斜羃。子位。丑位。寅位相乘}{三段}
\Pair{}{甲斜羃。子位。卯位。巳位相乘}{三段}{乙斜五乘羃。丑位羃相乘}{一段}
\Single{}{巳位再自乘}{一段}
\end{Products}
\Plain{右七位相併得數寄戌位}
\begin{Products}
\Single{e0041}{大斜三乘羃。子位。丑位。寅位相乘}{三段}
\Single{}{大斜羃。甲斜羃。乙斜羃。子位。丑位相乘}{三段}
\Pair{}{乙斜羃。丑位。辰位。巳位相乘}{六段}{子位。丑位。寅位再乘羃相乘}{一段}
\Pair{}{子位。卯位再乘羃相乘}{一段}{丑位。辰位再乘羃相乘}{一段}
\end{Products}
\Plain{右六位相併得數寄亥位}
\begin{Products}
\Pair{e0048}{丑位羃。\Folio{15r}%
午位再乘羃相乘}{一段}{丑位羃。午位。未位羃相乘}{三段}
\Pair{}{丑位。午位。申位。亥位相乘}{三段}{丑位。午位。酉位。戌位相乘}{三段}
\Pair{}{丑位。未位。申位。戌位相乘}{三段}{丑位。未位。酉位。亥位相乘}{三段}
\Pair{}{丑位。申位再乘羃相乘}{一段}{丑位。申位。酉位羃相乘}{三段}
\Pair{}{戌位再自乘}{一段}{戌位。亥位羃相乘}{三段}
\end{Products}
\Plain{右一十位相併得數寄左}
\begin{Products}
\Pair{e0059}{丑位羃。午位羃。未位相乘}{三段}{丑位羃。未位再乘羃相乘}{一段}
\Pair{}{丑位。午位。申位。戌位相乘}{三段}{丑位。午位。酉位。亥位相乘}{三段}
\Pair{}{丑位。未位。申位。亥位相乘}{三段}{丑位。未位。酉位。戌位相乘}{三段}
\Pair{}{丑位。申位羃。酉位相乘}{三段}{丑位。酉位再乘羃相乘}{一段}
\Pair{}{戌位羃。亥位相乘}{三段}{亥位再自乘}{一段}
\end{Products}
\Plain{右一十位相併得數與寄左相\Folio{15v}%
消得開方式五十三乘方飜法開之得大斜仍推前術得中小斜各合問}

\Unit{n13}
\NumBox{十三}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \coordinate (P) at (0,6.08);
  \coordinate (Q) at (6.08,2.88);
  \coordinate (R) at (4.17,0);
  \draw[line width=0.58pt] (P) -- (6.08,6.08) -- (6.08,0) -- (0,0) -- cycle;
  \draw[line width=0.46pt] (P) -- (Q) -- (R) -- cycle;
  \node[align=center,inner sep=0pt] at (-0.39,3.04) {方\\面};
  \node[rotate=90,inner sep=0pt] at (2.90,6.44) {同};
  \node[inner sep=0pt] at (6.45,3.37) {同};
  \node[rotate=-90,inner sep=0pt] at (3.08,-0.36) {同};
  \node[align=center,rotate=-145.6,inner sep=0pt] at (2.97,2.50) {大\\斜};
  \node[align=center,rotate=-117.8,inner sep=0pt] at (3.86,3.62) {中\\斜};
  \node[align=center,rotate=146.4,inner sep=0pt] at (4.97,1.81) {小\\斜};
\end{tikzpicture}}
\Quest{今有平方內如圖三斜只云大斜再自乘得數與小斜再自乘得數二數相併共寸立積三千八百十七坪又云中斜再自乘得數與大斜再自乘得數二數相併共寸立積五千五百七十二坪平方面一尺二寸問大中小斜幾何}
\StepLine{f0004}{荅曰依左術得大斜}
\Plain{術曰立天元一爲大斜再自乘之得數以減先云數餘爲小斜再自乘數自之得數寄虛位}
\StepLine{f0006}{列又云數\Folio{16r}%
內減大斜再自乘數餘爲中斜再自乘數自之得數寄危位}
\StepLine{f0007}{列大斜羃一十二段內減方羃八段餘寄室位}
\StepLine{f0008}{列併大斜三乘羃六段與方三乘羃一十六段得內減大斜羃。方羃相乘八段餘寄壁位}
\StepLine{f0009}{列併大斜三乘羃一十二段與方三乘羃三十二段得內減大斜羃。方羃相乘三十二段餘寄奎位}
\StepLine{f0010}{列併大斜五乘羃四段大斜羃。方三乘羃相乘三十二段及危位四段得內併減大斜三乘羃。方羃相乘一十六段與虛位一段餘寄婁位}
\StepLine{f0011}{列併大斜三乘羃六段與方三乘羃三十二段得內減大斜羃。方羃相乘二十四段餘寄胃位}
\StepLine{f0012}{列併大斜三乘羃。方羃相乘二十四段與虛位四段得內併減大斜五乘羃四段與危位一段餘寄昴位}
\StepLine{f0013}{列\Folio{16v}%
併大斜七乘羃一段大斜三乘羃。方三乘羃相乘三十二段及大斜羃。危位相乘四段得內併減大斜五乘羃。方羃相乘八段大斜羃。虛位相乘四段及方羃。危位相乘八段餘寄畢位}
\begin{Products}
\Single{f0014}{大斜羃。方羃。虛位。危位。奎位相乘}{一千一百五十二段}
\Single{}{大斜羃。虛位。危位。室位。胃位相乘}{三十六段}
\Single{}{大斜羃。虛位。壁位。畢位相乘}{三十六段}
\Single{}{方羃。虛位。危位。昴位相乘}{二百八十八段}
\Pair{}{方羃。虛位。婁位羃相乘}{四十八段}{虛位羃。危位。室位相乘}{一百零八段}
\Pair{}{虛位羃。室位羃。壁位相乘}{三段}{虛位羃。壁位羃相乘}{一十八段}
\Pair{}{虛位。危位。奎位。胃位相乘}{一十八段}{虛位。室位。奎位。畢位相乘}{三段}
\Pair{}{虛位。壁位。婁位。胃位相乘}{三段}{虛位。婁位。畢位相乘}{一十八段}
\Pair{}{胃位。畢位羃相乘}{三段}{昴位\Folio{17r}%
羃。畢位相乘}{三段}
\end{Products}
\Plain{右一十四位相併得數寄觜位}
\begin{Products}
\Single{f0029}{大斜三乘羃。虛位。危位。奎位相乘}{四百三十二段}
\Single{}{大斜羃。虛位。危位。昴位相乘}{二百一十六段}
\Single{}{大斜羃。虛位。婁位羃相乘}{三十六段}
\Single{}{方三乘羃。虛位。危位。奎位相乘}{七百六十八段}
\Single{}{方羃。虛位。危位。室位。胃位相乘}{四十八段}
\Pair{}{方羃。虛位。壁位。畢位相乘}{四十八段}{虛位。室位。婁位。昴位相乘}{三段}
\Pair{}{虛位。壁位。奎位。昴位相乘}{三段}{虛位。奎位羃。婁位相乘}{三段}
\Single{}{危位。胃位羃。昴位相乘}{三段}
\end{Products}
\Plain{右一十位相併得數寄參位}
\begin{Products}
\Single{f0040}{大斜羃。方羃。虛位。危位。婁位相乘}{一千一百五十二段}
\Single{}{大斜羃。虛位。危位。壁位。胃位相乘}{三十六段}
\Single{}{大斜羃。虛位。危位。畢位相乘}{二百一十六段}
\Single{}{方羃。虛位。危位。室位。昴位相乘}{四十八段}
\Pair{}{方羃。虛位。\Folio{17v}%
危位。奎位羃相乘}{四十八段}{虛位羃。危位。室位羃相乘}{一十八段}
\Pair{}{虛位羃。危位。壁位相乘}{一百零八段}{虛位羃。室位。壁位羃相乘}{三段}
\Single{}{虛位。危位。室位。奎位。胃位相乘}{三段}
\Pair{}{虛位。室位。婁位。畢位相乘}{三段}{虛位。壁位。奎位。畢位相乘}{三段}
\Pair{}{虛位。危位。胃位。婁位相乘}{一十八段}{危位。胃位。昴位羃相乘}{三段}
\Single{}{危位。胃位羃。畢位相乘}{三段}
\end{Products}
\Plain{右一十四位相併得數寄井位}
\begin{Products}
\Single{f0055}{大斜三乘羃。虛位。危位。婁位相乘}{四百三十二段}
\Single{}{大斜羃。虛位。危位。室位。昴位相乘}{三十六段}
\Single{}{大斜羃。虛位。危位。奎位羃相乘}{三十六段}
\Single{}{方三乘羃。虛位。危位。婁位相乘}{七百六十八段}
\Single{}{方羃。虛位。危位。壁位。胃位相乘}{四十八段}
\Single{}{方羃。虛位。危位。畢位相乘}{二百八十八段}
\Pair{}{虛位。危位。奎位。昴位相\Folio{18r}%
乘}{一十八段}{虛位。壁位。婁位。昴位相乘}{三段}
\Pair{}{虛位。奎位。婁位羃相乘}{三段}{昴位。畢位羃相乘}{三段}
\end{Products}
\Plain{右一十位相併得數寄鬼位}
\begin{Products}
\Single{f0066}{大斜三乘羃。方羃。虛位。危位羃相乘}{六千九百一十二段}
\Single{}{大斜羃。虛位。危位。室位。畢位相乘}{三十六段}
\Single{}{大斜羃。虛位。危位羃。胃位相乘}{二百一十六段}
\Single{}{方五乘羃。虛位。危位羃相乘}{四千零九十六段}
\Single{}{方羃。虛位。危位。壁位。昴位相乘}{四十八段}
\Single{}{方羃。虛位。危位。奎位。婁位相乘}{九十六段}
\Pair{}{虛位羃。危位。室位再乘羃相乘}{一段}{虛位羃。危位。室位。壁位相乘}{三十六段}
\Single{}{虛位。危位。室位。婁位。胃位相乘}{三段}
\Single{}{虛位羃。危位羃相乘}{二百一十六段}
\Single{}{虛位。危位。壁位。奎位。胃位相乘}{三段}
\Pair{}{虛位。危位。奎位。畢位相乘}{一十八段}{虛位羃。壁位再乘羃相乘}{\Folio{18v}%
一段}
\Pair{}{虛位。壁位。婁位。畢位相乘}{三段}{危位羃。胃位再乘羃相乘}{一段}
\Single{}{畢位再自乘}{一段}
\end{Products}
\Plain{右一十六位相併得數寄柳位}
\begin{Products}
\Single{f0083}{大斜五乘羃。虛位。危位羃相乘}{一千七百二十八段}
\Single{}{大斜羃。方三乘羃。虛位。危位羃相乘}{九千二百一十六段}
\Single{}{大斜羃。虛位。危位。壁位。昴位相乘}{三十六段}
\Single{}{大斜羃。虛位。危位。奎位。婁位相乘}{七十二段}
\Single{}{方羃。虛位。危位。室位。畢位相乘}{四十八段}
\Single{}{方羃。虛位。危位羃。胃位相乘}{二百八十八段}
\Single{}{虛位。危位。室位。奎位。昴位相乘}{三段}
\Pair{}{虛位。危位。奎位再乘羃相乘}{一段}{虛位。危位。婁位。昴位相乘}{一十八段}
\Pair{}{虛位。婁位再乘羃相乘}{一段}{危位。胃位。昴位。畢位相乘}{六段}
\Single{}{危位。昴位再乘羃相乘}{一段}
\end{Products}
\Plain{右一十二位相併得數寄星位}
\begin{Products}
\Pair{f0096}{危位羃。觜位\Folio{19r}%
再乘羃相乘}{一段}{危位羃。觜位。參位羃相乘}{三段}
\Pair{}{危位。觜位。井位。星位相乘}{三段}{危位。觜位。鬼位。柳位相乘}{三段}
\Pair{}{危位。參位。井位。柳位相乘}{三段}{危位。參位。鬼位。星位相乘}{三段}
\Pair{}{危位。井位再乘羃相乘}{一段}{危位。井位。鬼位羃相乘}{三段}
\Pair{}{柳位再自乘}{一段}{柳位。星位羃相乘}{三段}
\end{Products}
\Plain{右一十位相併得數寄左}
\begin{Products}
\Pair{f0107}{危位羃。觜位羃。參位相乘}{三段}{危位羃。參位再乘羃相乘}{一段}
\Pair{}{危位。觜位。井位。柳位相乘}{三段}{危位。觜位。鬼位。星位相乘}{三段}
\Pair{}{危位。參位。井位。星位相乘}{三段}{危位。參位。鬼位。柳位相乘}{三段}
\Pair{}{危位。井位羃。鬼位相乘}{三段}{危位。鬼位再乘羃相乘}{一段}
\Pair{}{柳位羃。星位相乘}{三段}{星位再自乘}{一段}
\end{Products}
\Plain{右一十位相併得數與寄左相消得\Folio{19v}%
開方式七十一乘方翻法開之得大斜仍推前術得中小斜各合問}

\Unit{n14}
\NumBox{十四}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \coordinate (upper) at (2.74,7.04);
  \coordinate (right) at (5.95,4.63);
  \coordinate (lower) at (2.83,0.00);
  \coordinate (left) at (0.00,5.88);
  \draw[line width=0.58pt] (upper) -- (right) -- (lower) -- (left) -- cycle;
  \draw[line width=0.44pt] (upper) -- (lower);
  \draw[line width=0.38pt] (left) -- (right);
  \node[inner sep=0pt] at (3.15,3.72) {甲};
  \node[inner sep=0pt,rotate=25.7] at (1.42,3.89) {乙};
  \node[inner sep=0pt,rotate=-34.0] at (4.68,3.39) {丙};
  \node[inner sep=0pt,rotate=-101.9] at (3.55,4.70) {丁};
  \node[inner sep=0pt,rotate=53.1] at (4.35,6.32) {戊};
  \node[inner sep=0pt,rotate=-67.0] at (1.38,6.90) {己};
\end{tikzpicture}}
\Quest{今有兩平錐\footnote{甲乙丙丁戊己は平面上の四辺形の四辺と二本の対角線である。本文に書かれていない六つめの条件はここから出る。}只云列甲乙丙丁戊己寸各別々再自乘之各其差云則者}
\Quest{從甲數而乙數者少寸立積二百七十一坪}
\Quest{從乙數而丙數者少寸立積二百十七坪}
\Quest{從丙數而丁數者少寸立積六十坪零八分\Slp{s191a}}
\Quest{從丁數而戊數者少寸立積三百二十六坪二分}
\Quest{從戊數而己數者少寸立積六十一坪}
\Quest{問甲乙丙丁戊己幾何}
\StepLine{g0010}{荅曰得甲術一千四百五十七乘方飜法也演脫\Folio{20r}%
多端而文繁故略之乃其起術演段大概曰}
\StepLine{g0011}{立天元一爲甲依之得乙丙丁戊己各再自乘數從是}
\StepLine{g0012}{脫己再自乘數演段至一十七乘方}
\Plain{次\Step{g0013}脫戊再自乘數演段至五十三乘方}
\Plain{次\Step{g0014}脫丁再自乘數演段至一百六十一乘方}
\Plain{次\Step{g0015}脫丙再自乘數演段至四百八十五乘方}
\Plain{於是起術而脫乙再自乘數求兩位適等相消得開方式一千四百五十七乘方飜法開之得甲也}
\Plain{是則循々誘入之意蓋觧難問之奧妙也尤爲學者當務之要矣}

\Unit{n15}
\GateHead{○分子齊同門一問}
\NumBox{十五}
\Quest{今有銀七貫目〔本書曰三貫目〕灰吹五貫目不知借年數及終\Folio{20v}%
年元利合返之則銀二十九貫目灰吹二十八貫目只云從銀之年利足灰吹年利足者高百目四匁宛也問銀灰吹之年利足何割并借年何年乃利加利}
\StepLine{g0020}{荅曰依左術得銀之年利足}
\Plain{如本書者元銀灰吹數與元利合銀灰吹數互有過不及故增元銀數而述術}
\Plain{術曰立天元一爲銀之年利足加入元一得數〔別得借年八年有奇九年不足〕就是七自乘之以元銀數相乘之得數寄甲位}
\StepLine{g0023}{列銀之年利足以云百目乘之得數加入云四匁爲灰吹百目之年利足\Sic{s201a}七自乘之以元灰吹數相乘之得數寄乙位}
\StepLine{g0024}{列元利合銀數內減甲位餘以\Folio{21r}%
灰吹百目之年利足相乘亦以乙位相乘得數寄左}
\StepLine{g0025}{列云百目七自乘之以元利合灰吹數乘之得內減乙位餘以云百目相乘亦以銀之年利足相乘亦以甲位相乘得數與寄左相消得開方式一十五乘方翻法開之得銀之年利足}
\Plain{仍推前術得灰吹之年利足并借年八年有奇之零數各合問}
\Plain{得借年數之有奇不足術曰列元利合銀灰吹數各爲實列元銀灰吹數各爲法}
\StepLine{g0028}{初年者歸除法}
\StepLine{g0029}{二年者開平方}
\StepLine{g0030}{三年者開立方}
\StepLine{g0031}{四年者開三乘方}
\StepLine{g0032}{五年者開四乘方}
\StepLine{g0033}{六年者開五乘方}
\StepLine{g0034}{七年者開六乘方}
\StepLine{g0035}{八年者開七乘方}
\StepLine{g0036}{九年者開八乘方}
\StepLine{g0037}{以上倣之}
\StepLine{g0038}{仍所得之銀商與灰吹商之差從所題云之年利足差而多者爲自其年數有奇少者爲自其年數不足也}

\Unit{end}
\Plain{右所述一十有五術內\Step{g0039}第三直得丁方面術二\Folio{21v}%
十六乘方飜法也}
\StepLine{g0040}{第四直得丙方面術一百七乘方飜法也}
\StepLine{g0041}{第七直得鈎術五十一乘方\Slp{s211a}飜法也}
\StepLine{g0042}{第八得鈎術三十五乘方飜法也}
\Plain{此四術依文繁多而取其捷徑各載得見商數之術矣然右所載之術理通達則千變萬化可得而知耳}
\BookHead{發微筭法終}
\Folio{Kr}%
\Speak{此書者孝和先生之所述也僕等學先生之門而研窮既有年粗得其蘊奧而且蒙於許容矣是以今模寫訂正而命梓匠以垂其傳無窮云爾}
\Signed{三瀧四郎右衛門郡智　三俣八左衛門久長　校正}
\Folio{Kv}%
\Signed{本屋嘉兵衛刊行。}
\clearpage\marks\UnitMarks{hanrei}\Drop{o-hanrei}{1}{凡例と注記}
\begingroup\fontsize{10.6}{17.4}\selectfont
\begin{headc}{\large\bfseries\color{Ink}凡例と注記\par}\end{headc}
\HanHead{凡例}
\Han{一}{底本は日本学士院所蔵の『發微算法』（国文学研究資料館、\href{https://doi.org/10.20730/100318900}{国書データベース 100318900}）である。長田直樹はこれを初版とする（\href{https://www.lab.twcu.ac.jp/osada/arena21.pdf\#page=3}{ARENA 21、2018年、67--68頁}）。序の日付、延宝二年十二月幾望は、西暦では1675年1月9日にあたる。写真は載せていない。}
\Han{一}{原本は縦書きである。ここでは横に組み、序は一文ごと、術は○の一段ごとに行を改めた。積の表は二つずつ並べた。左から右へ読む。}
\Han{一}{漢字は原本の字体に近いものを用いた。句点「。」は原本にあるもので、積の因数を分ける。返り点、送り仮名、熟語の竪線は省いた。}
\Han{一}{原本で二行の小書きになっている言葉は〔　〕に入れた。段数も原本では小書きである。}
\Han{一}{欄外の数は原本の丁数で、オは表、ウは裏を示す。最後の丁には数の代わりに「後」とある。欄外の数と術の○は、英訳の同じ所に通じている。}
\Han{一}{図は原本に倣って新しく描き、各問の初めに置いた。}
\Han{一}{小さな白丸は誤刻、小さな黒丸は注記のある所を示す。}
\HanHead{誤刻}
\HanAt{8r}{八オ、第五問}{寅位の「列併先云數九段與又云數九十一段得內減子位二百五十五段」は「列又云數九十一段內併減先云數九段與子位二百五十五段」とあるべきところ。建部賢弘『發微算法演段諺解』の頭注に「寄寅位內先板刋誤有之故而今訂之」とある。}
\HanAt{20v}{二十ウ、第十五問}{乙位の「爲灰吹百目之年利足」の次に「加入云百目得數」の七字が落ちている。『演段諺解』にはある。}
\HanHead{注記}
\HanAt{7v}{七ウ、第四問}{ヴィマー・ザギエとザギエは、関の解に係数と乗数の誤りが一つずつあるという（\href{https://people.mpim-bonn.mpg.de/zagier/files/seki/fulltext.pdf\#page=10}{286頁}）。この本の表は二人の直した式と同じで、計算は合う。}
\HanAt{9v}{九ウ、第七問}{丁位以下の表と「五十一乘方」（二十一ウにもある）は、$\sqrt{\text{弦}}+\sqrt[3]{\text{股}\times\text{弦}}=20$ という別の条件に合うもので、問の条件 $\sqrt{\text{弦}}+\sqrt[3]{\text{股}}=20$ には合わない。問の条件からは三十五乘方の式が出る。後の版は三十五乘方に改めている。}
\HanAt{19v}{十九ウ、第十四問}{「六十坪零八分」は、もとは六十坪八分であったらしい。60.8とすれば、六つの長さのうち五つが0.00004以内で整数に一致する。60.08では0.004以内にとどまる（ヴィマー・ザギエとザギエ、\href{https://people.mpim-bonn.mpg.de/zagier/files/seki/fulltext.pdf\#page=15}{289--291頁}）。}
\HanHead{作成}
\noindent 翻刻と英訳はAIによる。2026年6月の稿（ChatGPT、モデル名の記録なし）をもとに、OpenAI GPT-6.2 Sol（reasoning effort max）が本文を校訂し、残りを補い、英訳し、図を描いた。Claude Opus 5.5（effort high、max）と Claude Opus 5.6（effort high、max）が、本文を原本の写真と照らし合わせ、英訳を原文と読み比べて直した。計算と付録は Claude Opus 5.6（effort max）による。Floris Alderliefste の統括のもとに作成した。原本の著作権は消滅している。この版で加えたものは CC0 1.0 により自由に使える。詳しくは英文の \Go{edition}{Text, sources and credits} に記した。\par
\endgroup

\clearpage\endgroup
\begingroup\EnterLanguage{e}{o}{english}
\bookmark[dest=SE-e-title,level=0]{English AI translation}
\EnglishBody

\Unit{title}
\Related{A passage from the preface in an earlier English translation}{before}
\CoverHead{Hatsubi sanpō: Mathematical Methods for Revealing the Subtle (complete in one volume)}
\Folio{1r}%
\BookHead{Preface}
\Speak{In recent years the study of mathematics has spread far and wide. Some have founded schools, others have written books. There are too many to count. Now the \emph{Kokon sanpōki}, the Record of Old and New Mathematics, sets fifteen difficult problems. It draws the bow but does not shoot. Since then, mathematicians everywhere have taken the book in hand, but the principles behind it are so lofty and remote that they have struggled to understand them. Nor have they yet seen a book of answers.}
\Speak{I had set my heart on this path. So I brought its subtleties to light and wrote notes on the procedures and formulas. Then I hid them at the very bottom of a box for fear that someone outside might see them. My pupils all said, “Please have it carved on woodblocks so it can circulate more widely. Then it can hardly fail to be of some small help to beginners.” So I put aside my misgivings about the clumsiness of my writing and reasoning, did as they asked, and called the book \emph{Hatsubi sanpō}, Mathematical Methods for Revealing the Subtle.}
\Speak{As for the finest details of the derivations, I have left them out. There would be so much to write that the steps would get jumbled together. All I ask now is that wiser scholars who come after me set things right.}
\Signed{Just before the full moon of the twelfth month of the second year of Enpō, the year kinoe-tora.\\ Preface by Seki Takakazu.}

\Unit{contents}
\Folio{1v}%
\BookHead{○ Contents}
\Gate{n1}{○ Section on finding the voids in a circle. One problem.}
\Gate{n2}{○ Section on the combined areas and volumes of squares and cubes. Four problems.}
\Gate{n6}{○ Section on areas and parts of the right triangle. Six problems.}
\Gate{n12}{○ Section on plane figures and the cubes of their oblique sides. Three problems.}
\Gate{n15}{○ Section on making the numerators agree. One problem.}
\Plain{Fifteen problems in all.}

\clearpage
\Unit{n1}
\Related{Smith and Mikami on the first problem and Seki’s procedure}{sm-n1}
\Folio{2r}%
\BookHead{Hatsubi sanpō}
\BookHead{○ Procedures for Answering the Fifteen Problems in the \emph{Kokon sanpōki}, the Record of Old and New Mathematics}
\GateHead{○ Section on finding the voids in a circle. One problem.}
\NumBox{One}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.56pt] (0,0) circle[radius=3.07cm];
  \draw[line width=0.48pt] (0,1.25975) circle[radius=1.81025cm];
  \draw[line width=0.48pt] (-1.17581,-1.48507) circle[radius=1.17581cm];
  \draw[line width=0.48pt] (1.17581,-1.48507) circle[radius=1.17581cm];
  \node[inner sep=0pt,align=center] at (4.02,2.66) {diameter of the\\large circle};
  \node[inner sep=0pt,align=center] at (0.02,1.33) {middle\\circle};
  \node[inner sep=0pt,align=center] at (-1.18,-1.49) {small\\circle};
  \node[inner sep=0pt,align=center] at (1.18,-1.49) {small\\circle};
\end{tikzpicture}}
\Quest{Now we have a circle with three circular voids in it, as in the figure. The area left outside them is one hundred twenty bu, reckoned in square sun. We are told only that, reckoning both diameters in sun, the diameter of the small circle is five sun shorter than that of the middle circle. What are the diameters of the large, middle, and small circles?}
\StepLine{a0024}{\Lead{Answer.} Find the diameter of the small circle by the procedure that follows.}
\Plain{\Lead{Procedure.} Set up one celestial unknown for the diameter of the small circle. Add the number given to get the diameter of the middle circle. Square it and put the result in position~甲.}
\StepLine{a0026}{Set down the diameter of the small circle and square it. Double the result and add it to the number in position~甲. Multiply the sum by the circumference term of the ratio\footnote{Seki writes \(\pi\) as the ratio of two numbers, a circumference term and a diameter term (周率 and 徑率). The procedures multiply by these two numbers rather than by \(\pi\) itself.} and put the result in position~乙.}
\StepLine{a0027}{Set down the area left outside and quadruple it. Multiply the result by the \Folio{2v}%
diameter term of the ratio and add the result to the number in position~乙. This gives the product of the circumference term of the ratio and the square of the diameter of the large circle. Put it in position~丙.}
\StepLine{a0028}{Set down the diameter of the small circle. Multiply it by the number in position~甲 and also by the circumference term of the ratio. Put the result in position~丁.}
\StepLine{a0029}{Set down the diameter of the middle circle and quadruple it. From the result take away the diameter of the small circle. Multiply the remainder by the number in position~丙. From the result take away the number in position~丁. Square the remainder. This gives the product of the square of the sum of four diameters of the middle circle and two diameters of the small circle, the square of the diameter of the middle circle, the square of the circumference term of the ratio, and the square of the diameter of the large circle. Put the result on the left.}
\StepLine{a0030}{Set down and add four diameters of the middle circle and two diameters of the small circle. Square the result. Multiply it by the number in position~甲, also by the number in position~丙, and also by the circumference term of the ratio. Cancel the result against what you put on the left. This gives an equation for root extraction of five multiplications. Solve it by the reversal method to find the diameter of the small circle. Then follow the preceding procedure to find the diameters of the large and middle circles. Each meets the conditions of the problem.}

\Unit{n2}
\GateHead{○ Section on the combined areas and volumes of squares and cubes.\\ Four problems.}
\NumBox{Two}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.54pt] (-0.89,2.52) rectangle (0.89,4.30);
  \coordinate (T) at (0,1.76);
  \coordinate (L) at (-1.84,0.52);
  \coordinate (R) at (1.91,0.50);
  \coordinate (M) at (-0.06,-0.77);
  \coordinate (B) at (-0.09,-3.04);
  \draw[line width=0.58pt] (T) -- (R) -- (1.89,-1.78) -- (B) -- (-1.88,-1.76) -- (L) -- cycle;
  \draw[line width=0.46pt] (L) -- (M) -- (R) (M) -- (B);
  \node[inner sep=0pt] at (0,3.83) {small};
  \node[inner sep=0pt] at (0,3.00) {square};
  \node[inner sep=0pt] at (-0.04,0.43) {large cube};
\end{tikzpicture}}
\Quest{Now we have one large cube and one small square. We are told only this. Take the area of the square as the dividend and extract the cube root to get \Folio{3r}%
a quotient in sun. Take the volume of the cube as the dividend and extract the square root to get a quotient in sun. These two numbers add up to one shaku. Separately, the side of the square in sun and the side of the cube in sun add up to seven sun. How long are the sides of the square and the cube?}
\StepLine{a0035}{\Lead{Answer.} Find the side of the cube by the procedure that follows.}
\Plain{\Lead{Procedure.} Set up one celestial unknown for the side of the cube. Cube it to get the volume of the cube. Put the result in position~甲.}
\StepLine{a0037}{Set down the number given separately. From it subtract the side of the cube. The remainder is the side of the square. Square it to get the area of the square and put the result in position~乙.}
\StepLine{a0038}{Set down the first number given and square it. From the result take away the number in position~甲. Put the remainder in position~丙.}
\StepLine{a0039}{Set down the first number given. Multiply it by eight, then by the number in position~乙. Put the result in position~丁.}
\StepLine{a0040}{Set down the first number given. Multiply it by the number in position~丙. From the result take away the number in position~乙. Square the remainder and put the result \Folio{3v}%
on the left.}
\StepLine{a0041}{Set down the number in position~丙 and square it. Add the result to the number in position~丁 and multiply the sum by the number in position~甲. Cancel the result against what you put on the left. This gives an equation for root extraction of eight multiplications. Solve it by the reversal method to find the side of the cube. Subtract it from the number given separately. The remainder is the side of the square. Each meets the conditions of the problem.}

\Unit{n3}
\NumBox{Three}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (3.49,3.36) rectangle (7.03,6.90);
  \node[inner sep=0pt] at (5.26,5.80) {甲};
  \node[inner sep=0pt] at (5.26,4.56) {square};
  \draw[line width=0.48pt] (3.79,0.00) rectangle (6.73,2.94);
  \node[inner sep=0pt] at (5.26,2.03) {乙};
  \node[inner sep=0pt] at (5.26,1.00) {square};
  \draw[line width=0.48pt] (0.32,3.96) rectangle (2.68,6.32);
  \node[inner sep=0pt] at (1.50,5.59) {丙};
  \node[inner sep=0pt] at (1.50,4.76) {square};
  \draw[line width=0.48pt] (0.32,0.51) rectangle (2.16,2.35);
  \node[inner sep=0pt] at (1.24,1.78) {丁};
  \node[inner sep=0pt] at (1.24,1.14) {square};
\end{tikzpicture}}
\Quest{Now we have the squares 甲, 乙, 丙, and 丁, one of each. We are told only that, reckoning the sides in sun, the side of 乙 is three sun shorter than that of 甲, the side of 丙 seven sun shorter than that of 乙, and the side of 丁 two shaku three sun shorter than that of 丙. Separately, set down the sides of 甲, 乙, 丙, and 丁 in sun. Take each in turn as the dividend and extract the cube root. The four quotients in sun add up to five shaku five sun. How long are the sides of 甲, 乙, 丙, and 丁?}
\StepLine{b0004}{\Lead{Answer.} By the procedure that follows, find the quotient when you take the side of 丁 as the dividend and extract the cube root.}
\Folio{4r}%
\Plain{\Lead{Procedure.} Set up one celestial unknown for the quotient when you take the side of 丁 as the dividend and extract the cube root. Subtract it from the number given separately. Put the remainder in position~子.}
\StepLine{b0006}{Set down the quotient when you take the side of 丁 as the dividend and extract the cube root. Cube it to get the side of 丁. Add the difference between the sides of 丙 and 丁 to get the side of 丙. Put it in position~丑.}
\StepLine{b0007}{Set down the difference between the sides of 乙 and 丙. Add it to the number in position~丑 to get the side of 乙. Put it in position~寅.}
\StepLine{b0008}{Set down the difference between the sides of 甲 and 乙. Add it to the number in position~寅 to get the side of 甲. Put it in position~卯.}
\begin{Products}
\Item{b0009}{Start with the number in position~子 and multiply by it six times. Take it thirty-six times.}
\Item{}{Multiply the number in position~子 by the square of the number in position~丑. Take it nine times.}
\Item{}{Multiply together the numbers in positions~子, 丑, and 寅. Take it eighteen times.}
\Item{}{Multiply together the numbers in positions~子, 丑, and 卯. Take it eighteen times.}
\Item{}{Multiply the number in position~子 by the square of the number in position~寅. Take it nine times.}
\Item{}{Multiply the number in position~子 by the square of the number in position~卯. Take it nine times.}
\end{Products}
\Plain{Add the preceding six terms. Put the result in position~辰.}
\begin{Products}
\Item{b0016}{Multiply the power of the number in position~子 formed by three multiplications\footnote{Seki counts multiplications, not degrees: the power formed by three multiplications is the fourth power, the power formed by five multiplications the sixth, and so on.} by the number in position~丑. Take it one hundred twenty-six times.}
\Item{}{Multiply the power of the number in position~子 formed by three multiplications by the number in position~寅. Take it forty-five times.}
\Item{}{Multiply the power of the number in position~子 formed by three multiplications by the number in position~卯. Take it forty-five times.}
\Item{}{Multiply together the numbers in positions~子, 寅, and 卯. Take it sixty-three times.}
\end{Products}
\Plain{Add the preceding four terms. Put the result in position~巳.}
\begin{Products}
\Item{b0021}{Multiply the power of the number in position~子 \Folio{4v}%
formed by four multiplications by the number in position~丑. Take it one hundred twenty-six times.}
\Item{}{Multiply the power of the number in position~子 formed by four multiplications by the number in position~寅. Take it eighteen times.}
\Item{}{Multiply the power of the number in position~子 formed by four multiplications by the number in position~卯. Take it eighteen times.}
\Item{}{Multiply together the square of the number in position~子 and the numbers in positions~寅 and 卯. Take it sixty-three times.}
\end{Products}
\Plain{Add the preceding four terms. Put the result in position~午.}
\begin{Products}
\Item{b0026}{Start with the number in position~子 and multiply by it seven times. Take it nine times.}
\Item{}{Multiply the square of the number in position~子 by the square of the number in position~丑. Take it thirty-six times.}
\Item{}{Multiply together the square of the number in position~子 and the numbers in positions~丑 and 寅. Take it forty-five times.}
\Item{}{Multiply together the square of the number in position~子 and the numbers in positions~丑 and 卯. Take it forty-five times.}
\Item{}{Multiply the square of the number in position~子 by the square of the number in position~寅. Take it nine times.}
\Item{}{Multiply the square of the number in position~子 by the square of the number in position~卯. Take it nine times.}
\end{Products}
\Plain{Add the preceding six terms. Put the result in position~未.}
\begin{Products}
\Item{b0033}{Start with the number in position~子 and multiply by it eight times. Take it once.}
\Item{}{Multiply the power of the number in position~子 formed by two multiplications by the square of the number in position~丑. Take it eighty-four times.}
\Item{}{Multiply together the power of the number in position~子 formed by two multiplications and the numbers in positions~丑 and 寅. Take it sixty times.}
\Item{}{Multiply together the power of the number in position~子 formed by two multiplications and the numbers in positions~丑 and 卯. Take it sixty times.}
\Item{}{Multiply the power of the number in position~子 formed by two multiplications by the square of the number in position~寅. Take it three times.}
\Item{}{Multiply the power of the number in position~子 formed by two multiplications by the square of the number in position~卯. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 寅, and 卯. Take it twenty-one times.}
\end{Products}
\Plain{Add the preceding seven terms. Put the result in position~申.}
\begin{Products}
\Item{b0041}{Multiply the power of the number in position~子 formed by five multiplications by the number in position~丑. Take it eighty-four times.}
\Item{}{Multiply the power of the number in position \Folio{5r}%
子 formed by five multiplications by the number in position~寅. Take it three times.}
\Item{}{Multiply the power of the number in position~子 formed by five multiplications by the number in position~卯. Take it three times.}
\Item{}{Multiply together the power of the number in position~子 formed by two multiplications and the numbers in positions~寅 and 卯. Take it twenty-one times.}
\Item{}{Cube the number in position~丑. Take it once.}
\Item{}{Multiply the square of the number in position~丑 by the number in position~寅. Take it three times.}
\Item{}{Multiply the square of the number in position~丑 by the number in position~卯. Take it three times.}
\Item{}{Multiply the number in position~丑 by the square of the number in position~寅. Take it three times.}
\Item{}{Multiply the number in position~丑 by the square of the number in position~卯. Take it three times.}
\Item{}{Cube the number in position~寅. Take it once.}
\Item{}{Multiply the square of the number in position~寅 by the number in position~卯. Take it three times.}
\Item{}{Multiply the number in position~寅 by the square of the number in position~卯. Take it three times.}
\Item{}{Cube the number in position~卯. Take it once.}
\end{Products}
\Plain{Add the preceding thirteen terms. Put the result in position~酉.}
\begin{Products}
\Item{b0055}{Multiply the square of the number in position~丑 by the power of the number in position~辰 formed by two multiplications. Take it once.}
\Item{}{Multiply together the square of the number in position~丑, the number in position~辰, and the square of the number in position~巳. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 辰, 午, and 酉. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 辰, 未, and 申. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 巳, 午, and 申. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 巳, 未, and 酉. Take it three times.}
\Item{}{Multiply the number in position~丑 by the power of the number in position~午 formed by two multiplications. Take it once.}
\Item{}{Multiply together the number in position~丑, the number in position~午, and the square of the number in position~未. Take it three times.}
\Item{}{Cube the number in position~申. Take it once.}
\Item{}{Multiply the number in position~申 by the square of the number in position~酉. Take it three times.}
\end{Products}
\Plain{Add the preceding ten terms. Put the result \Folio{5v}%
on the left.}
\begin{Products}
\Item{b0066}{Multiply together the square of the number in position~丑, the square of the number in position~辰, and the number in position~巳. Take it three times.}
\Item{}{Multiply the square of the number in position~丑 by the power of the number in position~巳 formed by two multiplications. Take it once.}
\Item{}{Multiply together the numbers in positions~丑, 辰, 午, and 申. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 辰, 未, and 酉. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 巳, 午, and 酉. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 巳, 未, and 申. Take it three times.}
\Item{}{Multiply together the number in position~丑, the square of the number in position~午, and the number in position~未. Take it three times.}
\Item{}{Multiply the number in position~丑 by the power of the number in position~未 formed by two multiplications. Take it once.}
\Item{}{Multiply the square of the number in position~申 by the number in position~酉. Take it three times.}
\Item{}{Cube the number in position~酉. Take it once.}
\end{Products}
\Plain{Add the preceding ten terms. Cancel the result against what you put on the left. This gives an equation for root extraction of twenty-six multiplications. Solve it by the reversal method to find the quotient when you take the side of 丁 as the dividend and extract the cube root. Then follow the preceding procedure to find the sides of 甲, 乙, 丙, and 丁. Each meets the conditions of the problem.}

\Unit{n4}
\Related{Sawaguchi’s question and a discussion of this procedure}{before}
\NumBox{Four}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.46pt] (0.00,7.61) -- (1.33,6.86) -- (1.33,5.38) -- (0.00,4.63) -- (-1.33,5.38) -- (-1.33,6.86) -- cycle;
  \draw[line width=0.46pt] (-1.33,6.86) -- (0.00,6.11) -- (1.33,6.86);
  \draw[line width=0.46pt] (0.00,6.11) -- (0.00,4.63);
  \node[inner sep=0pt] at (0.00,6.86) {甲};
  \node[overlay,inner sep=0pt,anchor=west] at (1.62,6.12) {cube 甲};
  \draw[line width=0.46pt] (-0.09,4.43) -- (0.99,3.82) -- (0.99,2.58) -- (-0.09,1.97) -- (-1.17,2.58) -- (-1.17,3.82) -- cycle;
  \draw[line width=0.46pt] (-1.17,3.82) -- (-0.09,3.21) -- (0.99,3.82);
  \draw[line width=0.46pt] (-0.09,3.21) -- (-0.09,1.97);
  \node[inner sep=0pt] at (-0.09,3.82) {乙};
  \node[overlay,inner sep=0pt,anchor=west] at (1.62,3.20) {cube 乙};
  \draw[line width=0.46pt] (-0.13,1.80) -- (0.64,1.35) -- (0.64,0.45) -- (-0.13,0.00) -- (-0.90,0.45) -- (-0.90,1.35) -- cycle;
  \draw[line width=0.46pt] (-0.90,1.35) -- (-0.13,0.90) -- (0.64,1.35);
  \draw[line width=0.46pt] (-0.13,0.90) -- (-0.13,0.00);
  \node[inner sep=0pt] at (-0.13,1.35) {丙};
  \node[overlay,inner sep=0pt,anchor=west] at (1.62,0.90) {cube 丙};
\end{tikzpicture}}
\Quest{Now we have the cubes 甲, 乙, and 丙, one of each. We are told only that the volumes of 甲 and 乙 together come to one hundred thirty-seven thousand three hundred forty tsubo, reckoned in cubic sun, and that the volumes of 乙 and 丙 together come to one hundred twenty-one thousand seven hundred fifty tsubo, reckoned in cubic sun. Separately, take the side of 甲 in sun as the dividend and extract the square root. \Folio{6r}%
Take the side of 乙 in sun as the dividend and extract the cube root. Take the side of 丙 in sun as the dividend and extract the root of three multiplications. The three quotients in sun add up to one shaku two sun. How long are the respective sides of 甲, 乙, and 丙?}
\StepLine{b0080}{\Lead{Answer.} By the procedure that follows, find the quotient when you take the side of 丙 as the dividend and extract the root of three multiplications.}
\Plain{\Lead{Procedure.} Set up one celestial unknown for the quotient when you take the side of 丙 as the dividend and extract the root of three multiplications. Subtract it from the number given separately. Put the remainder in position~子.}
\StepLine{b0082}{Set down the quotient when you take the side of 丙 as the dividend and extract the root of three multiplications. Multiply it by itself three times to get the side of 丙. Cube this to get the volume of 丙. Subtract it \Folio{6v}%
from the second number given. The remainder is the volume of 乙. Put it in position~丑.}
\StepLine{b0083}{Set down the first number given. From it subtract the number in position~丑. The remainder is the volume of 甲. Put it in position~寅.}
\begin{Products}
\Item{b0084}{Start with the number in position~子 and multiply by it thirteen times. Take it thirty-six times.}
\Item{}{Multiply the square of the number in position~子 by the square of the number in position~寅. Take it nine times.}
\end{Products}
\Plain{Add the preceding two terms. Put the result in position~卯.}
\begin{Products}
\Item{b0087}{Multiply the power of the number in position~子 formed by four multiplications by the number in position~丑. Take it two hundred fifty-two times.}
\Item{}{Multiply the power of the number in position~子 formed by seven multiplications by the number in position~寅. Take it one hundred twenty-six times.}
\end{Products}
\Plain{Add the preceding two terms. Put the result in position~辰.}
\begin{Products}
\Item{b0090}{Multiply the power of the number in position~子 formed by nine multiplications by the number in position~寅. Take it one hundred twenty-six times.}
\end{Products}
\Plain{Put the result in position~巳.}
\begin{Products}
\Item{b0092}{Start with the number in position~子 and multiply by it fifteen times. Take it nine times.}
\Item{}{Multiply the power of the number in position~子 formed by six multiplications by the number in position~丑. Take it seventy-two times.}
\Item{}{Multiply together the numbers in positions~子, 丑, and 寅. Take it eighteen times.}
\Item{}{Multiply the power of the number in position~子 formed by three multiplications by the square of the number in position~寅. Take it thirty-six times.}
\end{Products}
\Plain{Add the preceding four terms. Put the result in position~午.}
\begin{Products}
\Item{b0097}{Start with the number in position~子 and multiply by it seventeen times. Take it once.}
\Item{}{Multiply the power of the number in position~子 formed by five multiplications by the square of the number in position~寅. Take it eighty-four times.}
\Item{}{Square the number in position~丑. Take it once.}
\end{Products}
\Plain{Add the preceding three terms. Put the result in position~未.}
\begin{Products}
\Item{b0101}{Multiply the power of the number in position~子 formed by eight multiplications by the number in position~丑. Take it twice.}
\Item{}{Multiply together the power of the number in position~子 formed by two multiplications and the numbers in positions~丑 and 寅. Take it \Folio{7r}%
one hundred sixty-eight times.}
\Item{}{Multiply the power of the number in position~子 formed by eleven multiplications by the number in position~寅. Take it eighty-four times.}
\Item{}{Cube the number in position~寅. Take it once.}
\end{Products}
\Plain{Add the preceding four terms. Put the result in position~申.}
\begin{Products}
\Item{b0106}{Multiply the square of the number in position~寅 by the power of the number in position~卯 formed by two multiplications. Take it once.}
\Item{}{Multiply together the square of the number in position~寅, the number in position~卯, and the square of the number in position~辰. Take it three times.}
\Item{}{Multiply together the numbers in positions~寅, 卯, 巳, and 申. Take it three times.}
\Item{}{Multiply together the numbers in positions~寅, 卯, 午, and 未. Take it three times.}
\Item{}{Multiply together the numbers in positions~寅, 辰, 巳, and 未. Take it three times.}
\Item{}{Multiply together the numbers in positions~寅, 辰, 午, and 申. Take it three times.}
\Item{}{Multiply the number in position~寅 by the power of the number in position~巳 formed by two multiplications. Take it once.}
\Item{}{Multiply together the number in position~寅, the number in position~巳, and the square of the number in position~午. Take it three times.}
\Item{}{Cube the number in position~未. Take it once.}
\Item{}{Multiply the number in position~未 by the square of the number in position~申. Take it three times.}
\end{Products}
\Plain{Add the preceding ten terms. Put the result on the left.}
\begin{Products}
\Item{b0117}{Multiply together the square of the number in position~寅, the square of the number in position~卯, and the number in position~辰. Take it three times.}
\Item{}{Multiply the square of the number in position~寅 by the power of the number in position~辰 formed by two multiplications. Take it once.}
\Item{}{Multiply together the numbers in positions~寅, 卯, 巳, and 未. Take it three times.}
\Item{}{Multiply together the numbers in positions~寅, 卯, 午, and 申. Take it three times.}
\Item{}{Multiply together the numbers in positions~寅, 辰, 巳, and 申. Take it three times.}
\Item{}{Multiply together the numbers in positions~寅, 辰, 午, and 未. Take it three times.}
\Item{}{Multiply together the number in position~寅, the square of the number in position~巳, and the number in position~午. Take it three times.}
\Item{}{Multiply the number \Folio{7v}%
in position~寅 by the power of the number in position~午 formed by two multiplications. Take it once.}
\Item{}{Multiply the square of the number in position~未 by the number in position~申. Take it three times.}
\Item{}{Cube the number in position~申. Take it once.}
\end{Products}
\Plain{Add the preceding ten terms. Cancel the result against what you put on the left. This gives an equation for root extraction of one hundred seven multiplications\Slp{s71a}. Solve it by the reversal method to find the quotient when you take the side of 丙 as the dividend and extract the root of three multiplications. Then follow the preceding procedure to find the sides of 甲, 乙, and 丙. Each meets the conditions of the problem.}

\Unit{n5}
\NumBox{Five}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.46pt] (0.000,7.532) -- (0.972,7.060) -- (0.984,5.944) -- (0.000,5.504) -- (-0.992,5.920) -- (-0.992,7.032) -- cycle;
  \draw[line width=0.46pt] (-0.992,7.032) -- (0.012,6.616) -- (0.972,7.060);
  \draw[line width=0.46pt] (0.012,6.616) -- (0.000,5.504);
  \node[inner sep=0pt,font=\normalsize] at (0.004,7.076) {甲};
  \node[overlay,inner sep=0pt,anchor=west] at (1.28,6.52) {cube 甲};
  \draw[line width=0.46pt] (0.012,5.388) -- (0.828,5.008) -- (0.820,4.076) -- (-0.016,3.744) -- (-0.832,4.016) -- (-0.848,4.960) -- cycle;
  \draw[line width=0.46pt] (-0.848,4.960) -- (-0.024,4.708) -- (0.828,5.008);
  \draw[line width=0.46pt] (-0.024,4.708) -- (-0.016,3.744);
  \node[inner sep=0pt,font=\normalsize] at (-0.004,5.052) {乙};
  \node[overlay,inner sep=0pt,anchor=west] at (1.28,4.57) {cube 乙};
  \draw[line width=0.46pt] (0.004,3.664) -- (0.700,3.332) -- (0.720,2.564) -- (0.008,2.212) -- (-0.728,2.520) -- (-0.724,3.308) -- cycle;
  \draw[line width=0.46pt] (-0.724,3.308) -- (0.000,3.012) -- (0.700,3.332);
  \draw[line width=0.46pt] (0.000,3.012) -- (0.008,2.212);
  \node[inner sep=0pt,font=\small] at (0.008,3.348) {丙};
  \node[overlay,inner sep=0pt,anchor=west] at (1.28,2.94) {cube 丙};
  \draw[line width=0.46pt] (0.020,2.092) -- (0.548,1.832) -- (0.548,1.228) -- (0.036,1.008) -- (-0.520,1.228) -- (-0.528,1.840) -- cycle;
  \draw[line width=0.46pt] (-0.528,1.840) -- (0.024,1.640) -- (0.548,1.832);
  \draw[line width=0.46pt] (0.024,1.640) -- (0.036,1.008);
  \node[inner sep=0pt,font=\footnotesize] at (0.004,1.860) {丁};
  \node[overlay,inner sep=0pt,anchor=west] at (1.28,1.55) {cube 丁};
  \draw[line width=0.46pt] (0.032,0.896) -- (0.444,0.668) -- (0.444,0.224) -- (0.036,0.000) -- (-0.376,0.216) -- (-0.380,0.672) -- cycle;
  \draw[line width=0.46pt] (-0.380,0.672) -- (0.032,0.460) -- (0.444,0.668);
  \draw[line width=0.46pt] (0.032,0.460) -- (0.036,0.000);
  \node[inner sep=0pt,font=\scriptsize] at (0.036,0.680) {戊};
  \node[overlay,inner sep=0pt,anchor=west] at (1.28,0.45) {cube 戊};
\end{tikzpicture}}
\Quest{Now we have the cubes 甲, 乙, 丙, 丁, and 戊, one of each. We are told only that the volumes of 甲 and 乙 together come to seven hundred tsubo, reckoned in cubic sun, and that the three volumes of 丙, 丁, and 戊 add up to five hundred tsubo, reckoned in cubic sun. How long are the respective sides of 甲, 乙, 丙, 丁, and 戊? \NoteL〔Here the sides of 甲, 乙, 丙, 丁, and 戊 differ successively by the same number of sun.〕\NoteR{}}
\Folio{8r}%
\StepLine{c0004}{\Lead{Answer.} Find the side of 戊 by the procedure that follows.}
\Plain{\Lead{Procedure.} Set up one celestial unknown for the side of 戊. Cube it to get the volume of 戊. Put it in position~子.}
\StepLine{c0006}{Set down and add three times the first number given and fifteen times the number in position~子. From the sum subtract seven times the second number given. Put the remainder in position~丑.}
\StepLine{c0007}{Set down ninety-one times the second number given. From it take away the sum of nine times the first number given and two hundred fifty-five times the number in position~子. Put the remainder in position~寅.}
\begin{Products}
\Item{c0008}{Multiply the square of the number in position~子 by the number in position~丑. Take it twenty-one million eight hundred twenty-nine thousand five hundred times.}
\Item{}{Multiply the number in position~子 by the square of the number in position~丑. Take it three hundred sixty-five thousand ten times.}
\Item{}{Multiply together the numbers in positions~子, 丑, and 寅. Take it one hundred seventy-seven thousand three hundred thirty times.}
\end{Products}
\Plain{Add the preceding three terms. Put the result on the left.}
\begin{Products}
\Item{c0012}{Multiply the number in position~子 by the square of the number in position~寅. Take it six thousand six hundred times.}
\Item{}{Cube the number in position~寅. Take it forty-nine times.}
\end{Products}
\Plain{Add the preceding two terms. Cancel the result against what you put on the left. This gives an equation for root extraction of eight multiplications. Solve it to find the side of 戊. Then follow the preceding procedure to find the sides of 甲, 乙, 丙, and 丁. Each meets the conditions of the problem.}

\Unit{n6}
\GateHead{○ Section on areas and parts of the right triangle. Six problems.}
\Folio{8v}%
\NumBox{Six}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (0.00,6.41) -- (0.02,0.00) -- (9.84,0.10);
  \draw[line width=0.48pt] (0.13,6.33) -- (9.80,0.14);
  \node[inner sep=0pt,rotate=90] at (-0.30,3.54) {base sought};
  \node[inner sep=0pt] at (3.96,-0.28) {altitude sought};
  \node[inner sep=0pt,rotate=-32.7] at (4.23,4.03) {hypotenuse sought};
\end{tikzpicture}}
\Quest{Now we have a right triangle. We are told only that if we cube the base and cube the hypotenuse and add the two results, we have a total volume of seven hundred tsubo, reckoned in cubic sun. Separately, if we cube the altitude and again cube the hypotenuse and add the two results, we have a total volume of nine hundred tsubo, reckoned in cubic sun. What are the respective lengths of the base, altitude, and hypotenuse?}
\StepLine{c0019}{\Lead{Answer.} Find the base by the procedure that follows.}
\Plain{\Lead{Procedure.} Set up one celestial unknown for the base. Cube it and subtract the result from the first number given. The remainder is the cube of the hypotenuse. Square it and put the result in position~甲.}
\StepLine{c0021}{Set down the number given separately. From it subtract the cube of the hypotenuse. The remainder is the cube of the altitude. Square it and put the result in position~乙.}
\StepLine{c0022}{Set down the base and multiply it by itself five times. Put the result in position~丙.}
\StepLine{c0023}{Set down the number in position~甲. From it subtract the sum of the numbers in positions~乙 and 丙. Cube the remainder. This gives the product of the power of the base formed by five multiplications, the power of the altitude formed by five multiplications, and twenty-seven times the power of the hypotenuse formed by five multiplications. Put it on the left.}
\StepLine{c0024}{Set down the number in position~甲. Multiply it by the number in position~乙 and then by the number in position~丙 \Folio{9r}%
as well. To make the parts agree, multiply the result by twenty-seven. Cancel the result against what you put on the left. This gives an equation for root extraction.}
\Plain{Solve the equation of seventeen multiplications by the reversal method to find the base. Then follow the preceding procedure to find the altitude and hypotenuse. Each meets the conditions of the problem.}

\Unit{n7}
\NumBox{Seven}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (0.03,6.51) -- (0.00,0.00) -- (9.84,-0.01) -- cycle;
  \draw[line width=0.46pt] (0.00,0.00) -- (3.17,4.36);
  \node[inner sep=0pt,rotate=90] at (-0.30,3.54) {base sought};
  \node[inner sep=0pt] at (3.96,-0.28) {altitude sought};
  \node[inner sep=0pt,rotate=-33.6] at (4.58,3.92) {hypotenuse sought};
  \node[inner sep=0pt,align=center,rotate=54] at (1.18,2.41) {altitude to the\\hypotenuse sought};
\end{tikzpicture}}
\Quest{Now we have a right triangle. We are told only this. Take the hypotenuse as the dividend and extract the square root. Take the altitude as the dividend and extract the cube root. The two quotients in sun add up to two shaku. Separately, take the base as the dividend and extract the cube root. Take the altitude to the hypotenuse as the dividend and extract the root of three multiplications. The two quotients in sun add up to five sun. How long are the base, altitude, and hypotenuse?}
\StepLine{c0029}{\Lead{Answer.} By the procedure that follows, find the quotient when you take the base as the dividend and extract the cube root.}
\Plain{\Lead{Procedure.} Set up one celestial unknown for the quotient when you take the base as the dividend and extract the cube root. Cube it to get the base. Put it in position~甲.}
\StepLine{c0031}{Set down the number given separately. From it subtract the quotient when you take the base as the dividend and extract the cube root. \Folio{9v}%
The remainder is the quotient when you take the altitude to the hypotenuse as the dividend and extract the root of three multiplications. Multiply it by itself three times to get the altitude to the hypotenuse. Put it in position~乙.}
\StepLine{c0032}{Set down the number in position~甲 and square it. From the result subtract the square of the number in position~乙. Put the remainder in position~丙.}
\begin{Products}
\Item{c0033}{Multiply together the first number given, the power of the number in position~甲 formed by four multiplications, and the number in position~乙. Take it six times.}
\Item{}{Multiply together the power of the first number given formed by three multiplications, the square of the number in position~甲, and the number in position~丙. Take it three times.}
\Item{}{Start with the number in position~甲 and multiply by it five times. Take it once.}
\end{Products}
\Plain{Add the preceding three terms. Put the result in position~丁.}
\begin{Products}
\Item{c0037}{Multiply together the square of the first number given, the power of the number in position~甲 formed by three multiplications, and the number in position~丙. Take it three times.}
\Item{}{Multiply the power of the first number given formed by five multiplications by the square of the number in position~丙. Take it once.}
\Item{}{Multiply the power of the number in position~甲 formed by five multiplications by the square of the number in position~乙. Take it once.}
\end{Products}
\Plain{Add the preceding three terms. Put the result in position~戊.}
\StepLine{c0041}{Multiply together the power of the first number given formed by two multiplications, the power of the number in position~甲 formed by two multiplications, and the numbers in positions~乙 and 丙. Take it twice and put the result in position~己.}
\begin{Products}
\Item{c0042}{Multiply the number in position~丙 by the square of the number in position~丁. Take it once.}
\Item{}{Multiply the numbers in positions~戊 and 己. Take it twice.}
\end{Products}
\Plain{Add the preceding two terms. Put the result on the left.}
\StepLine{c0045}{Add the square of the number in position~戊 and the square of the number in position~己. Cancel the result against what you put on the left. This gives an equation for root extraction.}
\Plain{Solve the equation of fifty-one multiplications\Slp{s91a} by the reversal method to find the quotient when you take the base as the dividend \Folio{10r}%
and extract the cube root. Then follow the preceding procedure to find the base, the altitude, the hypotenuse, and the altitude to the hypotenuse. Each meets the conditions of the problem.}

\Unit{n8}
\NumBox{Eight}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (0,0) -- (0,6.14) -- (9.24,0) -- cycle;
  \node[align=center,inner sep=0pt,rotate=90] at (-0.385,3.30946) {base sought};
  \node[align=center,inner sep=0pt] at (4.1118,-0.38) {altitude sought};
  \node[align=center,inner sep=0pt,rotate=-33.60412] at (4.66976,3.69164) {hypotenuse sought};
\end{tikzpicture}}
\Quest{Now we have a right triangle. We are told only this. Set down the sum of the base, altitude, and hypotenuse as the dividend and extract the cube root. Add the quotient in sun to the area. The total is five hundred bu, reckoned in square sun. Separately, if we cube the altitude and cube the base and add the two results, we have a total volume of ninety thousand tsubo, reckoned in cubic sun. How long are the base, altitude, and hypotenuse?}
\StepLine{d0004}{\Lead{Answer.} By the procedure that follows, find the quotient when you take the sum of the base, altitude, and hypotenuse as the dividend and extract the cube root.}
\Plain{\Lead{Procedure.} Set up one celestial unknown for the quotient when you take the sum of the base, altitude, and hypotenuse as the dividend and extract the cube root. Subtract it from the number first given. Multiply the remainder by four. This gives four times the area of the triangle. Put the result in position~甲.}
\StepLine{d0006}{Set down the quotient when you take the sum of the base, altitude, and hypotenuse as the dividend and extract the cube root. Cube it. This gives the sum of the base, altitude, and hypotenuse. Square it and add the result to the number in position~甲. This gives the sum of the base, altitude, and hypotenuse times twice the sum of the base \Folio{10v}%
and altitude. Put the result in position~乙.}
\StepLine{d0007}{Set down the sum of the base, altitude, and hypotenuse. Cube it and multiply by the number given separately. Multiply the result by eight and put it in position~丙.}
\StepLine{d0008}{Set down the number in position~乙 and cube it. From the result subtract the number in position~丙. The remainder is the power of the sum of the base, altitude, and hypotenuse formed by two multiplications, times the sum of the base and altitude, times forty-eight times the area of the triangle. Put it on the left.}
\StepLine{d0009}{Set down the sum of the base, altitude, and hypotenuse. Square it and multiply by the number in position~甲, then also by the number in position~乙. To make the parts agree, multiply the result by six. Cancel the result against what you put on the left. This gives an equation for root extraction of seventeen multiplications. Solve it by the reversal method to find the quotient when you take the sum of the base, altitude, and hypotenuse as the dividend and extract the cube root. Then follow the preceding procedure to find the base, altitude, and hypotenuse. Each meets the conditions of the problem.}

\Unit{n9}
\NumBox{Nine}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (0,0) -- (0,6.18) -- (9.56,0) -- cycle;
  \draw[line width=0.46pt] (2.17821,2.17821) circle[radius=2.17821cm];
  \node[align=center,inner sep=0pt,rotate=90] at (-0.385,3.33102) {base sought};
  \node[align=center,inner sep=0pt] at (4.2542,-0.38) {altitude sought};
  \node[align=center,inner sep=0pt,rotate=-32.88039] at (4.82144,3.71268) {hypotenuse sought};
  \node[align=center,inner sep=0pt] at (2.17821,2.17821) {diameter\\sought};
\end{tikzpicture}}
\Quest{Now we have a right triangle with a circular void in it, as in the figure. The area left outside the circle is one hundred fifty bu, reckoned in square sun. We are told only that if we cube the base and cube the altitude and add the two results, we have a total volume of ninety thousand tsubo, reckoned in cubic sun. What are the diameter of the circle, the base, the altitude, and the hypotenuse?}
\StepLine{d0012}{\Lead{Answer.} Find the diameter of the circle by the procedure that follows.}
\Folio{11r}%
\Plain{\Lead{Procedure.} Set up one celestial unknown for the diameter of the circle. Square it and multiply by the circumference term of the ratio. Put the result in position~甲.}
\StepLine{d0015}{Set down the area left outside the circle and quadruple it. Multiply by the diameter term of the ratio. Add the result to the number in position~甲. This gives the diameter term of the ratio times four times the area of the triangle. Put the result in position~乙.}
\StepLine{d0016}{Set down the diameter of the circle and square it. Multiply by the diameter term of the ratio. Add the result to the number in position~乙. This gives the diameter term of the ratio times the diameter of the circle times twice the sum of the base and altitude. Put the result in position~丙.}
\StepLine{d0017}{Set down the diameter of the circle and multiply it by the diameter term of the ratio. Cube the result and multiply by the number given. Multiply by eight and put the result in position~丁.}
\StepLine{d0018}{Set down the number in position~丙 and cube it. From the result take away the number in position~丁. The remainder is the power of the diameter term of the ratio formed by two multiplications, times the power of the diameter of the circle formed by two multiplications, times the sum of the base and altitude, times forty-eight times the area of the triangle. Put it on the left.}
\StepLine{d0019}{Set down the diameter of the circle and square it. Multiply by the number in position~乙, also by the number in position~丙, and also by the diameter term of the ratio. To make the parts agree, multiply the result by six. Cancel the result against what you put on the left. This gives an equation for root extraction of five multiplications. Solve it by the reversal method \Folio{11v}%
to find the diameter of the circle. Then follow the preceding procedure to find the base, altitude, and hypotenuse. Each meets the conditions of the problem.}

\Unit{n10}
\NumBox{Ten}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (0,0) -- (0,6.3) -- (9.85,0) -- cycle;
  \draw[line width=0.46pt] (0,0) rectangle (3.84241,3.84241);
  \draw[line width=0.46pt] (0,0) -- (2.85963,4.471);
  \node[align=center,inner sep=0pt,rotate=90] at (-0.385,3.3957) {base sought};
  \node[align=center,inner sep=0pt] at (4.38325,-0.38) {altitude sought};
  \node[align=center,inner sep=0pt,rotate=-32.60273] at (4.9589,3.7758) {hypotenuse sought};
  \node[align=center,inner sep=0pt,scale=0.82] at (2.527,1.19) {side of the\\square sought};
  \node[align=center,inner sep=0pt,rotate=57.39727,scale=0.82] at (1.018,2.425) {altitude to the\\hypotenuse sought};
\end{tikzpicture}}
\Quest{Now we have a right triangle with a square void in it, as in the figure. The area left outside the square is three hundred fifty bu, reckoned in square sun. We are told only that if we take five sevenths of the altitude and also take two thirds of the altitude to the hypotenuse and add the two results, the sum is four shaku five sun. What are the respective lengths of the base, the altitude, the hypotenuse, the altitude to the hypotenuse, and the side of the square?}
\StepLine{d0023}{\Lead{Answer.} Find the altitude by the procedure that follows.}
\Plain{\Lead{Procedure.} Set up one celestial unknown for the altitude. Multiply it by the first numerator, five. Put the result in position~甲.}
\StepLine{d0025}{Set down the number given and multiply it by the first denominator, seven. From the result take away the number in position~甲. Multiply the remainder by the second denominator, three. This gives fourteen times the altitude to the hypotenuse. Square the result. This gives one hundred ninety-six times the square of the altitude to the hypotenuse. Put the result in position~乙.}
\StepLine{d0026}{Set down the altitude and square it. To make the parts agree, multiply the result by one hundred ninety-six. From this take away the number in position~乙. The remainder is one hundred ninety-six times the square of the longer segment of the hypotenuse. Put it \Folio{12r}%
in position~丙.}
\StepLine{d0027}{Set down the area left outside the square. Multiply it by four and then by the number in position~丙. Put the result in position~丁.}
\StepLine{d0028}{Set down the altitude and multiply it by itself three times. To make the parts agree, multiply the result by one hundred ninety-six. From this take away the number in position~丁. Square the remainder and multiply the result by the number in position~乙. This gives the power of the altitude formed by three multiplications, times the square of the longer segment of the hypotenuse, times thirty million one hundred eighteen thousand one hundred forty-four times the square of the area left outside the square. Put it on the left.}
\StepLine{d0029}{Set down the altitude and multiply it by itself three times. Multiply by the square of the area left outside the square and also by the number in position~丙. To make the parts agree, multiply the result by one hundred fifty-three thousand six hundred sixty-four. Cancel the result against what you put on the left. This gives an equation for root extraction of nine multiplications. Solve it by the reversal method to find the altitude. Then follow the preceding procedure to find the base, the hypotenuse, the altitude to the hypotenuse, and the side of the square. Each meets the conditions of the problem.}

\Unit{n11}
\NumBox{Eleven}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.48pt] (0,0) -- (0,6.32) -- (9.6,0) -- cycle;
  \draw[line width=0.46pt] (0,0) -- (2.90265,4.40909);
  \draw[line width=0.46pt] (2.90265,4.40909) -- (1.75034,2.65875) -- (0,3.81106) -- (1.15231,5.5614);
  \draw[line width=0.46pt] (3.43019,1.84858) circle[radius=1.84858cm];
  \node[align=center,inner sep=0pt,rotate=90] at (-0.385,3.40648) {base sought};
  \node[align=center,inner sep=0pt] at (4.272,-0.38) {altitude sought};
  \node[align=center,inner sep=0pt,rotate=-33.35824] at (4.8404,3.78632) {hypotenuse sought};
  \node[align=center,inner sep=0pt,rotate=-33.35824] at (1.45133,4.11008) {side\\sought};
  \node[align=center,inner sep=0pt,rotate=56.64176] at (3.43019,1.84858) {diameter\\sought};
\end{tikzpicture}}
\Quest{Now we have a right triangle with a large circular void and a small square void, separated by the altitude to the hypotenuse, as in the figure. We are told only that, compared with the side of the square in sun, the diameter of the circle in sun is longer by one shaku six sun five bu, and that, compared with the hypotenuse in sun, the altitude in sun is shorter by five sun five bu. How long are the base, altitude, hypotenuse, side of the square, and diameter of the circle?}
\Folio{12v}%
\StepLine{d0033}{\Lead{Answer.} Find the altitude by the procedure that follows.}
\Plain{\Lead{Procedure.} Set up one celestial unknown for the altitude. Add the other number given to get the hypotenuse. Multiply it by the first number given and put the result in position~甲.}
\StepLine{d0035}{Set down the other number given and multiply it by the altitude. Add the result to the number in position~甲. Square the sum. This gives the square of the hypotenuse times the square of the difference between the side of the square and the altitude to the hypotenuse. Put it in position~乙.}
\StepLine{d0036}{Set down the hypotenuse and square it. From the result take away the square of the altitude. The remainder is the square of the base. Multiply it by the number in position~乙. This gives the square of the altitude times the square of the hypotenuse times the square of the side. Put it in position~丙.}
\StepLine{d0037}{Set down the altitude and square it. Multiply by the number in position~乙. This gives the square of the altitude times the square of the hypotenuse times the square of the difference between the side of the square and the altitude to the hypotenuse. Put it in position~丁.}
\StepLine{d0038}{Set down the altitude and multiply it by itself three times. Multiply by the square of the base. This gives the square of the altitude times the square of the hypotenuse times the square of the altitude to the hypotenuse. Subtract the sum of the numbers in positions~丙 and 丁. Square the remainder. This gives the power of the altitude formed by three multiplications, times the power of the hypotenuse formed by three multiplications, times the square of the difference between the side of the square and the altitude to the hypotenuse, times four times the square of the side. Put it on the left.}
\StepLine{d0039}{Set down the number in position~丙 and multiply it by the number in position~丁. \Folio{13r}%
To make the parts agree, multiply the result by four. Cancel the result against what you put on the left. This gives an equation for root extraction of nine multiplications. Solve it by the reversal method to find the altitude. Then follow the preceding procedure to find the base, hypotenuse, side of the square, and diameter of the circle. Each meets the conditions of the problem.}

\Unit{n12}
\Related{Smith and Mikami on the twelfth problem}{sm-n12}
\GateHead{○ Section on plane figures and the cubes of their oblique sides. Three problems.}
\NumBox{Twelve}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \coordinate (L) at (0,0);
  \coordinate (T) at (3.63,5.75);
  \coordinate (R) at (10.90,-0.12);
  \coordinate (P) at (4.64,3.21);
  \draw[line width=0.58pt] (L) -- (T) -- (R) -- cycle;
  \draw[line width=0.46pt] (L) -- (P) -- (T) (P) -- (R);
  \node[inner sep=0pt,rotate=-0.6] at (5.24,-0.42) {large oblique side};
  \node[inner sep=0pt,rotate=-38.9] at (7.77,3.01) {middle oblique side};
  \node[inner sep=0pt,rotate=57.7] at (1.51,3.15) {small oblique side};
  \node[inner sep=0pt,rotate=-28.0] at (7.14,1.47) {oblique side 甲};
  \node[inner sep=0pt,rotate=34.7] at (2.82,1.49) {oblique side 乙};
  \node[align=center,inner sep=0pt,rotate=-68.3] at (3.72,3.89) {oblique\\side 丙};
\end{tikzpicture}}
\Quest{Now there are three oblique sides. Inside them, as in the figure, are oblique sides 甲, 乙, and 丙. Oblique side 甲 is six sun, oblique side 乙 four sun, and oblique side 丙 one sun and four point four seven bu. We are told only that if we cube the large oblique side and cube the small oblique side and add the two results, we have a total volume of six hundred thirty-seven tsubo, reckoned in cubic sun. Separately, if we cube the middle oblique side and again cube the large oblique side and add the two results, we have a total volume of eight hundred fifty-five tsubo, reckoned in cubic sun. How long is each of the large, middle, and small oblique sides?}
\StepLine{e0005}{\Lead{Answer.} Find the large oblique side by the procedure that follows.}
\Folio{13v}%
\Plain{\Lead{Procedure.} Set up one celestial unknown for the large oblique side. Cube it and subtract the result from the first number given. The remainder is the cube of the small oblique side. Square it and put the result in position~子.}
\StepLine{e0007}{Set down the number given separately. From it take away the cube of the large oblique side. The remainder is the cube of the middle oblique side. Square it and put the result in position~丑.}
\StepLine{e0008}{Set down and add the square of oblique side 甲 and the square of oblique side 乙. Put the result in position~寅.}
\StepLine{e0009}{Set down and add the square of the large oblique side and the square of oblique side 乙. From the sum subtract the square of oblique side 甲. Multiply the remainder by the square of oblique side 甲 to get one number. Set down and add the square of the large oblique side and the square of oblique side 甲. From the sum subtract the square of oblique side 乙. Multiply the remainder by the square of oblique side 丙 to get another number. Add the preceding two terms. Put the result in position~卯.}
\StepLine{e0010}{Set down and add the squares of the large oblique side, oblique side 甲, and oblique side 丙. From the sum subtract the square of oblique side 乙. Multiply the remainder by the square of oblique side 乙 to get one number. Set down the square of the large oblique side. From it subtract the square of oblique side 甲. Multiply the remainder by the square of oblique side 丙 to get another number. Add the preceding two terms. Put the result in position~辰.}
\StepLine{e0011}{Set down and add the square of the large oblique side and the square of oblique side 丙. From the sum subtract the square of oblique side 乙. Multiply the remainder by the square of oblique side 丙 to get one number. Set down the square of oblique side 乙. From it subtract the square of oblique side 丙. \Folio{14r}%
Multiply the remainder by the square of oblique side 甲 to get another number. Add the preceding two terms and multiply the sum by the square of the large oblique side. Put the result in position~巳.}
\begin{Products}
\Item{e0012}{Multiply together the square of the large oblique side, the square of oblique side 甲, and the numbers in positions~子 and 辰. Take it three times.}
\Item{}{Multiply together the square of the large oblique side and the numbers in positions~子, 寅, and 卯. Take it six times.}
\Item{}{Multiply together the square of oblique side 甲, the square of oblique side 乙, and the numbers in positions~子 and 卯. Take it three times.}
\Item{}{Multiply the square of oblique side 乙 by the square of the number in position~巳. Take it three times.}
\Item{}{Multiply the square of the number in position~辰 by the number in position~巳. Take it three times.}
\end{Products}
\Plain{Add the preceding five terms. Put the result in position~午.}
\begin{Products}
\Item{e0018}{Multiply together the power of the large oblique side formed by three multiplications and the numbers in positions~子 and 卯. Take it three times.}
\Item{}{Multiply together the square of oblique side 甲 and the numbers in positions~子, 寅, and 辰. Take it three times.}
\Item{}{Multiply together the power of oblique side 乙 formed by three multiplications and the numbers in positions~丑 and 辰. Take it three times.}
\Item{}{Multiply together the number in position~子, the square of the number in position~寅, and the number in position~卯. Take it three times.}
\end{Products}
\Plain{Add the preceding four terms. Put the result in position~未.}
\begin{Products}
\Item{e0023}{Multiply together the square of the large oblique side, the number in position~子, and the square of the number in position~卯. Take it three times.}
\Item{}{Multiply together the square of oblique side 甲 and the numbers in positions~子, 寅, and 巳. Take it three times.}
\Item{}{Multiply together the power of oblique side 乙 formed by three multiplications and the numbers in positions~丑 and 巳. Take it three times.}
\Item{}{Multiply together the square of oblique side 乙, the number in position~丑, and the square of the number in position~辰. Take it three times.}
\end{Products}
\Plain{Add the preceding four terms. Put the result in position~申.}
\begin{Products}
\Item{e0028}{Multiply together the square of the large oblique side, the square of oblique side 甲, and the numbers in positions~子 and 巳. Take it three times.}
\Item{}{\Folio{14v}%
Multiply together the square of oblique side 甲 and the numbers in positions~子, 卯, and 辰. Take it three times.}
\Item{}{Multiply together the numbers in positions~子 and 寅 and the square of the number in position~卯. Take it three times.}
\Item{}{Multiply the number in position~辰 by the square of the number in position~巳. Take it three times.}
\end{Products}
\Plain{Add the preceding four terms. Put the result in position~酉.}
\begin{Products}
\Item{e0033}{Multiply together the power of the large oblique side formed by five multiplications and the numbers in positions~子 and 丑. Take it once.}
\Item{}{Multiply together the square of the large oblique side, the numbers in positions~子 and 丑, and the square of the number in position~寅. Take it three times.}
\Item{}{Multiply the power of oblique side 甲 formed by five multiplications by the square of the number in position~子. Take it once.}
\Item{}{Multiply together the square of oblique side 甲, the square of oblique side 乙, and the numbers in positions~子, 丑, and 寅. Take it three times.}
\Item{}{Multiply together the square of oblique side 甲 and the numbers in positions~子, 卯, and 巳. Take it three times.}
\Item{}{Multiply the power of oblique side 乙 formed by five multiplications by the square of the number in position~丑. Take it once.}
\Item{}{Cube the number in position~巳. Take it once.}
\end{Products}
\Plain{Add the preceding seven terms. Put the result in position~戌.}
\begin{Products}
\Item{e0041}{Multiply together the power of the large oblique side formed by three multiplications and the numbers in positions~子, 丑, and 寅. Take it three times.}
\Item{}{Multiply together the square of the large oblique side, the square of oblique side 甲, the square of oblique side 乙, and the numbers in positions~子 and 丑. Take it three times.}
\Item{}{Multiply together the square of oblique side 乙 and the numbers in positions~丑, 辰, and 巳. Take it six times.}
\Item{}{Multiply together the numbers in positions~子 and 丑 and the power of the number in position~寅 formed by two multiplications. Take it once.}
\Item{}{Multiply the number in position~子 by the power of the number in position~卯 formed by two multiplications. Take it once.}
\Item{}{Multiply the number in position~丑 by the power of the number in position~辰 formed by two multiplications. Take it once.}
\end{Products}
\Plain{Add the preceding six terms. Put the result in position~亥.}
\begin{Products}
\Item{e0048}{Multiply the square of the number in position~丑 \Folio{15r}%
by the power of the number in position~午 formed by two multiplications. Take it once.}
\Item{}{Multiply together the square of the number in position~丑, the number in position~午, and the square of the number in position~未. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 午, 申, and 亥. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 午, 酉, and 戌. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 未, 申, and 戌. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 未, 酉, and 亥. Take it three times.}
\Item{}{Multiply the number in position~丑 by the power of the number in position~申 formed by two multiplications. Take it once.}
\Item{}{Multiply together the numbers in positions~丑 and 申 and the square of the number in position~酉. Take it three times.}
\Item{}{Cube the number in position~戌. Take it once.}
\Item{}{Multiply the number in position~戌 by the square of the number in position~亥. Take it three times.}
\end{Products}
\Plain{Add the preceding ten terms. Put the result on the left.}
\begin{Products}
\Item{e0059}{Multiply together the square of the number in position~丑, the square of the number in position~午, and the number in position~未. Take it three times.}
\Item{}{Multiply the square of the number in position~丑 by the power of the number in position~未 formed by two multiplications. Take it once.}
\Item{}{Multiply together the numbers in positions~丑, 午, 申, and 戌. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 午, 酉, and 亥. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 未, 申, and 亥. Take it three times.}
\Item{}{Multiply together the numbers in positions~丑, 未, 酉, and 戌. Take it three times.}
\Item{}{Multiply together the number in position~丑, the square of the number in position~申, and the number in position~酉. Take it three times.}
\Item{}{Multiply the number in position~丑 by the power of the number in position~酉 formed by two multiplications. Take it once.}
\Item{}{Multiply the square of the number in position~戌 by the number in position~亥. Take it three times.}
\Item{}{Cube the number in position~亥. Take it once.}
\end{Products}
\Plain{Add the preceding ten terms. \Folio{15v}%
Cancel the result against what you put on the left. This gives an equation for root extraction of fifty-three multiplications. Solve it by the reversal method to find the large oblique side. Then follow the preceding procedure to find the middle and small oblique sides. Each meets the conditions of the problem.}

\Unit{n13}
\NumBox{Thirteen}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \coordinate (P) at (0,6.56);
  \coordinate (Q) at (6.56,3.10);
  \coordinate (R) at (4.50,0);
  \draw[line width=0.58pt] (P) -- (6.56,6.56) -- (6.56,0) -- (0,0) -- cycle;
  \draw[line width=0.46pt] (P) -- (Q) -- (R) -- cycle;
  \node[rotate=90,inner sep=0pt] at (-0.36,3.28) {side of the square};
  \node[inner sep=0pt] at (3.12,6.91) {same};
  \node[rotate=-90,inner sep=0pt] at (6.91,3.64) {same};
  \node[inner sep=0pt] at (3.33,-0.35) {same};
  \node[rotate=-55.6,inner sep=0pt] at (2.87,3.03) {large oblique side};
  \node[rotate=-27.8,inner sep=0pt] at (3.76,4.16) {middle oblique side};
  \node[rotate=56.4,align=center,inner sep=0pt] at (4.93,1.77) {small\\oblique side};
\end{tikzpicture}}
\Quest{Now there are three oblique sides in a square, as in the figure. We are told only that if we cube the large oblique side and cube the small oblique side and add the two results, we have a total volume of three thousand eight hundred seventeen tsubo, reckoned in cubic sun. We are also told that if we cube the middle oblique side and cube the large oblique side and add the two results, we have a total volume of five thousand five hundred seventy-two tsubo, reckoned in cubic sun. The side of the square is one shaku two sun. How long are the large, middle, and small oblique sides?}
\StepLine{f0004}{\Lead{Answer.} Find the large oblique side by the procedure that follows.}
\Plain{\Lead{Procedure.} Set up one celestial unknown for the large oblique side. Cube it and subtract the result from the first number given. The remainder is the cube of the small oblique side. Square it and put the result in position~虛.}
\StepLine{f0006}{Set down the other number given. \Folio{16r}%
From it take away the cube of the large oblique side. The remainder is the cube of the middle oblique side. Square it and put the result in position~危.}
\StepLine{f0007}{Set down twelve times the square of the large oblique side. Subtract eight times the square of the side. Put the remainder in position~室.}
\StepLine{f0008}{Set down and add six times the power of the large oblique side formed by three multiplications and sixteen times the power of the side formed by three multiplications. From the sum take away eight times the product of the square of the large oblique side and the square of the side. Put the remainder in position~壁.}
\StepLine{f0009}{Set down and add twelve times the power of the large oblique side formed by three multiplications and thirty-two times the power of the side formed by three multiplications. From the sum take away thirty-two times the product of the square of the large oblique side and the square of the side. Put the remainder in position~奎.}
\StepLine{f0010}{Set down and add four times the power of the large oblique side formed by five multiplications, thirty-two times the product of the square of the large oblique side and the power of the side formed by three multiplications, and four times the number in position~危. From this take away the sum of sixteen times the product of the power of the large oblique side formed by three multiplications and the square of the side, and the number in position~虛. Put the remainder in position~婁.}
\StepLine{f0011}{Set down and add six times the power of the large oblique side formed by three multiplications and thirty-two times the power of the side formed by three multiplications. From the sum take away twenty-four times the product of the square of the large oblique side and the square of the side. Put the remainder in position~胃.}
\StepLine{f0012}{Set down and add twenty-four times the product of the power of the large oblique side formed by three multiplications and the square of the side, and four times the number in position~虛. From this take away the sum of four times the power of the large oblique side formed by five multiplications and the number in position~危. Put the remainder in position~昴.}
\StepLine{f0013}{Set down \Folio{16v}%
and add the power of the large oblique side formed by seven multiplications, thirty-two times the product of the power of the large oblique side formed by three multiplications and the power of the side formed by three multiplications, and four times the product of the square of the large oblique side and the number in position~危. From this take away the sum of eight times the product of the power of the large oblique side formed by five multiplications and the square of the side, four times the product of the square of the large oblique side and the number in position~虛, and eight times the product of the square of the side and the number in position~危. Put the remainder in position~畢.}
\begin{Products}
\Item{f0014}{Multiply together the square of the large oblique side, the square of the side, and the numbers in positions~虛, 危, and 奎. Take it one thousand one hundred fifty-two times.}
\Item{}{Multiply together the square of the large oblique side and the numbers in positions~虛, 危, 室, and 胃. Take it thirty-six times.}
\Item{}{Multiply together the square of the large oblique side and the numbers in positions~虛, 壁, and 畢. Take it thirty-six times.}
\Item{}{Multiply together the square of the side and the numbers in positions~虛, 危, and 昴. Take it two hundred eighty-eight times.}
\Item{}{Multiply together the square of the side, the number in position~虛, and the square of the number in position~婁. Take it forty-eight times.}
\Item{}{Multiply together the square of the number in position~虛 and the numbers in positions~危 and 室. Take it one hundred eight times.}
\Item{}{Multiply together the square of the number in position~虛, the square of the number in position~室, and the number in position~壁. Take it three times.}
\Item{}{Multiply the square of the number in position~虛 by the square of the number in position~壁. Take it eighteen times.}
\Item{}{Multiply together the numbers in positions~虛, 危, 奎, and 胃. Take it eighteen times.}
\Item{}{Multiply together the numbers in positions~虛, 室, 奎, and 畢. Take it three times.}
\Item{}{Multiply together the numbers in positions~虛, 壁, 婁, and 胃. Take it three times.}
\Item{}{Multiply together the numbers in positions~虛, 婁, and 畢. Take it eighteen times.}
\Item{}{Multiply the number in position~胃 by the square of the number in position~畢. Take it three times.}
\Item{}{Multiply the square of the number in position~昴 \Folio{17r}%
by the number in position~畢. Take it three times.}
\end{Products}
\Plain{Add the preceding fourteen terms. Put the result in position~觜.}
\begin{Products}
\Item{f0029}{Multiply together the power of the large oblique side formed by three multiplications and the numbers in positions~虛, 危, and 奎. Take it four hundred thirty-two times.}
\Item{}{Multiply together the square of the large oblique side and the numbers in positions~虛, 危, and 昴. Take it two hundred sixteen times.}
\Item{}{Multiply together the square of the large oblique side, the number in position~虛, and the square of the number in position~婁. Take it thirty-six times.}
\Item{}{Multiply together the power of the side formed by three multiplications and the numbers in positions~虛, 危, and 奎. Take it seven hundred sixty-eight times.}
\Item{}{Multiply together the square of the side and the numbers in positions~虛, 危, 室, and 胃. Take it forty-eight times.}
\Item{}{Multiply together the square of the side and the numbers in positions~虛, 壁, and 畢. Take it forty-eight times.}
\Item{}{Multiply together the numbers in positions~虛, 室, 婁, and 昴. Take it three times.}
\Item{}{Multiply together the numbers in positions~虛, 壁, 奎, and 昴. Take it three times.}
\Item{}{Multiply together the number in position~虛, the square of the number in position~奎, and the number in position~婁. Take it three times.}
\Item{}{Multiply together the number in position~危, the square of the number in position~胃, and the number in position~昴. Take it three times.}
\end{Products}
\Plain{Add the preceding ten terms. Put the result in position~參.}
\begin{Products}
\Item{f0040}{Multiply together the square of the large oblique side, the square of the side, and the numbers in positions~虛, 危, and 婁. Take it one thousand one hundred fifty-two times.}
\Item{}{Multiply together the square of the large oblique side and the numbers in positions~虛, 危, 壁, and 胃. Take it thirty-six times.}
\Item{}{Multiply together the square of the large oblique side and the numbers in positions~虛, 危, and 畢. Take it two hundred sixteen times.}
\Item{}{Multiply together the square of the side and the numbers in positions~虛, 危, 室, and 昴. Take it forty-eight times.}
\Item{}{Multiply together the square of the side, the numbers in positions~虛 \Folio{17v}%
and 危, and the square of the number in position~奎. Take it forty-eight times.}
\Item{}{Multiply together the square of the number in position~虛, the number in position~危, and the square of the number in position~室. Take it eighteen times.}
\Item{}{Multiply together the square of the number in position~虛 and the numbers in positions~危 and 壁. Take it one hundred eight times.}
\Item{}{Multiply together the square of the number in position~虛, the number in position~室, and the square of the number in position~壁. Take it three times.}
\Item{}{Multiply together the numbers in positions~虛, 危, 室, 奎, and 胃. Take it three times.}
\Item{}{Multiply together the numbers in positions~虛, 室, 婁, and 畢. Take it three times.}
\Item{}{Multiply together the numbers in positions~虛, 壁, 奎, and 畢. Take it three times.}
\Item{}{Multiply together the numbers in positions~虛, 危, 胃, and 婁. Take it eighteen times.}
\Item{}{Multiply together the numbers in positions~危 and 胃 and the square of the number in position~昴. Take it three times.}
\Item{}{Multiply together the number in position~危, the square of the number in position~胃, and the number in position~畢. Take it three times.}
\end{Products}
\Plain{Add the preceding fourteen terms. Put the result in position~井.}
\begin{Products}
\Item{f0055}{Multiply together the power of the large oblique side formed by three multiplications and the numbers in positions~虛, 危, and 婁. Take it four hundred thirty-two times.}
\Item{}{Multiply together the square of the large oblique side and the numbers in positions~虛, 危, 室, and 昴. Take it thirty-six times.}
\Item{}{Multiply together the square of the large oblique side, the numbers in positions~虛 and 危, and the square of the number in position~奎. Take it thirty-six times.}
\Item{}{Multiply together the power of the side formed by three multiplications and the numbers in positions~虛, 危, and 婁. Take it seven hundred sixty-eight times.}
\Item{}{Multiply together the square of the side and the numbers in positions~虛, 危, 壁, and 胃. Take it forty-eight times.}
\Item{}{Multiply together the square of the side and the numbers in positions~虛, 危, and 畢. Take it two hundred eighty-eight times.}
\Item{}{Multiply together the numbers in positions~虛, 危, 奎, and 昴. \Folio{18r}%
Take it eighteen times.}
\Item{}{Multiply together the numbers in positions~虛, 壁, 婁, and 昴. Take it three times.}
\Item{}{Multiply together the numbers in positions~虛 and 奎 and the square of the number in position~婁. Take it three times.}
\Item{}{Multiply the number in position~昴 by the square of the number in position~畢. Take it three times.}
\end{Products}
\Plain{Add the preceding ten terms. Put the result in position~鬼.}
\begin{Products}
\Item{f0066}{Multiply together the power of the large oblique side formed by three multiplications, the square of the side, the number in position~虛, and the square of the number in position~危. Take it six thousand nine hundred twelve times.}
\Item{}{Multiply together the square of the large oblique side and the numbers in positions~虛, 危, 室, and 畢. Take it thirty-six times.}
\Item{}{Multiply together the square of the large oblique side, the number in position~虛, the square of the number in position~危, and the number in position~胃. Take it two hundred sixteen times.}
\Item{}{Multiply together the power of the side formed by five multiplications, the number in position~虛, and the square of the number in position~危. Take it four thousand ninety-six times.}
\Item{}{Multiply together the square of the side and the numbers in positions~虛, 危, 壁, and 昴. Take it forty-eight times.}
\Item{}{Multiply together the square of the side and the numbers in positions~虛, 危, 奎, and 婁. Take it ninety-six times.}
\Item{}{Multiply together the square of the number in position~虛, the number in position~危, and the power of the number in position~室 formed by two multiplications. Take it once.}
\Item{}{Multiply together the square of the number in position~虛 and the numbers in positions~危, 室, and 壁. Take it thirty-six times.}
\Item{}{Multiply together the numbers in positions~虛, 危, 室, 婁, and 胃. Take it three times.}
\Item{}{Multiply the square of the number in position~虛 by the square of the number in position~危. Take it two hundred sixteen times.}
\Item{}{Multiply together the numbers in positions~虛, 危, 壁, 奎, and 胃. Take it three times.}
\Item{}{Multiply together the numbers in positions~虛, 危, 奎, and 畢. Take it eighteen times.}
\Item{}{Multiply the square of the number in position~虛 by the power of the number in position~壁 formed by two multiplications. \Folio{18v}%
Take it once.}
\Item{}{Multiply together the numbers in positions~虛, 壁, 婁, and 畢. Take it three times.}
\Item{}{Multiply the square of the number in position~危 by the power of the number in position~胃 formed by two multiplications. Take it once.}
\Item{}{Cube the number in position~畢. Take it once.}
\end{Products}
\Plain{Add the preceding sixteen terms. Put the result in position~柳.}
\begin{Products}
\Item{f0083}{Multiply together the power of the large oblique side formed by five multiplications, the number in position~虛, and the square of the number in position~危. Take it one thousand seven hundred twenty-eight times.}
\Item{}{Multiply together the square of the large oblique side, the power of the side formed by three multiplications, the number in position~虛, and the square of the number in position~危. Take it nine thousand two hundred sixteen times.}
\Item{}{Multiply together the square of the large oblique side and the numbers in positions~虛, 危, 壁, and 昴. Take it thirty-six times.}
\Item{}{Multiply together the square of the large oblique side and the numbers in positions~虛, 危, 奎, and 婁. Take it seventy-two times.}
\Item{}{Multiply together the square of the side and the numbers in positions~虛, 危, 室, and 畢. Take it forty-eight times.}
\Item{}{Multiply together the square of the side, the number in position~虛, the square of the number in position~危, and the number in position~胃. Take it two hundred eighty-eight times.}
\Item{}{Multiply together the numbers in positions~虛, 危, 室, 奎, and 昴. Take it three times.}
\Item{}{Multiply together the numbers in positions~虛 and 危 and the power of the number in position~奎 formed by two multiplications. Take it once.}
\Item{}{Multiply together the numbers in positions~虛, 危, 婁, and 昴. Take it eighteen times.}
\Item{}{Multiply the number in position~虛 by the power of the number in position~婁 formed by two multiplications. Take it once.}
\Item{}{Multiply together the numbers in positions~危, 胃, 昴, and 畢. Take it six times.}
\Item{}{Multiply the number in position~危 by the power of the number in position~昴 formed by two multiplications. Take it once.}
\end{Products}
\Plain{Add the preceding twelve terms. Put the result in position~星.}
\begin{Products}
\Item{f0096}{Multiply the square of the number in position~危 by the power of the number in position~觜 \Folio{19r}%
formed by two multiplications. Take it once.}
\Item{}{Multiply together the square of the number in position~危, the number in position~觜, and the square of the number in position~參. Take it three times.}
\Item{}{Multiply together the numbers in positions~危, 觜, 井, and 星. Take it three times.}
\Item{}{Multiply together the numbers in positions~危, 觜, 鬼, and 柳. Take it three times.}
\Item{}{Multiply together the numbers in positions~危, 參, 井, and 柳. Take it three times.}
\Item{}{Multiply together the numbers in positions~危, 參, 鬼, and 星. Take it three times.}
\Item{}{Multiply the number in position~危 by the power of the number in position~井 formed by two multiplications. Take it once.}
\Item{}{Multiply together the numbers in positions~危 and 井 and the square of the number in position~鬼. Take it three times.}
\Item{}{Cube the number in position~柳. Take it once.}
\Item{}{Multiply the number in position~柳 by the square of the number in position~星. Take it three times.}
\end{Products}
\Plain{Add the preceding ten terms. Put the result on the left.}
\begin{Products}
\Item{f0107}{Multiply together the square of the number in position~危, the square of the number in position~觜, and the number in position~參. Take it three times.}
\Item{}{Multiply the square of the number in position~危 by the power of the number in position~參 formed by two multiplications. Take it once.}
\Item{}{Multiply together the numbers in positions~危, 觜, 井, and 柳. Take it three times.}
\Item{}{Multiply together the numbers in positions~危, 觜, 鬼, and 星. Take it three times.}
\Item{}{Multiply together the numbers in positions~危, 參, 井, and 星. Take it three times.}
\Item{}{Multiply together the numbers in positions~危, 參, 鬼, and 柳. Take it three times.}
\Item{}{Multiply together the number in position~危, the square of the number in position~井, and the number in position~鬼. Take it three times.}
\Item{}{Multiply the number in position~危 by the power of the number in position~鬼 formed by two multiplications. Take it once.}
\Item{}{Multiply the square of the number in position~柳 by the number in position~星. Take it three times.}
\Item{}{Cube the number in position~星. Take it once.}
\end{Products}
\Plain{Add the preceding ten terms. Cancel the result against what you put on the left. This gives \Folio{19v}%
an equation for root extraction of seventy-one multiplications. Solve it by the reversal method to find the large oblique side. Then follow the preceding procedure to find the middle and small oblique sides. Each meets the conditions of the problem.}

\Unit{n14}
\Related{On the numerical data in this problem}{before}
\Related{Smith and Mikami on this problem and the order of elimination}{sm-n14}
\NumBox{Fourteen}
\Figure{%
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \coordinate (upper) at (2.74,7.04);
  \coordinate (right) at (5.95,4.63);
  \coordinate (lower) at (2.83,0.00);
  \coordinate (left) at (0.00,5.88);
  \draw[line width=0.58pt] (upper) -- (right) -- (lower) -- (left) -- cycle;
  \draw[line width=0.44pt] (upper) -- (lower);
  \draw[line width=0.38pt] (left) -- (right);
  \node[inner sep=0pt] at (3.15,3.72) {甲};
  \node[inner sep=0pt] at (1.42,3.89) {乙};
  \node[inner sep=0pt] at (4.68,3.39) {丙};
  \node[inner sep=0pt] at (3.55,4.70) {丁};
  \node[inner sep=0pt] at (4.35,6.32) {戊};
  \node[inner sep=0pt] at (1.38,6.90) {己};
\end{tikzpicture}}
\Quest{Now we have two flat pyramids.\footnote{The six lengths are the four sides and the two diagonals of a plane quadrilateral. This gives the sixth condition, which the text does not state.} We are told only this. Set down the lengths 甲, 乙, 丙, 丁, 戊, and 己 in sun and cube each separately. The differences are given as follows.}
\Quest{The result for 乙 falls short of that for 甲 by a volume of two hundred seventy-one tsubo, reckoned in cubic sun.}
\Quest{The result for 丙 falls short of that for 乙 by a volume of two hundred seventeen tsubo, reckoned in cubic sun.}
\Quest{The result for 丁 falls short of that for 丙 by a volume of sixty tsubo zero eight bu\Slp{s191a}, reckoned in cubic sun.}
\Quest{The result for 戊 falls short of that for 丁 by a volume of three hundred twenty-six tsubo two bu, reckoned in cubic sun.}
\Quest{The result for 己 falls short of that for 戊 by a volume of sixty-one tsubo, reckoned in cubic sun.}
\Quest{How long are 甲, 乙, 丙, 丁, 戊, and 己?}
\StepLine{g0010}{\Lead{Answer.} Find 甲 by the reversal method for one thousand four hundred fifty-seven multiplications. The expansions and eliminations \Folio{20r}%
branch out in so many directions and take so long to write out that I omit them. Here is the outline of how to set up the procedure and expand the terms.}
\StepLine{g0011}{Set up one celestial unknown for 甲. Use it to find the cubes of 乙, 丙, 丁, 戊, and 己 separately. From here proceed as follows.}
\StepLine{g0012}{Eliminate the cube of 己 and expand the terms as far as the power of seventeen multiplications.}
\StepLine{g0013}{Next eliminate the cube of 戊 and expand the terms as far as the power of fifty-three multiplications.}
\StepLine{g0014}{Next eliminate the cube of 丁 and expand the terms as far as the power of one hundred sixty-one multiplications.}
\StepLine{g0015}{Next eliminate the cube of 丙 and expand the terms as far as the power of four hundred eighty-five multiplications.}
\Plain{Now set up the procedure and eliminate the cube of 乙. Find two expressions that are exactly equal and cancel one against the other. This gives an equation for root extraction of one thousand four hundred fifty-seven multiplications. Solve it by the reversal method to find 甲.}
\Plain{This is what it means to lead someone in step by step. Here, I think, lies the secret of solving hard problems. For students this, above all, is the task at hand.}

\Unit{n15}
\GateHead{○ Section on making the numerators agree. One problem.}
\NumBox{Fifteen}
\Quest{Now there are seven kanme of silver \NoteL〔the original book says three kanme〕\NoteR{} and five kanme of cupelled silver. We do not know for how many years the two sums were borrowed. In the final \Folio{20v}%
year the repayment of principal and interest together comes to twenty-nine kanme of silver and twenty-eight kanme of cupelled silver. We are told only that the annual interest on the cupelled silver is higher than that on the silver by four monme per hundred me. What are the annual rates of interest, in tenths, on the silver and the cupelled silver, and for how many years were they borrowed? Interest is added to interest.}
\StepLine{g0020}{\Lead{Answer.} Find the annual rate of interest on the silver by the procedure that follows.}
\Plain{As the figures stand in the original book, there is less silver than cupelled silver in the principal, but more silver than cupelled silver in the total of principal and interest. So I have increased the principal in silver in giving the procedure.}
\Plain{\Lead{Procedure.} Set up one celestial unknown for the annual rate of interest on the silver. Add one for the principal. \NoteL〔We find separately that the loan runs for more than eight years but less than nine.〕\NoteR{} Multiply the result just found seven times in succession by that same number. Multiply by the principal in silver and put the result in position~甲.}
\StepLine{g0023}{Set down the annual rate of interest on the silver. Multiply it by the hundred me given and add the four monme given to the result. This gives the annual interest on a hundred me of cupelled silver. Add the hundred me given. Starting with this sum, multiply seven times in succession by that same sum. Multiply by the principal in cupelled silver and put the result in position~乙.}
\StepLine{g0024}{Set down the total of principal and interest in silver. Subtract the number in position~甲. Multiply the remainder \Folio{21r}%
by the annual interest on a hundred me of cupelled silver and also by the number in position~乙. Put the result on the left.}
\StepLine{g0025}{Set down the hundred me given. Multiply this number seven times in succession by the same hundred me. Multiply by the total of principal and interest in cupelled silver. Subtract the number in position~乙 from the result. Multiply the remainder by the hundred me given, then by the annual rate of interest on the silver, and also by the number in position~甲. Cancel the result against what you put on the left. This gives an equation for root extraction of fifteen multiplications. Solve it by the reversal method to find the annual rate of interest on the silver.}
\Plain{Then follow the preceding procedure to find the annual rate of interest on the cupelled silver and the fraction of a year by which the term of the loan exceeds eight years. Each meets the conditions of the problem.}
\Plain{Procedure for finding how far the term of the loan exceeds or falls short of a given number of years. Set down the totals of principal and interest in silver and in cupelled silver, each as a dividend. Set down the principals in silver and in cupelled silver, each as a divisor.}
\StepLine{g0028}{For the first year, use the rule of division.}
\StepLine{g0029}{For two years, extract the square root.}
\StepLine{g0030}{For three years, extract the cube root.}
\StepLine{g0031}{For four years, extract the root of three multiplications.}
\StepLine{g0032}{For five years, extract the root of four multiplications.}
\StepLine{g0033}{For six years, extract the root of five multiplications.}
\StepLine{g0034}{For seven years, extract the root of six multiplications.}
\StepLine{g0035}{For eight years, extract the root of seven multiplications.}
\StepLine{g0036}{For nine years, extract the root of eight multiplications.}
\StepLine{g0037}{For more years, follow the same pattern.}
\StepLine{g0038}{Then compare the difference between the quotients you find for silver and cupelled silver with the difference in annual rates of interest given in the problem above. If it is greater, the loan runs for more than that number of years. If it is smaller, the loan runs for fewer years.}

\Unit{end}
\StepLine{g0039}{Of the fifteen procedures described above, in the third, the procedure for finding the side of 丁 directly is the reversal method for \Folio{21v}%
twenty-six multiplications.}
\StepLine{g0040}{In the fourth, the procedure for finding the side of 丙 directly is the reversal method for one hundred seven multiplications.}
\StepLine{g0041}{In the seventh, the procedure for finding the base directly is the reversal method for fifty-one multiplications\Slp{s211a}.}
\StepLine{g0042}{In the eighth, the procedure for finding the base is the reversal method for thirty-five multiplications.}
\Plain{These four procedures would take so much writing that I have taken a shortcut and given in each case the procedure for finding the quotient. Yet once you grasp the principles of the procedures given above, you can understand their thousand changes and ten thousand transformations. That is all.}
\BookHead{End of Hatsubi sanpō}
\Folio{Kr}%
\Speak{Our teacher Takakazu wrote this book. We have studied under him and pursued our inquiries for some years now. We have gained a little insight into the depths of his teaching and he has kindly given us his permission. So we have now copied the book, corrected it, and commissioned the block cutter to pass it down through all the generations to come. That is all we have to say.}
\Signed{Corrected by Mitaki Shirōemon Gunchi (三瀧四郎右衛門郡智)\\ and Mitsumata Hachizaemon Hisanaga (三俣八左衛門久長)}
\Folio{Kv}%
\Signed{Published by Hon'ya Kahei (本屋嘉兵衛).}

\clearpage\endgroup
\pagestyle{guide}
\renewcommand{\Here}{a}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Each entry leads to the leaf of the print on which the term is explained or first stands, in both texts. The two numbers on the right are pages of this reader. The line below names works in English that use the same word for the same thing; they are listed \Go{sources}{at the end}. Where no work is named, the word is ordinary English. ``Our own rendering'' means that we found no established English word. Seki's sentences are written in Chinese and were read in Japanese. A Japanese reading is given for the words that have become names in English; the readings of the signs are under \Go{signs}{Notation}.\par
\par\medskip
\TermHeading
\Subhead{A problem and its answer}\Rule
\TermRow{1}{今有}{now we have, now there are}{f-2r}{opens a question}
\TermRow{2}{只云}{we are told only}{f-2r}{\Go{ref-2}{Wimmer-Zagier--Zagier}; what follows is the first given number or relation; Wimmer-Zagier and Zagier: \emph{it is told only that}}
\TermRow{3}{別, 又云}{separately; we are also told}{f-3r}{a second condition, or a third}
\TermRow{4}{云數}{the number given}{f-2r}{our own rendering; 只云數 or 先云數 is the first, 別云數 and 又云數 the second}
\TermRow{5}{荅曰}{answer}{f-2r}{names the unknown; there is no number}
\TermRow{6}{術曰}{procedure}{f-2r}{術 is also the word for the whole calculation}
\TermRow{7}{依左術}{by the procedure that follows}{f-2r}{our own rendering; literally \emph{by the procedure to the left}: the columns run from right to left}
\TermRow{8}{仍推前術}{then follow the preceding procedure}{f-2v}{our own rendering; the other quantities come from the positions already formed}
\TermRow{9}{各合問}{each meets the conditions of the problem}{f-2v}{our own rendering; closes a procedure}
\TermRow{10}{演段}{expanding the terms}{f-19v}{our own rendering; the derivation that Seki left out. Smith and Mikami: \emph{analysis}. Takebe's commentary has the word in its title}
\Subhead{The unknown and the equation}\Rule
\TermRow{11}{立天元一}{set up one celestial unknown}{f-2r}{our own rendering; \emph{ryū tengen'ichi}, the beginning of the \emph{tengen} method, which came from China. Wylie, Smith and Mikami: \emph{celestial element}}
\TermRow{12}{位}{position}{f-2r}{our own rendering; a named place for an expression; in a sum the word counts the terms: 右六位, \emph{the preceding six terms}}
\TermRow{13}{寄甲位}{put the result in position 甲}{f-2r}{our own rendering; Smith and Mikami: \emph{call the result A}}
\TermRow{14}{寄左}{put the result on the left}{f-2v}{our own rendering; Wylie: \emph{set aside on the left}}
\TermRow{15}{與寄左相消}{cancel against what you put on the left}{f-2v}{\Go{ref-3}{Wylie}, \Go{ref-1}{Smith--Mikami}, \Go{ref-6}{Chemla 1985}; the difference of two equal expressions is the equation}
\TermRow{16}{開方式}{equation for root extraction}{f-2v}{our own rendering; the equation as a row of coefficients}
\TermRow{17}{飜法}{reversal method}{f-2v}{our own rendering; Li Ye (\href{https://github.com/KokunoYumeto/chinese-mathematical-classics/tree/main/ceyuan-haijing}{\emph{Ceyuan haijing}}, 1248) writes 翻 in fourteen places. In each of these equations a coefficient changes its sign while the root is extracted, in ten of them the constant term. The same happens in all of Seki's equations that we calculated, also in problem~5, the only one without the word. Smith and Mikami: \emph{reversed order}, \emph{reversed method}}
\TermRow{18}{適等}{exactly equal}{f-20r}{of the two expressions that are cancelled}
\TermRow{19}{脫}{eliminate}{f-19v}{\Go{ref-1}{Smith--Mikami}; literally \emph{to take off}}
\TermRow{20}{就分}{to make the parts agree}{f-9r}{our own rendering; said seven times, always before a multiplication by the number that the other expression is a multiple of. Li Ye uses the words in the same way: one expression is nine times a square, and so the other is multiplied by nine. Ogawa explains them otherwise (1993, p.~156): the product is divided among the positions}
\Subhead{Calculation}\Rule
\TermRow{21}{列}{set down}{f-2r}{begins a new step}
\TermRow{22}{併}{add}{f-2v}{\Go{ref-7}{Cullen}; 列併, \emph{set down and add}}
\TermRow{23}{加入}{add to}{f-2r}{}
\TermRow{24}{內減, 餘}{subtract from; remainder}{f-2v}{得內減, \emph{from the result take away}}
\TermRow{25}{自之, 羃}{square}{f-2r}{羃 with a number before it is a higher power: 三乘羃, \emph{the power formed by three multiplications}, the fourth}
\TermRow{26}{再自乘之}{cube}{f-3r}{literally \emph{multiply it twice more by itself}}
\TermRow{27}{相乘}{multiply together, multiply by}{f-2v}{\Go{ref-7}{Cullen}}
\TermRow{28}{段}{times}{f-4r}{our own rendering; literally \emph{pieces}: how many times a product is taken}
\TermRow{29}{五乘方}{of five multiplications}{f-2v}{\Go{ref-5}{Ho}; of the sixth degree. Ho: \emph{fifth-multiplication power}}
\TermRow{30}{開平方, 開立方}{extract the square root, the cube root}{f-2v}{\Go{ref-5}{Ho}, \Go{ref-3}{Wylie}; 開三乘方 is the fourth root}
\TermRow{31}{實}{dividend}{f-2v}{\Go{ref-3}{Wylie}, \Go{ref-4}{Mikami}, \Go{ref-5}{Ho}, \Go{ref-2}{Wimmer-Zagier--Zagier}; the number from which a root is taken; in an equation the constant term}
\TermRow{32}{見商}{the quotient}{f-3r}{\Go{ref-2}{Wimmer-Zagier--Zagier}; the root found}
\TermRow{33}{法}{divisor}{f-21r}{\Go{ref-3}{Wylie}, \Go{ref-7}{Cullen}}
\TermRow{34}{圓周率, 圓徑率}{circumference term, diameter term of the ratio}{f-2r}{our own rendering; \(\pi\) as a ratio. Smith and Mikami: \emph{moment of the circumference}, \emph{moment of diameter}}
\Subhead{Figures}\Rule
\TermRow{35}{空}{void}{f-1v}{our own rendering; the room that a figure takes inside another; 外餘 is the area left outside}
\TermRow{36}{鈎, 股, 弦}{base, altitude, hypotenuse}{f-8v}{\Go{ref-3}{Wylie}, \Go{ref-4}{Mikami}, \Go{ref-5}{Ho}; the sides of a right triangle, 鈎 the shorter leg}
\TermRow{37}{中鈎}{altitude to the hypotenuse}{f-9r}{our own rendering; literally \emph{middle base}}
\TermRow{38}{長弦}{longer segment of the hypotenuse}{f-11v}{our own rendering; the part cut off by the altitude; 短弦 is the shorter}
\TermRow{39}{平方, 立方}{square, cube}{f-2v}{\Go{ref-5}{Ho}, \Go{ref-3}{Wylie}; also the second and third powers}
\TermRow{40}{方面}{side}{f-3r}{of a square or a cube}
\TermRow{41}{斜}{oblique side}{f-13r}{our own rendering; any line that is not level or upright, so also the sides of a triangle}
\TermRow{42}{兩平錐}{two flat pyramids}{f-19v}{our own rendering; two triangles on one base, pyramids that have been pressed flat}
\Subhead{The five sections}\Rule
\TermRow{43}{平圓解空門}{finding the voids in a circle}{f-1v}{our own rendering; 門, \emph{gate}, is a class of problems}
\TermRow{44}{平立重積門}{the combined areas and volumes of squares and cubes}{f-1v}{our own rendering; 平 the squares, 立 the cubes, 重積 their areas and volumes taken together. We found no explanation of this title}
\TermRow{45}{鈎股積分門}{areas and parts of the right triangle}{f-1v}{our own rendering; 積 is the area; the parts are the figures in it. We found no explanation of this title}
\TermRow{46}{平形斜積門}{plane figures and the cubes of their oblique sides}{f-1v}{our own rendering; 斜積, \emph{solids on the oblique sides}: these problems give sums and differences of the cubes of the sides. We found no explanation of this title}
\TermRow{47}{分子齊同門}{making the numerators agree}{f-1v}{our own rendering; two fractions of a year are brought to one denominator; see \Go{words}{Words from older books}}
\Subhead{Measures and money}\Rule
\TermRow{48}{寸, 尺, 分}{sun, shaku, bu}{f-2r}{\Go{ref-2}{Wimmer-Zagier--Zagier}; ten \emph{bu} are one \emph{sun}, about 3~cm; ten \emph{sun} one \emph{shaku}}
\TermRow{49}{歩}{bu}{f-2r}{the area of a square with the side one \emph{sun}}
\TermRow{50}{坪}{tsubo}{f-5v}{\Go{ref-2}{Wimmer-Zagier--Zagier}; here one cubic \emph{sun}; otherwise a measure of land}
\TermRow{51}{銀, 灰吹}{silver, cupelled silver}{f-20r}{our own rendering; silver as it was in circulation, and silver refined by cupellation. Both were \href{https://www.imes.boj.or.jp/cm/english/FAQs/FAQcurrency/}{paid by weight}}
\TermRow{52}{貫目, 匁}{kanme, monme}{f-20r}{a thousand \emph{monme} make a \emph{kanme}; 百目 is a hundred \emph{monme}}
\TermRow{53}{元利合}{total of principal and interest}{f-20v}{our own rendering}
\TermRow{54}{年利足}{annual rate of interest}{f-20v}{our own rendering; asked in 割, tenths}
\TermRow{55}{利加利}{interest is added to interest}{f-20v}{our own rendering; compound interest. Seki adds it at the end of each full year and counts the last part of a year in proportion}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Seki writes no formulas. He names one unknown, forms further quantities from it in words and puts each of them in a named position. In the end two expressions for the same quantity are cancelled against each other, and that is his equation. This page explains the signs he needs for it. The links on the right open the page on which a sign first stands.\par
\Subhead{Conventions of this edition}
\noindent The print runs in columns, from top to bottom and from right to left. Here the text runs in lines, and each step of a procedure begins a new line. The circle ○ that opens a step stands in the print; in this reader it also leads to the same step in the other language. The numbers in the margin count the leaves of the print, r for the front and v for the back; the last leaf has no number. Words between 〔 and 〕 are small double lines in the print. In the lists of products in the kanbun, read from left to right. A small circle in the kanbun marks a \Go{misprints}{misprint}, a small dot in both texts a remark.\par
\Subhead{\AtKey{signs}The names of the quantities}
\noindent The signs stay as they are in the English. They come from three old Chinese series, here with their Japanese readings.\par\medskip
\noindent\begin{minipage}{\linewidth}\small\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{.21\linewidth}@{\hskip 5mm}p{.73\linewidth}@{}}
The ten stems & 甲 kō, 乙 otsu, 丙 hei, 丁 tei, 戊 bo, 己 ki\\
The twelve branches & 子 shi, 丑 chū, 寅 in, 卯 bō, 辰 shin, 巳 shi, 午 go, 未 bi, 申 shin, 酉 yū, 戌 jutsu, 亥 gai\\
The lunar mansions & 虛 kyo, 危 ki, 室 shitsu, 壁 heki, 奎 kei, 婁 rō, 胃 i, 昴 bō, 畢 hitsu, 觜 shi, 參 san, 井 sei, 鬼 ki, 柳 ryū, 星 sei
\end{tabular}\end{minipage}\par\smallskip
\noindent The stems also name the figures of a problem: the cubes 甲, 乙, 丙. The mansions appear only in problem 13, which needs fifteen positions, more than the stems or the branches have.\par
\Subhead{How an equation is written}
\KSym{2r}{立天元一爲小圓徑}{“Set up one celestial unknown for the diameter of the small circle.” The diameter is the unknown, today \(x\).}
\KSym{2r}{寄甲位}{“Put the result in position 甲.” From here on 甲 stands for the expression just formed, as when we write \(A=(x+5)^2\).}
\KSym{2v}{寄左, \quad 與寄左相消}{The first of two equal expressions is put on the left. The second is cancelled against it. What remains is the equation.}
\KSym{4r}{子位。丑位羃相乘九段}{A product: the number in position 子, times the square of the number in position 丑, taken nine times, that is \(9\cdot\text{子}\cdot\text{丑}^2\). The sign 段 says how many times the product is taken. The small 。 separates the factors.}
\KSym{4r}{子位三乘羃}{Powers are counted by multiplications. Three multiplications by 子 lead from 子 to the fourth power. 羃 alone is the square, 再乘羃 the cube.}
\KSym{2v}{開方式五乘方}{An equation “of five multiplications” is an equation of the sixth degree.}
\KSym{2r}{圓周率, \quad 圓徑率}{\(\pi\) is a ratio of two numbers. The procedure multiplies by both and gives neither. With \(\pi=\frac{22}{7}\) they are 22 and~7.}
\Subhead{One procedure written out: problem 2}
\noindent A cube has the edge \(x\), a square the side \(7-x\), and \(\sqrt[3]{(7-x)^2}+\sqrt{x^3}=10\). Seki's \Go{e-n2}{procedure}, line by line:\par\medskip
\noindent\begin{minipage}{\linewidth}\small\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}p{.40\linewidth}@{\hskip 6mm}p{.54\linewidth}@{}}
再自乘之爲立方積寄甲位 & \(\text{甲}=x^3\)\\
爲平方面自之爲平方積寄乙位 & \(\text{乙}=(7-x)^2\)\\
列只云數自之得內減甲位餘寄丙位 & \(\text{丙}=10^2-\text{甲}\)\\
列只云數八之以乙位乘之得數寄丁位 & \(\text{丁}=8\cdot10\cdot\text{乙}\)\\
列只云數以丙位乘之得內減乙位餘自乘之得數寄左 & on the left: \((10\,\text{丙}-\text{乙})^2\)\\
列丙位自之得數加入丁位以甲位相乘得數與寄左相消 & \((10\,\text{丙}-\text{乙})^2=(\text{丙}^2+\text{丁})\,\text{甲}\), of degree 9
\end{tabular}\end{minipage}\par\smallskip
\noindent Seki does not say why this holds. One way to see it: put \(v=\sqrt{\text{甲}}\). The condition says \(\text{乙}=(10-v)^3\), and then both sides are equal to \(v^2(300+v^2-40v)^2\).\par
\Subhead{Measures}
\noindent Ten 分 (\emph{bu}) make a 寸 (\emph{sun}), ten 寸 a 尺 (\emph{shaku}). An area in square \emph{sun} is counted in 歩, also read \emph{bu}, and a volume in cubic \emph{sun} in 坪 (\emph{tsubo}); after 坪 the sign 分 means tenths. Silver is weighed: a thousand 匁 (\emph{monme}) make a 貫目 (\emph{kanme}).\par

\clearpage\Drop{today}{0}{The fifteen problems in today's notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{The fifteen problems in today's notation}
\noindent Seki gives a procedure for each problem and says how many multiplications its equation has, but no numbers and no equation written out. The answers below were calculated for this edition from the conditions of the problems, and then put into Seki's equations. They satisfy them, except in problems 5, 7 and 15, where the print has a fault (see \Go{misprints}{Misprints}); with the right reading they fit there too. Of the procedure for problem 14 Seki gives only a sketch, so there we used the conditions alone. For \(\pi\) its true value was used. That the procedures lead to a true equation was also checked with other numbers in place of the given ones. The degree is that of Seki's equation, always one more than his count of multiplications.\par
\noindent In the right triangle \(a\) is the base 鈎, \(b\) the altitude 股 and \(c\) the hypotenuse 弦.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.045\linewidth][l]{No.}\makebox[.425\linewidth][l]{Conditions}\hfill\makebox[.155\linewidth][l]{Unknown}\hfill\makebox[.055\linewidth][r]{Degree}\hfill\makebox[.275\linewidth][l]{Answer}}\par\smallskip\Rule
\Prob{1}{Circles of diameters \(m,s,s\) in a circle of diameter \(d\), each touching the others: \(\frac{\pi}{4}(d^2-m^2-2s^2)=120\), \(m-s=5\)}{\(s\)}{6}{\(s=7.586877\), \(m=12.586877\), \(d=20.647993\)}
\Prob{2}{Cube of edge \(p\), square of side \(q\): \(\sqrt[3]{q^2}+\sqrt{p^3}=10\), \(p+q=7\)}{\(p\)}{9}{\(p=3.968379\), \(q=3.031621\)}
\Prob{3}{Sides of four squares: \(\text{甲}-\text{乙}=3\), \(\text{乙}-\text{丙}=7\), \(\text{丙}-\text{丁}=23\), \(\sqrt[3]{\text{甲}}+\sqrt[3]{\text{乙}}+\sqrt[3]{\text{丙}}+\sqrt[3]{\text{丁}}=55\)}{\(\sqrt[3]{\text{丁}}\)}{27}{\(\sqrt[3]{\text{丁}}=13.712027\); the sides are 2611.130874, 2608.130874, 2601.130874, 2578.130874}
\Prob{4}{Edges of three cubes: \(\text{甲}^3+\text{乙}^3=137340\), \(\text{乙}^3+\text{丙}^3=121750\), \(\sqrt{\text{甲}}+\sqrt[3]{\text{乙}}+\sqrt[4]{\text{丙}}=12\)}{\(\sqrt[4]{\text{丙}}\)}{108}{\(\sqrt[4]{\text{丙}}=2.388686\); the edges are 36.864147, 44.351676, 32.556382}
\Prob{5}{Edges of five cubes, one step \(t\) between each and the next: \(\text{甲}^3+\text{乙}^3=700\), \(\text{丙}^3+\text{丁}^3+\text{戊}^3=500\)}{戊}{9}{\(\text{戊}=4.823645\), \(t=0.631290\); the others are 5.454935, 6.086226, 6.717516, 7.348806}
\Prob{6}{Right triangle: \(a^3+c^3=700\), \(b^3+c^3=900\)}{\(a\)}{18}{\(a=4.863094\), \(b=6.804169\), \(c=8.363396\)}
\Prob{7}{Right triangle, \(h\) the altitude to the hypotenuse: \(\sqrt c+\sqrt[3]b=20\), \(\sqrt[3]a+\sqrt[4]h=5\)}{\(\sqrt[3]a\)}{36 (print: 52)}{\(\sqrt[3]a=2.824637\), \(a=22.536579\), \(b=199.222326\), \(c=200.492974\)}
\Prob{8}{Right triangle: \(\sqrt[3]{a+b+c}+\frac12ab=500\), \(a^3+b^3=90000\)}{\(\sqrt[3]{a+b+c}\)}{18}{\(\sqrt[3]{a+b+c}=4.854564\), \(a=23.230828\), \(b=42.628306\), \(c=48.547337\)}
\Prob{9}{Right triangle with its inscribed circle, of diameter \(d\): \(\frac12ab-\frac{\pi}{4}d^2=150\), \(a^3+b^3=90000\)}{\(d\)}{6}{\(d=8.132916\), \(a=9.037559\), \(b=44.691192\), \(c=45.595834\)}
\Prob{10}{Right triangle with a square of side \(s\) in the right angle, \(h\) the altitude to the hypotenuse: \(\frac12ab-s^2=350\), \(\frac57b+\frac23h=45\)}{\(b\)}{10}{\(b=38.328302\), \(a=36.504859\), \(c=52.930742\), \(h=26.433963\), \(s=18.697182\)}
\Prob{11}{The altitude to the hypotenuse cuts the triangle in two. The larger part holds a circle of diameter \(d\), the smaller a square of side \(s\): \(d-s=16.5\), \(c-b=5.5\)}{\(b\)}{10}{\(b=86.770521\), \(a=31.380340\), \(c=92.270521\), \(s=7.837682\), \(d=24.337682\)}
\Prob{12}{A triangle with the sides 大, 中, 小. From a point inside, lines of 6, 4 and 1.447 go to the corners between 大 and 中, 大 and 小, 中 and 小: \(\text{大}^3+\text{小}^3=637\), \(\text{中}^3+\text{大}^3=855\)}{大}{54}{\(\text{大}=8.000062\), \(\text{中}=6.999918\), \(\text{小}=4.999840\). A second root, 8.510487, puts the point outside the triangle}
\Prob{13}{A triangle in a square of side 12, with one corner in a corner of the square: \(\text{大}^3+\text{小}^3=3817\), \(\text{中}^3+\text{大}^3=5572\)}{大}{72}{\(\text{大}=15.000256\), \(\text{中}=12.999659\), \(\text{小}=7.616419\)}
\Prob{14}{The four sides and two diagonals of a quadrilateral: \(\text{甲}^3-\text{乙}^3=271\), \(\text{乙}^3-\text{丙}^3=217\), \(\text{丙}^3-\text{丁}^3=60.08\), \(\text{丁}^3-\text{戊}^3=326.2\), \(\text{戊}^3-\text{己}^3=61\)}{甲}{1458}{9.997762, 8.997237, 7.996503, 7.670177, 5.000652, 4.001018. With 60.8 in place of 60.08: 10.000006, 9.000007, 8.000009, 7.669910, 5.000023, 4.000036}
\Prob{15}{7 \emph{kanme} at the yearly rate \(r\) become 29, and 5 \emph{kanme} at the rate \(r+0.04\) become 28, in the same time: eight years and a fraction \(f\), \(7(1+r)^8(1+fr)=29\), \(5(1+r+0.04)^8(1+f(r+0.04))=28\)}{\(r\)}{16}{\(r=0.171601\), \(f=0.973071\): 17.16 and 21.16 per cent, 8.973 years}
\par\medskip\noindent Several problems were made from whole numbers. In problem 12, \(637=8^3+5^3\) and \(855=7^3+8^3\). In problem 13, \(5572=13^3+15^3\), from the right triangles 5, 12, 13 and 9, 12, 15 in the corners of the square. In problem 14, \(271=10^3-9^3\), \(217=9^3-8^3\) and \(61=5^3-4^3\); for that problem Wimmer-Zagier and Zagier have shown it (pp.~289--291). For 60.08 they print the same first three lengths as here, but 7.666095, 4.991036 and 3.985969 for the others (p.~291). These belong to a third difference of 60.8.\par

\clearpage\Drop{misprints}{0}{Misprints of the print}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the print}
\noindent The kanbun follows the print, misprints included; it was compared with photographs of the print sign by sign. A small circle in the text marks a misprint and leads to this list. The translation gives the corrected reading. Both were found when the procedures were recalculated, and Takebe has the right words in both places.\par\medskip
\MisHeading
\Mis{s80a}{f-8r}{leaf 8r}{列併先云數九段與又云數九十一段得內減子位二百五十五段}{列又云數九十一段內併減先云數九段與子位二百五十五段}{Nine times the first number has to be subtracted. Takebe has it so, with a note over the column that the earlier blocks were wrong here}
\Mis{s201a}{f-20v}{leaf 20v}{爲灰吹百目之年利足七自乘之}{爲灰吹百目之年利足加入云百目得數七自乘之}{The principal of a hundred me has to be added before the power is taken. Takebe has these seven signs}
\Subhead{Remarks on the content}
\noindent These places stand unchanged in both texts. A small dot in the text leads here.\par\medskip
\Rule
\Rem{s71a}{f-7v}{leaf 7v}{}{Wimmer-Zagier and Zagier (p.~286) found one coefficient and one exponent wrong in Seki's solution. In this copy the lists agree with the formula as they correct it, and the calculation holds.}
\Rem{s91a}{f-9v}{leaf 9v}{}{The lists from position 丁 on, and the degree 52, belong to another condition: \(\sqrt c+\sqrt[3]{bc}=20\), where the question has \(\sqrt c+\sqrt[3]{b}=20\) (\(b\) the altitude, \(c\) the hypotenuse). The question leads to the degree 36, that is thirty-five multiplications, and the later printing has this. Ogawa saw that these lines do not agree with Takebe's commentary (1993, pp.~158 and 161). The printed equation has a root very close to the right one, 2.824644 in place of 2.824637.}
\Rem{s191a}{f-19v}{leaf 19v}{}{The zero makes this 60.08. Smith and Mikami have 60.8. Wimmer-Zagier and Zagier (pp.~289--291) conclude that 60.8 was meant: the lengths 10, 9, 8, 5 and 4 for 甲, 乙, 丙, 戊 and 己 give 丁 = 7.66986, and then this number is 60.8079. The copy of the \emph{Kokon sanpōki} that they had looked up for them also has the zero.}
\Rem{s211a}{f-21v}{leaf 21v}{}{Thirty-five in the later printing: see the remark on leaf 9v.}
\clearpage\Drop{words}{0}{Words from older books}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Words from older books}
\noindent Seki's preface and the closing pages are full of words from the Chinese classics that his readers knew by heart. Here such words stand beside the old sentences they come from, with our own translations. Where a word has no single source, the line shows how older writers used it.\par\medskip\Rule
\Echo{1r}{引而不發}{君子引而不發，躍如也。中道而立，能者從之。}{The noble man draws the bow and does not shoot, but he is ready to. He stands in the middle of the way, and those who can follow him. \emph{Mencius} 7A.41}{Of Sawaguchi, who had set the fifteen problems and gone no further.}
\Echo{1r}{有志斯道}{志於道，據於德，依於仁，游於藝。}{Set your heart on the way, hold on to virtue, lean on kindness, roam among the arts. \emph{Analects} 7.6}{誰能出不由戶？何莫由斯道也！ Who can go out except by the door? Why does no one take this way? \emph{Analects} 6.15. With these words Seki calls mathematics a way, 道.}
\Echo{1r}{發其微意, 發微}{發微不可見，充周不可窮之謂神。}{It comes forth so finely that it cannot be seen, it fills everything and cannot be used up: this is called spirit. Zhou Dunyi (1017--1073), \emph{Tongshu}~3}{微：隱行也。 \emph{Wei}: to go hidden. Xu Shen, \emph{Shuowen jiezi} (100). 發微 stands in the titles of old commentaries, such as Sun Fu's 春秋尊王發微, and means that they bring to light what a text holds hidden. Takebe understood Seki's book in this way: 近世都鄙ノ筭者彼術ノ幽微ヲ不知, “the mathematicians of our day, in town and country, do not know the hidden depths of those procedures” (preface of 1685). 微意 is also a modest word for one's own thoughts, and Wimmer-Zagier and Zagier translate the title as “Mathematics with Humble Determination” (p.~285).}
\Echo{1r}{不無小補}{夫君子所過者化，所存者神，上下與天地同流，豈曰小補之哉？}{Where the noble man passes, people change; where he stays, there is something of the spirits. Above and below he flows with heaven and earth. Who would call that a small help? \emph{Mencius} 7A.13}{The pupils ask for the book with this phrase: for beginners it would be “not without some small help”.}
\Echo{1r}{精微之極}{致廣大而盡精微}{He reaches out to the broad and great, and follows the fine and subtle to its end. \emph{Doctrine of the Mean} 27}{}
\Echo{1r}{俟後賢}{百世以俟聖人而不惑}{Ready to wait a hundred generations for a sage, and without doubts. \emph{Doctrine of the Mean} 29}{敢不闕疑，以俟能言者。 “How could I not leave the doubt open and wait for someone who can explain it?” Liu Hui in his commentary on the \emph{Nine Chapters} (263), of the volume of the sphere, which he could not find.}
\Echo{1r}{幾望}{月幾望}{The moon is nearly full. \emph{Book of Changes}, hexagrams 9 and~54}{The fourteenth day of a lunar month. The preface was finished on 9~January 1675, the fourteenth day of the twelfth month of Enpō~2.}
\Echo{1v}{分子齊同}{凡母互乘子謂之齊，羣母相乘謂之同。}{When the denominators multiply the other numerators, that is called making even. When all the denominators are multiplied together, that is called making the same. Liu Hui on the \emph{Nine Chapters}, book~1}{The title of the last section names the common denominator, and how the numerators follow it.}
\Echo{20r}{循々誘入}{夫子循循然善誘人：博我以文，約我以禮。}{The Master leads one on so well, step by step. He has widened me with learning and kept me in bounds with good form. Yan Hui on Confucius, \emph{Analects} 9.11}{Seki says it of his plan for the elimination in problem~14.}
\Echo{20r}{當務之要}{知者無不知也，當務之為急}{The wise know everything, and yet for them the thing that has to be done now is what is urgent. \emph{Mencius} 7A.46}{}
\Echo{21v}{千變萬化}{千變萬化，惟意所適。}{A thousand changes, ten thousand transformations, just as one wished. \emph{Liezi}~5, of the mechanical dancer that a craftsman showed to King Mu}{Seki uses it of what can be reached with his procedures.}
\par\medskip\noindent{\small The classics were read in \href{https://zh.wikisource.org}{Chinese Wikisource}, Liu Hui in \href{https://github.com/KokunoYumeto/chinese-mathematical-classics/tree/main/jiuzhang-suanshu}{our edition of the \emph{Nine Chapters}}, Takebe's preface in the \href{https://touda.tohoku.ac.jp/collection/iiif/metadata/10020000010285/manifest.json}{impression of 1795 at Tōhoku University}. The first of these places is named in the \href{https://wasanjyorin.sakura.ne.jp/4hatubi.html}{Japanese reading of the preface by 島野達雄}.\par}

\clearpage\Drop{older}{0}{An older translation beside ours}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{An older translation beside ours}
\noindent David Eugene Smith and Yoshio Mikami translated problem~1 with its procedure in \emph{A History of Japanese Mathematics} (Chicago: Open Court, 1914, \href{https://archive.org/details/historyofjapanes00smitiala/page/96/mode/2up}{pp.~96--97}), and gave problems 12 and 14 in modern notation (\href{https://archive.org/details/historyofjapanes00smitiala/page/100/mode/2up}{pp.~100--101}). Their words are on the left. They call the positions A, B, C, D where Seki has 甲, 乙, 丙, 丁, count degrees where he counts multiplications, and explain the rest in notes of their own, which are left out here. The translation on the right was made without theirs.\par
\OlderHead{1}{Smith and Mikami, pp.~96--97}
\OlderRow{In a circle three other circles are inscribed as here shown, the remaining area being 120 square units. The common diameter of the two smallest circles is 5 units less than the diameter of the one that is next in size. Required to compute the diameters of the various circles.}{Now we have a circle with three circular voids in it, as in the figure. The area left outside them is one hundred twenty bu, reckoned in square sun. We are told only that, reckoning both diameters in sun, the diameter of the small circle is five sun shorter than that of the middle circle. What are the diameters of the large, middle, and small circles?}
\OlderRow{Arrange the ‘celestial element’, taking it as the diameter of the smallest circles. Add to this the given quantity and the result is the diameter of the middle circle. Square this and call the result A.}{Set up one celestial unknown for the diameter of the small circle. Add the number given to get the diameter of the middle circle. Square it and put the result in position 甲.}
\OlderRow{Take twice the square of the diameter of the smallest circles and add this to A, multiplying the sum by the moment of the circumference. Call this product B.}{Set down the diameter of the small circle and square it. Double the result and add it to the number in position 甲. Multiply the sum by the circumference term of the ratio and put the result in position 乙.}
\OlderRow{Multiply 4 times the remaining area by the moment of diameter.\par This being added to B the result is the product of the square of the diameter of the largest circle multiplied by the moment of circumference. This is called C.}{Set down the area left outside and quadruple it. Multiply the result by the diameter term of the ratio and add the result to the number in position 乙. This gives the product of the circumference term of the ratio and the square of the diameter of the large circle. Put it in position 丙.}
\OlderRow{Take the diameter of the smallest circle and multiply it by A and by the moment of the circumference. Call the result D.}{Set down the diameter of the small circle. Multiply it by the number in position 甲 and also by the circumference term of the ratio. Put the result in position 丁.}
\OlderRow{From four times the diameter of the middle circle take the diameter of the smallest circle, and from C times this product take D. The square of the remainder is the product of the square of the sum of four times the diameter of the middle circle and twice the diameter of the smallest circle, the square of the diameter of the middle circle, the square of the moment of circumference, and the square of the diameter of the largest circle. Call this X.}{Set down the diameter of the middle circle and quadruple it. From the result take away the diameter of the small circle. Multiply the remainder by the number in position 丙. From the result take away the number in position 丁. Square the remainder. This gives the product of the square of the sum of four diameters of the middle circle and two diameters of the small circle, the square of the diameter of the middle circle, the square of the circumference term of the ratio, and the square of the diameter of the large circle. Put the result on the left.}
\OlderRow{The sum of four times the diameter of the middle circle and twice the diameter of the smallest circle being squared, multiply it by A and by C and by the moment of circumference. This quantity being canceled with X we get an equation of the 6th degree. Finding the root of this equation according to the reversed order we have the diameter of the smallest circle.\par Reasoning from this value the diameters of the other circles are obtained.}{Set down and add four diameters of the middle circle and two diameters of the small circle. Square the result. Multiply it by the number in position 甲, also by the number in position 丙, and also by the circumference term of the ratio. Cancel the result against what you put on the left. This gives an equation for root extraction of five multiplications. Solve it by the reversal method to find the diameter of the small circle. Then follow the preceding procedure to find the diameters of the large and middle circles. Each meets the conditions of the problem.}
\OlderHead{12}{Smith and Mikami, p.~100}
\OlderRow{There is a triangle in which three lines, \(a\), \(b\), and \(c\), are drawn as shown in the figure. It is given that \(a=4\), \(b=6\), \(c=1.447\), that the sum of the cubes of the greatest and smallest sides is 637, and that the sum of the cubes of the other side and of the greatest side is 855. Required to find the lengths of the sides.}{Now there are three oblique sides. Inside them, as in the figure, are oblique sides 甲, 乙, and 丙. Oblique side 甲 is six sun, oblique side 乙 four sun, and oblique side 丙 one sun and four point four seven bu. We are told only that if we cube the large oblique side and cube the small oblique side and add the two results, we have a total volume of six hundred thirty-seven tsubo, reckoned in cubic sun. Separately, if we cube the middle oblique side and again cube the large oblique side and add the two results, we have a total volume of eight hundred fifty-five tsubo, reckoned in cubic sun. How long is each of the large, middle, and small oblique sides?}
\OlderHead{14}{Smith and Mikami, pp.~100--101}
\OlderRow{There is a quadrilateral whose sides and diagonals are represented by \(u\), \(v\), \(w\), \(x\), \(y\), and \(z\), as shown in the figure. It is given that \(z^3-u^3=271\), \(u^3-v^3=217\), \(v^3-y^3=60.8\), \(y^3-w^3=326.2\), \(w^3-x^3=61\). Required to find the values of \(u\), \(v\), \(w\), \(x\), \(y\), and \(z\).}{Now we have two flat pyramids. We are told only this. Set down the lengths 甲, 乙, 丙, 丁, 戊, and 己 in sun and cube each separately. The differences are given as follows. The result for 乙 falls short of that for 甲 by a volume of two hundred seventy-one tsubo, reckoned in cubic sun. The result for 丙 falls short of that for 乙 by a volume of two hundred seventeen tsubo, reckoned in cubic sun. The result for 丁 falls short of that for 丙 by a volume of sixty tsubo zero eight bu, reckoned in cubic sun. The result for 戊 falls short of that for 丁 by a volume of three hundred twenty-six tsubo two bu, reckoned in cubic sun. The result for 己 falls short of that for 戊 by a volume of sixty-one tsubo, reckoned in cubic sun. How long are 甲, 乙, 丙, 丁, 戊, and 己?}
\OlderRow{To find \(z\) we have to solve by the reversed method an equation of the 1458th degree. But since the analysis is very complicated and cannot be stated in a simple manner we omit it, merely hinting at the solution.}{Find 甲 by the reversal method for one thousand four hundred fifty-seven multiplications. The expansions and eliminations branch out in so many directions and take so long to write out that I omit them. Here is the outline of how to set up the procedure and expand the terms.}
\OlderRow{Take the ‘celestial element’ for \(z\), from which the expressions of the cubes of \(u\), \(v\), \(w\), \(x\), and \(y\) may be derived.}{Set up one celestial unknown for 甲. Use it to find the cubes of 乙, 丙, 丁, 戊, and 己 separately. From here proceed as follows.}
\OlderRow{Then eliminate \(x^3\), the analysis leading to an equation of the 18th degree.\par Next eliminate \(w^3\), leading to an equation of the 54th degree.\par Next eliminate \(y^3\), leading to an equation of the 162d degree.\par Next eliminate \(v^3\), leading to an equation of the 486th degree.}{Eliminate the cube of 己 and expand the terms as far as the power of seventeen multiplications.\par Next eliminate the cube of 戊 and expand the terms as far as the power of fifty-three multiplications.\par Next eliminate the cube of 丁 and expand the terms as far as the power of one hundred sixty-one multiplications.\par Next eliminate the cube of 丙 and expand the terms as far as the power of four hundred eighty-five multiplications.}
\OlderRow{Now by eliminating \(u^3\) two equal expressions result from which the final equation of the 1458th degree is obtained. Solving this equation by the reversed method we obtain the value of \(z\).}{Now set up the procedure and eliminate the cube of 乙. Find two expressions that are exactly equal and cancel one against the other. This gives an equation for root extraction of one thousand four hundred fifty-seven multiplications. Solve it by the reversal method to find 甲.}
\OlderRow{This method of analysis leads us to the result step by step and may serve as an example of the method of attacking difficult problems.}{This is what it means to lead someone in step by step. Here, I think, lies the secret of solving hard problems. For students this, above all, is the task at hand.}

\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 7}{Works cited in the glossary}
\noindent The numbers after a work lead back to the entries of the glossary that name it.\par\medskip
\GRef{1}{David Eugene Smith and Yoshio Mikami, \emph{A History of Japanese Mathematics}. Chicago: Open Court, 1914.\enspace\href{https://archive.org/details/historyofjapanes00smitiala}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-15}{15}, \Go{g-19}{19}}}
\GRef{2}{Silke Wimmer-Zagier and Don Zagier, \emph{Some questions and observations around the mathematics of Seki Takakazu}, in \emph{Seki, Founder of Modern Mathematics in Japan}. Tokyo: Springer, 2013, 275--297; cited by the page numbers of the text that the authors have put online, which begins with p.~277.\enspace\href{https://people.mpim-bonn.mpg.de/zagier/files/seki/fulltext.pdf}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-2}{2}, \Go{g-31}{31}, \Go{g-32}{32}, \Go{g-48}{48}, \Go{g-50}{50}}}
\GRef{3}{Alexander Wylie, \emph{Jottings on the science of the Chinese: arithmetic}, North China Herald, 1852; reprinted in his \emph{Chinese Researches}. Shanghai, 1897, 159--194.\enspace\href{https://archive.org/details/chineseresearche00wyliuoft}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-15}{15}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-33}{33}, \Go{g-36}{36}, \Go{g-39}{39}}}
\GRef{4}{Yoshio Mikami, \emph{The Development of Mathematics in China and Japan}. Leipzig: Teubner, 1913.\enspace\href{https://github.com/KokunoYumeto/mikami-development-of-mathematics-in-china-and-japan}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-31}{31}, \Go{g-36}{36}}}
\GRef{5}{Ho Peng Yoke, \emph{Li Chih, also called Li Yeh}, in \emph{Dictionary of Scientific Biography}, vol.~8. New York: Scribner, 1973.\enspace\href{https://mathshistory.st-andrews.ac.uk/DSB/Li_Zhi.pdf}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-29}{29}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-36}{36}, \Go{g-39}{39}}}
\GRef{6}{Karine Chemla, \emph{Equations with general coefficients in the Ce Yuan Hai Jing}. Publications de l'Institut de recherche mathématiques de Rennes 1985, fasc.~2, 23--30.\enspace\href{http://www.numdam.org/item/PSMIR_1985___2_23_0/}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-15}{15}}}
\GRef{7}{Christopher Cullen, \emph{The Suàn shù shū `Writings on reckoning'}. Needham Research Institute Working Papers, 2004.\enspace\href{https://www.nri.cam.ac.uk/wp-content/uploads/2026/01/SuanshushuC.Cullen2004.pdf}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-22}{22}, \Go{g-27}{27}, \Go{g-33}{33}}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 8}{Text, sources and credits}
\AtKey{e-hanrei}\noindent This is the whole of \emph{Hatsubi sanpō}, in the original kanbun and in English: the cover title, the preface, Seki's list of contents, the fifteen problems with their figures and procedures, his closing remarks, the postscript of his pupils and the imprint. It follows the first printing. The preface is dated the fourteenth day of the twelfth month of Enpō~2, that is 9~January 1675; the imprint has no date. The book is usually dated 1674. Naoki Osada takes it that it was printed in the course of 1675 (\href{https://www.lab.twcu.ac.jp/osada/arena21.pdf\#page=3}{\emph{ARENA} 21, 2018, pp.~67--68}).\par
\noindent According to the preface that Takebe Katahiro wrote in 1685, the blocks were lost in 1680, when there was a fire at the bookshop. He published the text again with a long commentary, \emph{Hatsubi sanpō endan genkai}, in which the derivations are given that Seki had left out. Osada knows of four copies of Seki's own edition. One of them is of a later state, in which problem~7 has another equation (see \Go{misprints}{the remarks}).\par

\Subhead{The author and the problems}
\noindent Seki Takakazu (關孝和, also read Seki Kōwa) died in 1708; the year of his birth is not known. He was an official in charge of accounts, first for the lords of Kōfu and at the end for the shogun. This is the only book that he published himself. His other writings went from hand to hand in copies, or were printed by his pupils after his death (\href{https://www.ndl.go.jp/math/e/s1/2.html}{National Diet Library}). The fifteen problems stand at the end of the \emph{Kokon sanpōki} (古今算法記, 1671) by Sawaguchi Kazuyuki. It was the custom to close a book with unsolved problems, for others to answer.\par

\Subhead{\AtKey{before}Passages translated before}
\noindent We found no complete English translation. These parts have been put into English before:\par\smallskip
\noindent\hangindent=1.5em\hangafter=1 \Go{e-title}{The preface}, a passage: Annick Horiuchi, \href{https://link.springer.com/book/9783764387440}{\emph{Japanese Mathematics in the Edo Period (1600--1868)}}, translated from the French by Silke Wimmer-Zagier (Basel: Birkhäuser, 2010), p.~140, quoted by Tomoko L.~Kitagawa, \emph{The Origin of the Bernoulli Numbers}, The Mathematical Intelligencer 44 (2022), \href{https://pure.mpg.de/rest/items/item_3336224_3/component/file_3376627/content\#page=7}{p.~52, note~26}. Horiuchi treats the book on pp.~132--153. We could not see her chapter, and it may hold more.\par
\noindent\hangindent=1.5em\hangafter=1 \Go{e-n1}{Problem~1} with its procedure, and problems \Go{e-n12}{12} and \Go{e-n14}{14} in modern notation: Smith and Mikami, 1914; printed \Go{older}{beside ours}.\par
\noindent\hangindent=1.5em\hangafter=1 \Go{e-n4}{Problem~4}, the question: Silke Wimmer-Zagier and Don Zagier, \href{https://people.mpim-bonn.mpg.de/zagier/files/seki/fulltext.pdf\#page=9}{\emph{Some questions and observations around the mathematics of Seki Takakazu}}, p.~285. They discuss Seki's procedure for it, and on pp.~289--291 the numbers of problem~14. We cite the page numbers of the text that they have put online.\par\smallskip
\noindent In modern Japanese there are Tsukane Ogawa's translation with commentary (小川束, 関孝和「発微算法」現代語訳と解説, 1994) and the \href{https://ndlsearch.ndl.go.jp/books/R100000002-I033080751}{collected works of 2023}. We read the second part of his study of the algebra in this book (発微算法における代数式の処理, \href{https://www.jstage.jst.go.jp/article/jyu/5/2/5_KJ00000195134/_pdf}{1993}, pp.~155--162), but not his translation.\par

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of every problem in both languages. The words at the head of a page open the same problem in the other language, and the circle ○ opens the same step. The numbers in the margin count the leaves of the print. In the translation the number stands beside the line in which the leaf begins, to within a few words. The page on \Go{symbols}{notation} explains how a procedure is written, the \Go{glossary}{glossary} explains Seki's words, and the \Go{today}{table of the problems} gives each of them in today's notation with its answer. In the kanbun half everything around the text is in Japanese, and a \Go{o-hanrei}{page in Japanese} at its end explains how the text is given.\par

\Subhead{The kanbun text}
\noindent The text is an AI transcription. It was read sign by sign against photographs of the copy in the Japan Academy, in three runs. Forty-four mistakes had been put into it on purpose, and the readers were not told; they found 43. 126 signs were corrected, most of them other forms of the same sign. The edition keeps the different forms of the print, such as 筭 beside 算 and 飜 beside 翻. It does not show the finer differences of the cut, and it leaves out the reading marks: the small signs and syllables between the columns that tell a Japanese reader in which order to take the words. The titles at the fold of the leaves and the marks of owners are left out too. No punctuation was added. The small 。 that separates factors stands in the print. The figures were drawn anew after the print, and each stands at the head of its problem.\par
\noindent The procedures were recalculated, except that of problem~14, of which the book has only a sketch. A program read the 256 products of the lists out of the kanbun and out of the English, and they agree. The other steps were entered by hand, following the text. The equations have as many multiplications as Seki counts, in every problem. This is how the two \Go{misprints}{misprints} and the wrong equation of problem~7 were found.\par

\Subhead{The English text}
\noindent The English text is an AI translation, made from the text of this edition. The model was told to imagine the author speaking today: every sentence translated in full and clear at the first reading, the author's images kept, the English as formal as the author meant to sound, and nothing added. The instructions in full are \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/blob/main/editions/seki/how_it_was_made.yaml}{on GitHub}. The whole translation was read beside the original twice. Mistakes had been put in for this as well, 5 and 24, and all were found. The words from the Chinese classics were looked up, and stand \Go{words}{on a page of their own}.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent A first transcription and translation as far as problem~13 was made with ChatGPT in June 2026; the model was not recorded. On 27~December 2026 OpenAI GPT-6.2 Sol at reasoning effort max, in seven parts, corrected the transcription and completed it, translated the whole book anew and drew the figures. OpenAI GPT-6.3 Astra at reasoning effort max (Codex) prepared the parts and put them together. Claude Opus 5.5 at effort high read the kanbun against the photographs and, in another run, the English beside the kanbun; Claude Opus 5.6 at effort high decided the doubtful signs. Claude Opus 5.5 at effort max changed headings and the word for 段 in the English and wrote two of the footnotes. Claude Opus 5.6 at effort max read the English beside the kanbun again, recalculated the procedures, corrected the text, wrote the notes, the glossary and the other pages of this appendix, and set the reader.\par\smallskip
\noindent The original is the \href{https://doi.org/10.20730/100318900}{copy of the Japan Academy} (NIGI-00181), which can be read in the Kokusho Database of the National Institute of Japanese Literature. For doubtful places it was compared with Takebe's commentary in the \href{https://touda.tohoku.ac.jp/collection/iiif/metadata/10020000010285/manifest.json}{impression of 1795} at Tōhoku University Library (Haga collection). The photographs are not reproduced. The readings of the correctors' names come from the \href{https://touda.tohoku.ac.jp/collection/en/database/library/public/10020000012840}{catalogue of that library}. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/seki}{on GitHub}.\par\smallskip
\noindent The book is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The Chinese and Japanese signs are drawn with outlines of the font Noto Serif CJK, under the SIL Open Font License; its text stands at the head of the file \texttt{glyphs.tex}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}